\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\hypersetup{pdftitle={Prime Averages for Skew Products over Irrational Rotations},pdfauthor={SeungJu Lee}}
\title{\vspace{-2em}Prime Averages for Skew Products\\over Irrational Rotations}
\author{SeungJu Lee}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\ep}{\varepsilon}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\TT}{\mathcal T}
\newcommand{\avgunit}[2]{\frac{1}{\ph(#1)}\sum_{\substack{#2\bmod #1\\(#2,#1)=1}}}

\DeclareMathOperator{\rad}{rad}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
Let $T_g(x,y)=(x+\alpha,y+g(x))$ be a skew product on the
two-dimensional torus, with $\alpha$ irrational and $g$ real,
continuous and periodic. If $\widehat g(j)=O(|j|^{-\nu})$ for
some $\nu>3/2$, we compare the prime averages of each continuous
function with the ordinary orbit averages over integers coprime to
a fixed modulus. The comparison is uniform in the initial point.
The least modulus is the product of the distinct primes dividing
the order of the group of rational eigenvalues. For
$\int g\in\mathbb Q+\mathbb Q\alpha$ the comparison also holds
for $g\in C^{1,\eta}$ with $\eta>4/15$.

Under either hypothesis the prime averages converge at every point
for every continuous function precisely when $T_g$ is uniquely
ergodic or $g$ is continuously cohomologous to its mean.
In the remaining case we determine all subsequential limits of
the prime orbit measures on a residual set. For each nonconstant
character the limit set has the form $\{z:r\le |z|\le R\}$.
We construct real analytic examples realizing every pair
$0\le r\le R<1$ for the character $\exp(2\pi i y)$.
We also treat torus fibres and fixed arithmetic progressions.
For absolutely continuous $g$ we determine the nonzero real $\tau$
for which $\exp(2\pi i\tau g)$ is measurably cohomologous to a
constant and compute all such constants.
\end{abstract}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:goals}
Write $\T=\R/\Z$, $e(u)=\exp(2\pi i u)$ and $m_j$ for Haar
probability on $\T^j$. Let $\alpha$ be irrational, let $s\ge1$
and let $g\colon\T\to\R^s$ be continuous. On $\T^{s+1}$ put
\[
 T_g(x,y)=(x+\alpha,y+g(x)),\qquad
 S_ng(x)=\sum_{i=0}^{n-1}g(x+i\alpha).
\]
The second coordinate of $T_g^n(x,y)$ is $y+S_ng(x)$ modulo
$\Z^s$. Write $a_j=\int_\T g(x)e(-jx)\dd x$, $\mu_g=a_0$,
and let $q_j$ denote the convergent denominators of $\alpha$.
We use the Euclidean norm $|\cdot|$ and write $\|u\|_{\T^s}$ for
the distance to $\Z^s$.

Kanigowski, Lema\'nczyk and Radziwi{\l}{\l}
\cite[Theorem~0.1]{KLR} proved the prime number theorem for
uniquely ergodic analytic skew products with $s=1$ and $\mu_g=0$.
Kanigowski's survey \cite[Theorem~3.2, p.~948]{Kan9ECM} states
the analytic result for an arbitrary mean.
Kanigowski, Lema\'nczyk and Radziwi{\l}{\l} also constructed
a continuous uniquely ergodic example in which the prime
averages diverge \cite[Theorems~0.3 and~11.8]{KLR}.

Two questions arise in \cite[p.~5]{KLR}. Does the prime number
theorem hold for uniquely ergodic $C^\infty$ skew products?
For an analytic skew product with several invariant probabilities,
do the prime averages converge at every point?
We prove the first assertion under a finite regularity hypothesis.
For the second question we give a necessary and sufficient condition
and construct analytic examples with divergent prime averages.
Both results follow from a comparison which takes account of the
rational eigenvalues.

\subsection{A fixed modulus for the prime averages}
A rational eigenvalue of $T=T_g$ is a root of unity $\zeta$ for which
$H\circ T=\zeta H$ with $0\ne H\in L^2(m_{s+1})$.
These eigenvalues form a finite cyclic group
(Lemma~\ref{lem:rational}). Denote its order by $t(T)$ and write
\[
  \mathfrak m(T)=\rad t(T)=\prod_{p\mid t(T)}p,\qquad
  \rho_d(n)=\frac d{\ph(d)}\one_{(n,d)=1}.
\]
Here $\ph$ is Euler's totient and $p$ denotes a prime.
The empty product is one.

\begin{theorem}\label{thm:main}
Suppose that for some $\beta>1/2$ and $M<\infty$,
\begin{equation}\label{eq:finite}
 |a_j|\le M|j|^{-1-\beta}\qquad (j\ne0).
\end{equation}
For a fixed positive integer $d$ the comparison
\begin{equation}\label{eq:maincompare}
 \frac1N\sum_{p\le N}(\log p) F(T^p Z)
 =\frac1N\sum_{1\le n\le N}\rho_d(n)F(T^n Z)+o(1)
\end{equation}
holds uniformly in $Z$ for every $F\in C(\T^{s+1})$ if and only if
$\mathfrak m(T)\mid d$. The same equivalence holds with
$\pi(N)^{-1}\sum_{p\le N}F(T^p Z)$ on the left.

For fixed $d$ divisible by $\mathfrak m(T)$, the error is uniform
on any compact family of $(\alpha,g)$ in
$\R\times C(\T,\R^s)$ satisfying these hypotheses with common
$M,\beta$ and $\mathfrak m(T_g)\mid d$ throughout.
\end{theorem}

A condition on the mean along the convergent denominators allows
a lower regularity threshold.

\begin{theorem}\label{thm:dependent}
The conclusions of Theorem~\ref{thm:main} also hold if, for some
$\beta>4/15$, $M<\infty$ and positive integers $s_0,d_0$, one has
\begin{align}
 \sum_{|j|\ge K}|a_j|^2&\le M^2 K^{-2-2\beta}
                &&(K\ge1),                         \label{eq:tail}\\
 \|s_0 q_j\,\mu_g\|_{\T^s}&\le M q_j^{-\beta}
                &&(q_j\ge d_0).                   \label{eq:dep}
\end{align}
For compact families we take common $M,\beta,s_0,d_0$.
\end{theorem}

For Theorem~\ref{thm:dependent} with $\beta>1/3$ the classical
hybrid large-value and fourth-moment estimates recorded by
Gorodetsky, Matom\"aki, Radziwi{\l}{\l} and Rodgers
\cite[Lemmas~2 and~4]{GMRR} suffice.
For $4/15<\beta\le1/3$ and for Theorem~\ref{thm:main} we also use
the estimate for short Dirichlet polynomials in the preprint of
Wang and Li \cite[Theorem~1, (1.5)]{WL}. We apply this estimate
to a single factor in Section~\ref{sec:ms}.
For longer polynomials with primitive characters see
Chen, Gupta and Li \cite[Theorem~1.1]{CGL}.

\begin{corollary}\label{cor:regularity}
Under the hypotheses of either theorem, $T$ is uniquely ergodic
if and only if, for all $F\in C(\T^{s+1})$,
\begin{equation}\label{eq:finalprime}
 \lim_{N\to\infty}\sup_Z
 \abs{\frac1N\sum_{p\le N}(\log p)F(T^p Z)-\int F\dd m_{s+1}}=0 .
\end{equation}
The same holds for averages with weight $1/\pi(N)$ per prime.
The convergence is uniform on compact families of uniquely
ergodic extensions with the common bounds of either theorem.
\end{corollary}
\begin{proof}
For a uniquely ergodic extension $\mathfrak m(T)=1$ by
Lemma~\ref{lem:rational}. Apply \eqref{eq:maincompare} with $d=1$
and the uniform ergodic theorem. Uniformity over compact families
follows since any weak limit of empirical measures for converging
maps and lengths tending to infinity is invariant for the limiting
map. Conversely, integrate the asserted limit against an invariant
probability measure to identify it with Haar measure.
\end{proof}

For $g\in C^{1,\eta}$, $0<\eta\le1$, apply Parseval to
$g'(x+1/(4K))-g'(x)$. Its supremum norm is $O(K^{-\eta})$
and the multiplier on $g'$ has modulus bounded below on
$K\le|j|<2K$. Thus
$\sum_{K\le|j|<2K}|a_j|^2\ll K^{-2-2\eta}$.
Summing over dyadic intervals gives \eqref{eq:tail} and hence
\eqref{eq:finite} with $\beta=\eta$. In particular $\eta>1/2$
suffices for any mean. If $s_0\mu_g=A\alpha+B$ for $A,B\in\Z^s$,
then $\|s_0q_j\mu_g\|_{\T^s}\le |A|/q_{j+1}$, so $\eta>4/15$
suffices. An absolutely continuous $g$ whose derivative has bounded
variation satisfies $(2\pi j)^2|a_j|\le\|D^2g\|_{\rm TV}$.
This includes continuous piecewise affine cocycles with finitely
many pieces.

\subsection{Convergence at every point}
Under the hypotheses of Theorem~\ref{thm:main} or
Theorem~\ref{thm:dependent}, at each fixed $Z$ convergence of the prime orbit measures is
equivalent to convergence of the ordinary empirical measures of
$T^{\mathfrak m(T)}$ at $Z$ (Proposition~\ref{prop:inversion}).
For a circle extension there is the following alternative.

\begin{theorem}\label{thm:allpoints}
Let $s=1$ and suppose the hypotheses of either prime comparison
theorem hold. The following are equivalent.
\begin{enumerate}
 \item For every continuous observable the prime averages converge
       at every initial point.
 \item For every continuous observable the convergence is uniform
       in the initial point.
 \item Either $T_g$ is uniquely ergodic or
       $g-\mu_g=h(\cdot+\alpha)-h$ for a continuous real $h$.
\end{enumerate}
If these conditions fail, there are $b,k\in\Z$ with $k\ne0$ and
$c>0$ such that, for a dense $G_\delta$ of $x$ and every $y$, the
set of limit points of the prime averages of $e(bx+ky)$ at $(x,y)$
contains the circle of radius $c$ centred at the origin.
\end{theorem}

For ordinary averages of circle extensions of uniquely ergodic
homeomorphisms of compact spaces, Del Vecchio, Fidaleo and Rossi
\cite[Definition~3.1(iv) and Theorem~10.7]{DFR} characterize
uniform convergence by the requirement that each measurable
solution of the cohomological equations agree almost everywhere
with a continuous solution.
Theorem~\ref{thm:torusconvergence} gives a criterion for prime
averages on each vertical Fourier subspace of a torus extension.
Section~\ref{sec:conclusion} also treats fixed arithmetic progressions.

For a circle fibre, Theorem~\ref{thm:cluster} determines the entire
set of limiting prime orbit measures on a residual set.
Theorem~\ref{thm:annuli} shows that for each irrational $\alpha$ with
$\limsup_j q_j^{-1}\log q_{j+1}=\infty$ and each $0\le r\le R<1$
there is a centred real analytic $g$ such that the averages of $e(y)$
have precisely the annulus $r\le |z|\le R$ as their limit set
for a dense $G_\delta$ of $x$ and all $y$.

\subsection{Cohomology and the rotation number}
For $s=1$ and $g$ absolutely continuous, put
\[
 V_j(x)=\sum_{0<|m|<q_{j+1}}\frac{a_me(mx)}{e(m\alpha)-1}.
\]
For each $\tau\ne0$ the largest modulus of a Fourier coefficient of
$e(\tau V_j)$ has a limit. In Theorem~\ref{thm:spectral} we show that
this limit is positive precisely when $e(\tau g)$ is measurably
cohomologous to a constant. We compute the constants from the Fourier
coefficients and the continued fraction of $\alpha$.
For a centred $g$ the same criterion relates unique ergodicity to
equidistribution of the graphs of $V_j$ modulo one.

For example, the prime orbits of the extension by
$g(x)=\|x\|_\T-1/4$ are equidistributed for every initial point
if and only if
\begin{equation}\label{eq:tent-intro}
 \sum_{j:\ q_j\ {\rm odd}}\frac{q_{j+1}^2}{q_j^4}=\infty .
\end{equation}
There is a related question about the rotation alone.
For $0\le\gamma\le1/2$, when does there exist a centred function
$g\in W^{2,1}(\T)$ with $g''\in L(\log L)^\gamma$ whose prime
orbits are equidistributed? The answer in Theorem~\ref{thm:orlicz} is
\[
 \sup_{0<|E|<\infty}|E|^{-2\gamma}
                \sum_{j\in E}\frac{q_{j+1}^2}{q_j^4}=\infty ,
\]
where $E$ runs through finite sets of indices. The value of the
supremum can distinguish the intermediate exponents even when
$q_{j+1}/q_j^2\to0$. We also obtain simultaneous lower bounds
for the rate of convergence on finite intervals
(Section~\ref{sec:slow}).

For a decreasing Fourier bound $w$ as in
\eqref{eq:envelope-weight}, Theorem~\ref{thm:envelope} gives
separate conditions on $\alpha$ for the existence of a centred
uniquely ergodic example and for the occurrence of mixed spectrum
off the base. In particular, a single rotation can have uniquely
ergodic extensions of every Gevrey order greater than one while
every analytic lift is analytically cohomologous to its mean.
We prove a measurable factor obstruction for these extensions
and give the corresponding mixed spectrum criterion for time
changes of linear flows.

\subsection{Comparison with a sieve weight}
Set $P(R)=\prod_{p<R}p$. For an integer $X$ put $L=\log X$,
$R=\exp(L^{1/10})$ and
\[
 \Lambda^\sharp(n)=\rho_{P(R)}(n),\qquad
 \Omega_X(n)=\Lambda(n)-\Lambda^\sharp(n),
\]
where $\Lambda$ is the von Mangoldt function.
The main analytic assertion is the following estimate for
$s=1$, $F(x,y)=e(bx+cy)$ and fixed $b,c\in\Z$,
\begin{equation}\label{eq:dyadic}
 \sup_{Z\in\T^2}\abs{\sum_{X<n\le2X}\Omega_X(n)F(T_g^nZ)}=o(X).
\end{equation}
It holds uniformly for compact families with the stated Fourier
and mean bounds, independently of the rational eigenvalues.
For M\"obius disjointness, de Faveri \cite[Theorem~1]{dF} treated
$C^{1,\eta}$ skew products for every $\eta>0$. In \eqref{eq:dyadic}
the second weight records the bias of primes towards reduced
residue classes. Kanigowski, Lema\'nczyk and Radziwi{\l}{\l}
\cite[Section~1.6 and Proposition~6.1]{KLR} allow a choice between
a convergent denominator and an auxiliary prime multiple in a
reduced residue average. Lemma~\ref{lem:sift} gives the estimate
at the original denominator. For systems with several invariant
probabilities we use the same argument to reduce the sieve weight
to $\rho_{\mathfrak m(T)}$.

For \eqref{eq:dyadic} we truncate the additive transfer at a
convergent denominator $m$. Rational approximations to $\alpha$
and $\lambda=c\mu_g$ express the observable along the orbit as
a function of a residue class and a real variable. We estimate
the nonprincipal characters by a hybrid mean square. The
principal character gives the same main term for both weights.

Let $r$ precede $m$. If $m$ is large compared with $r$, the frequencies
divisible by $r$ give a periodic primitive. We estimate the resulting
prime sums in short intervals and by Vaughan's identity. In a
bilinear sum, a shift of the column index by a multiple of $r$
preserves the residue of each product. The argument of the transfer
function still varies. A second convergent isolates its variation
in one more periodic function. The resulting estimate reduces to a count
of pairs of Fourier frequencies. Section~\ref{sec:small-P} treats
the case of small $r$ when the period is too short for the
quadratic approximation on prime intervals.

\paragraph{Parameters.}
We use case A for Theorem~\ref{thm:main}, case D for
Theorem~\ref{thm:dependent} and case $\mathrm{D}'$ for its proof
when $\beta>1/3$ using \cite{GMRR}. The table specifies
the lower threshold $b_*$ for $\beta$, the exponent $S$ used in
rational approximation, and the parameters $\rho,a$ of the
bilinear sums.
\begin{equation}\label{eq:exps}
 \begin{array}{c|ccccc}
 & b_*& a&S_*& S& \rho\\ \hline
 \mathrm A&1/2&1/4&4/7&4/7-12\delta&8/15\\
 \mathrm D'&1/3&1/6&2/3&2/3-6\delta&1/2\\
 \mathrm D&4/15&2/15&5/7&5/7-12\delta&1/2
 \end{array}
\end{equation}
By decreasing $\beta$ we may take $0<e_0:=\beta-b_*<10^{-3}$.
Choose $0<\delta<10^{-6}e_0$, put $L=\log X$ and write
\[
 c_1=1/7+\delta,\qquad c_2=2/15+11\delta,\qquad
 c_3=1/6+2\delta .
\]
In all three cases we have \eqref{eq:finite} and
\begin{equation}\label{eq:tailall}
 \sum_{|j|\ge K}|a_j|^2\ll K^{-2\sigma},\qquad
 \sigma=\begin{cases}1/2+\beta&\text{in A},\\
                     1+\beta&\text{in D and $\mathrm D'$}.
         \end{cases}
\end{equation}
In A this follows by summation. In particular $1<\sigma<2$.
All implied constants may depend on the fixed character and the
common bounds in the hypotheses. We denote Euler's totient by
$\ph$, the M\"obius function by $\mu$ and the number of distinct
prime divisors of $d$ by $\omega(d)$.

\section{Rational eigenvalues and reduced residue classes}\label{sec:sift}
Let $R_\alpha x=x+\alpha$. In this section $g\colon\T\to\R^s$
is continuous. For $k\in\Z^s$ consider the equation
\begin{equation}\label{eq:rat-section}
 e(k\cdot g(x))=\zeta\,\xi(x+\alpha)\overline{\xi(x)}
 \quad\text{a.e.},
\end{equation}
where $\zeta$ is a root of unity and $\xi$ is measurable with
$|\xi|=1$ almost everywhere. Let $\mathcal K$ be the set of $k$
for which this equation is soluble.

\begin{lemma}\label{lem:rational}
For each $k\in\mathcal K$ the root $\zeta=\zeta_k$ is unique.
The map $k\mapsto\zeta_k$ is a homomorphism on the subgroup
$\mathcal K\le\Z^s$ with image the group of rational eigenvalues
of $T=T_g$. The image has finite order $t=t(T)$.
Every $T^D$-invariant probability, $D\ge1$, is invariant under
$T^{\gcd(D,t)}$. Unique ergodicity of $T$ is equivalent to
$\mathcal K=\{0\}$ and implies unique ergodicity of every positive power.
\end{lemma}
\begin{proof}
The quotient of two solutions at the same $k$ is an eigenfunction
of $R_\alpha$ with a rational eigenvalue, hence constant by
irrationality. Products and conjugates give the homomorphism.
In the vertical subspace $e(k\cdot y)L^2(\T)$ the eigenfunction
corresponding to \eqref{eq:rat-section} is
$e(k\cdot y)\bar\xi(x)$. Conversely an eigenfunction with eigenvalue a root of unity
has a nonzero projection onto one of these subspaces. Its coefficient
has constant modulus by ergodicity of $R_\alpha$, and normalization
gives the equation. The image is finite because $\mathcal K$
is finitely generated and all the generators have finite order
in the image.

Let $\nu$ be a $T^D$-invariant probability. It projects to
Lebesgue measure by unique ergodicity of $R_\alpha^D$.
Disintegrate it as $\dd x\,\dd\nu_x(y)$ and put
$u_k(x)=\int e(k\cdot y)\dd\nu_x(y)$. Then
\[
 u_k(x+D\alpha)=e(k\cdot S_Dg(x))u_k(x).
\]
If $u_k$ is nonzero in $L^2$, its modulus is a positive constant.
The function
$e(k\cdot g(x))u_k(x)/u_k(x+\alpha)$ is invariant under
$R_\alpha^D$ by the displayed relation. Its constant value
$\zeta$ satisfies $\zeta^D=1$ by multiplication over $D$ iterates.
Equation~\eqref{eq:rat-section} gives $\zeta^t=1$ as well.
Each conditional coefficient therefore satisfies the invariance
relation for $\gcd(D,t)$ iterates. This proves the measure assertion.

If $\mathcal K=\{0\}$, all nonconstant conditional coefficients
vanish, so $\nu=m_{s+1}$. If $0\ne k\in\mathcal K$, the $t$th
power of $e(k\cdot y)\bar\xi(x)$ is a nonconstant invariant
function. Haar measure is then nonergodic, completing the proof.
\end{proof}

\subsection{Removing large prime factors from a sieve modulus}
Put $R_d=d/\ph(d)$ and $\ell(d)=\log\log(100d)$.
We use $R_d\ll\ell(d)$, by Mertens' product estimate for primes up
to $\log(100d)$ and the bound $\omega(d)\ll\log(2d)$ for the others.

\begin{lemma}\label{lem:sift}
Suppose $g$ is $1/2$-H\"older. Fix an integer $l\ge1$, a character
$F(x,y)=e(bx+c\cdot y)$ and a sufficiently large $B$.
If $\ell(d)\le2(\log N)^{1/4}$, there exists $d'\mid d$ with
$\ell(d')\le B$, containing every prime factor of $d$ up to $B$,
such that
\begin{equation}\label{eq:sieve-removal}
 \sup_{Z\in\T^{s+1},\ b_0\in\Z}
 \abs{\frac1N\sum_{0\le n<N}
    (\rho_d-\rho_{d'})(n+b_0)F(T_g^{ln}Z)}\ll B^{-2}.
\end{equation}
The bound is uniform for a common H\"older seminorm and fixed $F,l$.
When $T_g$ is uniquely ergodic, every continuous $F$ satisfies
\begin{equation}\label{eq:sift}
 \frac1N\sum_{0\le n<N}\rho_d(n+b_0)F(T_g^{ln}Z)
      =\int F\dd m_{s+1}+o(1)
\end{equation}
uniformly in $Z$, $b_0\in\Z$ and $d$ in this range. The convergence
is uniform on each fixed compact family of uniquely ergodic
extensions with uniformly bounded $1/2$-H\"older seminorms.
\end{lemma}
\begin{proof}
Write $\ell=\ell(d)$, suppose $\ell>B$, take $k=32$,
$J=\lceil\ell^8\rceil$, $z=J^{2k}$, and put
\[
 u=\prod_{p\mid d,\ p\le z}p,\qquad
 v=\prod_{p\mid d,\ p>z}p,\qquad
 w=\rho_d-\rho_u=\rho_u(\rho_v-1).
\]
For any $|z_j|\le1$ and integer $b_0$ we claim that
\begin{equation}\label{eq:moment}
 \frac1N\sum_{0\le n<N}
 \abs{\frac1J\sum_{0\le j<J}w(n+b_0+j)z_j}^{2k}
 \ll \ell^{2k}\big(J^{-k}+z^{-1}+(\log N)^{-1000}\big).
\end{equation}
For each tuple in the expansion, its interval mean can be replaced
by its complete mean modulo $uv$ with error
$O_k(\ell^{2k}(\log N)^{-1000})$. After expanding the subtractions
this reduces to counting integers avoiding at most $2k$ specified
classes at each $p\mid d$. The interval proportion and the complete
proportion differ by $O_k((\log N)^{-1000})$. Indeed discard primes
above $Y=\exp((\log N)^{1/2})$ at cost
$O_k(\log(2d)(Y^{-1}+N^{-1}))$, negligible since
$\log d\le\exp(2(\log N)^{1/4})$.
Use the two consecutive Bonferroni bounds at orders
$M_1=\lfloor(\log\log N)^2\rfloor$ and $M_1-1$.

Their complete means differ by at most
$(2k\sum_{p\le Y}1/p)^{M_1}/M_1!$, smaller than any fixed negative
power of $\log N$. For either bound the discrepancy between the two
means is $O((1+2kY)^{M_1}/N)=N^{-1+o(1)}$ by counting individual
classes using the Chinese remainder theorem.

At most $O_k(J^k)$ tuples have no singleton shift. These cost
$O_k(\ell^{2k})$ each in the complete mean. For any other tuple
separate the $u$ and $v$ parts by the Chinese remainder theorem.
The first costs at most $R_u^{2k}$. In expanding the second part,
a product of $s$ factors $\rho_v$ with $t$ distinct shifts has mean
\[
 R_v^{s-t}\prod_{p\mid v}\frac{1-t/p}{(1-1/p)^t}
 =R_v^{s-t}(1+O_k(1/z)).
\]
Indeed $p>z>J$, and $\sum_{p>z}1/p^2\ll1/z$.
Pair subsets by toggling a chosen singleton. The leading terms cancel
because $s-t$ is unchanged and the signs are opposite. This proves
\eqref{eq:moment}.

Average the expression in \eqref{eq:sift} with weight $w$ over the translates
$0\le j<J$, moving both factors, at cost $O(J\ell/N)$. At each $n$
the list of values $F(T_g^{lj}T_g^{ln}Z)$ for $0\le j<J$ is within
$1/J$ in maximum norm of one of $O_{F,g,l}(J^5)$ lists. Use a grid
of mesh $c_0J^{-4}$ in $x$ and $c_0J^{-1}$ in the single
coordinate $c\cdot y\bmod1$, since $c\cdot S_{lj}g$ has $1/2$-H\"older seminorm $O_{g,l}(J)$.

Choose $c_0$ sufficiently small. The cost is $O(\ell/J)$.
Put the maximum over the lists inside the mean over $n$, take
the $2k$th power mean and bound the maximum by the sum of these
powers. By \eqref{eq:moment} the result is
\[
 \ll \ell J^{5/(2k)}
     \big(J^{-1/2}+z^{-1/(2k)}+(\log N)^{-1000/(2k)}\big)
 \ll\ell^{-2}.
\]
Thus changing $d$ to $u$ in \eqref{eq:sift} costs $O(\ell^{-2})$.
As $\ell(u)\le\log(\log100+z\log z)\ll\log\ell$, it is at most
$\ell/2$ for $\ell$ above the fixed threshold $B$.
Iterate while $\ell>B$. At each step $z\ge B$, so all the required
prime factors survive. Reading the successive values of $\ell$
backwards gives total error $O(B^{-2})$, including the case
$d'=d$ if $\ell(d)\le B$.

For fixed $B$ there are finitely many terminal moduli.
Under unique ergodicity, separate the classes modulo $d'$ and
apply the uniform ergodic theorem to $T_g^{ld'}$ using
Lemma~\ref{lem:rational}. This estimate is uniform on compact
families by the weak limit argument in Corollary~\ref{cor:regularity}.
Let $N$ and then $B$ tend to infinity. Taking $F=1$ bounds the
total masses, so uniform trigonometric approximation gives
\eqref{eq:sift} for every continuous $F$.
\end{proof}

\subsection{An elementary estimate for the sieve weight}
Here and below $L,R,\Lambda^\sharp,\Omega_X$ are as in
Section~\ref{sec:goals}. Mertens' estimate gives
$\|\Lambda^\sharp\|_\infty=R_{P(R)}\ll L^{1/10}$.
For each fixed $A>0$, on $X<n\le2X$ we have
\begin{equation}\label{eq:truncsieve}
 \Lambda^\sharp(n)=\sum_{d\mid n}\lambda_d+\epsilon_n,\qquad
 \sum_{X<n\le2X}|\epsilon_n|\ll_A XL^{-A},
 \qquad
 \lambda_d=R_{P(R)}\mu(d)\one_{d\mid P(R),\ \omega(d)\le M_1},
\end{equation}
where $M_1=\lfloor(\log L)^2\rfloor$. In particular the
coefficients vanish for $d>R^{M_1}=X^{o(1)}$. We also have,
uniformly for $1\le q\le X$, $a\in\Z$ and intervals $I$ of
at least $X^{1/100}$ consecutive integers,
\begin{equation}\label{eq:sieve-line}
 \frac1{|I|}\#\{j\in I:p\nmid a+qj\text{ for all }p<R,\ p\nmid q\}
 =\prod_{\substack{p<R\\p\nmid q}}(1-1/p)+O_A(L^{-A}).
\end{equation}
Indeed each prime in the product excludes one class of $j$.
As in Lemma~\ref{lem:sift}, the Bonferroni bounds of orders
$M_1-1,M_1$ differ in mean by at most
\[
 \frac{(\sum_{p<R}1/p)^{M_1}}{M_1!}
                   +O(R^{M_1}/|I|)\ll_A L^{-A}.
\]
This proves \eqref{eq:sieve-line}. For \eqref{eq:truncsieve}
take $q=1$, multiply the difference of the bounds by $R_{P(R)}$
and increase $A$.

We shall use $\sum_{X<n\le2X}|\Omega_X(n)|\ll X$ by
\eqref{eq:sieve-line} and Chebyshev's estimate. Also
\begin{equation}\label{eq:nonunit}
 \sum_{\substack{X<n\le2X\\(n,q)>1}}
     \big(\Lambda(n)+\Lambda^\sharp(n)\big)\ll_A XL^{-A}
 \qquad(1\le q\le X).
\end{equation}
For $\Lambda$ only prime powers over the primes dividing $q$
contribute, with total weight at most $\omega(q)\log(2X)$.
For $\Lambda^\sharp$ it suffices to count multiples of each
prime $p\mid q$ with $p\ge R$, giving
$O(L^{1/10}\omega(q)(1+X/R))$.

\section{Fourier approximation of the orbit and character sums}\label{sec:graphs}
In Sections~\ref{sec:graphs}--\ref{sec:small-P} we prove
\eqref{eq:dyadic}. Take $s=1$, $Z=(x,y)$ and
$F(x,y)=e(bx+cy)$ with fixed $b,c\in\Z$. Write $\lambda=c\mu_g$.
All orbit estimates are uniform on compact families as in either
theorem, with the condition on $\mathfrak m(T)$ omitted.
In particular, in each such family the distance of $\alpha$ to any
finite set of rationals is bounded below by a positive constant.
We use the Fourier bound \eqref{eq:finite}. It implies
\begin{equation}\label{eq:fourier}
 |g(t+h)-g(t)|\ll |h|^\beta\qquad(0<|h|\le1)
\end{equation}
by splitting at $1/|h|$.
\subsection{Selection of two consecutive denominators}
First take $m$ to be the least convergent denominator at least
$X^{t_0}$, where $t_0=2/3$ in A and $t_0=4/5$ in D and $\mathrm D'$.
Let $r$ be its predecessor. Whenever
\[
 r\ge X^S\qquad\text{and}\qquad m<X^{-\delta}r^{1+\beta},
\]
replace $m$ by $r$ and take its predecessor for the new $r$.
At the end of this process
\begin{equation}\label{eq:choice}
 m\ge X^S,\quad r<X^{t_0},\qquad
 r\ge X^S\ \Longrightarrow\ m\ge X^{-\delta}r^{1+\beta}.
\end{equation}
In particular $r\to\infty$ uniformly. Otherwise $p/r$ would range
over a finite set with $|r\alpha-p|<1/m\to0$.
For the resulting convergent $p/r$ put
\[
 \gamma=\alpha-p/r,\qquad U=(r|\gamma|)^{-1}\in(m,m+r).
\]

For any convergent denominator $k$ let
\[
 g_{<k}(t)=\sum_{0<|j|<k} a_j e(jt),\qquad
 U_k(t)=\sum_{0<|j|<k}\frac{a_j e(jt)}{e(j\alpha)-1},\qquad
 \Phi_k(t)=bt+cU_k(t).
\]
The constant coefficient is excluded. The real function $U_k$
satisfies $U_k(t+\alpha)-U_k(t)=g_{<k}(t)$. The best approximation
property gives $\|j\alpha\|_{\T}>1/(2k)$ for $0<|j|<k$.
The points $j\alpha$, $1\le j<k$, are also mutually
$1/(2k)$-separated modulo one. We deduce
\begin{align}
 \|U_k'\|_\infty&\ll k,\qquad
 \|U_k''\|_\infty\ll k^{2-\beta}\log(2k),\label{eq:derivs}\\
 \|U_m'\|_\infty&\ll r+(m/r^\beta)\log(2m).\label{eq:refined}
\end{align}
Indeed the decreasing rearrangement of $1/\|j\alpha\|_\T$ is
$O(k/i)$ at index $i$. Pair it with $i^{-\beta}$ for the first estimate
and with $k^{1-\beta}$ for the second, using \eqref{eq:finite}.
For \eqref{eq:refined} split off $U_r$ and use $j^{-\beta}\le r^{-\beta}$ for
$r\le j<m$.

\begin{lemma}[Finite transfer]\label{lem:transfer}
Uniformly for $0\le n\le3X$ and $Z=(x,y)$ one has
\begin{equation}\label{eq:fullorbit}
 F(T_g^n Z)=e\big(c(y-U_m(x))+\Phi_m(x+n\alpha)+\lambda n\big)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
For the initial choice $m_*$ of $m$, the points $j\alpha$ on
any block of $m_*$ consecutive indices have mutual spacing at
least $1/(2m_*)$. The nearest point to zero costs at most $3X$
in the geometric sum bound and all others cost $O(m_*\log(2m_*))$
in total. Hence
\begin{align*}
 \sum_{|j|\ge m_*}|a_j|\min(3X,\|j\alpha\|_\T^{-1})
 &\ll (X+m_*\log(2m_*))\sum_{h\ge1}(h m_*)^{-1-\beta}\\
 &\ll (X+m_*\log(2m_*))m_*^{-1-\beta}=o(1),
\end{align*}
since $t_0(1+\beta)>1$.
In each replacement of a denominator $m'$ by its predecessor $r'$,
the points with $r'\le j<m'$ are also separated from zero by
$1/(2m')$. The same holds for the negative indices. Thus the extra
band costs
\[
 \ll m'\log(2m')(r')^{-1-\beta}\ll LX^{-\delta},
\]
as $m'<(r')^{1+\beta}<X^2$ in every replacement.
There are $O(L)$ such bands by the growth of the denominators.
We have proved $\|S_n(g-\mu_g-g_{<m})\|_\infty=o(1)$.
Telescoping proves \eqref{eq:fullorbit}.
\end{proof}

\subsection{A periodic primitive}
When $m/r\to\infty$ a second model is useful.
Define
\begin{align}
 A_r(t)&=r^{-1}\sum_{0\le j<r}g(t+j/r)-\mu_g,&
 G(u)&=c\int_0^u A_r(x+v\gamma)\dd v,\label{eq:primitive}\\
 f_z(w)&=e\big(c(y-U_r(x))+\Phi_r(z+pw/r)\big)
      &&(z\in\T,\ w\in\Z).\label{eq:localgraph}
\end{align}
The subscript $z$ is an independent circle argument. The function
$G$ is $U$-periodic, since its derivative has zero mean over a period.
More explicitly, $A_r(t)=\sum_{j\ne0}a_{jr}e(jrt)$,
so $G'(u)=c\sum_{j\ne0}a_{jr}e(jrx\pm ju/U)$. Thus
\begin{equation}\label{eq:primitivebounds}
 \|G'\|_\infty\ll r^{-1-\beta},\qquad
 \sup_{z,w}|\partial_z f_z(w)|\ll r,
\end{equation}
using \eqref{eq:derivs} for the graph. Also $G'$ is locally absolutely
continuous with weak derivative $G''\in L^2_{\rm loc}$. We have
\begin{align}
 \frac1U\int_0^U|G''(t)|^2\dd t
 &\ll r^{-2-2\beta} U^{-2},\label{eq:primitiveL2}\\
 \frac1U\int_0^U |G''(t+h)-G''(t)|^2\dd t
 &\ll r^{-2\sigma}U^{-2}(h/U)^{2\sigma-2}
             \quad(0<h\le U).\label{eq:primitiveinc}
\end{align}
For \eqref{eq:primitiveL2}, Parseval reduces the claim to
$\sum_{j\ne0}j^2|a_{jr}|^2\ll r^{-2-2\beta}$.
In A sum $r^{-2-2\beta}j^{-2\beta}$ over $j\ge1$.
In D and $\mathrm D'$ use \eqref{eq:tail} on each dyadic band
$K\le |j|<2K$, giving $O(r^{-2-2\beta}K^{-2\beta})$.
For \eqref{eq:primitiveinc} use
$\sum_{K\le |j|<2K}|a_{jr}|^2\ll(rK)^{-2\sigma}$
from \eqref{eq:tailall}.
The contribution is $\ll r^{-2\sigma}U^{-2}K^{2-2\sigma}
\min(1,Kh/U)^2$. Summing dyadically on the two sides of $K=U/h$
proves \eqref{eq:primitiveinc} since $1<\sigma<2$.

\begin{lemma}[Approximation by a periodic primitive]\label{lem:model}
If $m/r\to\infty$, then uniformly for $0\le n\le3X$ and $Z=(x,y)$
\begin{equation}\label{eq:global}
 F(T_g^nZ)=e(\lambda n+G(n)) f_{x+n\gamma}(n)+o(1).
\end{equation}
\end{lemma}
\begin{proof}
The frequencies below $r$ telescope exactly. If
$r\le |j|<m/2$ and $r\nmid j$, then
$\|j\alpha\|_\T\ge\|jp/r\|_\T/2$, since $|j\gamma|<1/(2r)$.
Over each block $hr\le |j|<(h+1)r$ the sum of the reciprocals
of the nonzero $\|jp/r\|_\T$ is $O(r\log(2r))$.
The contribution to $S_ng$ of these nonmultiples is thus
$O(r\log(2r)\sum_{h\ge1}(hr)^{-1-\beta})=o(1)$.
If $r\mid j$ in the same range then $0<|j\gamma|<1/2$, and
\[
 \sum_{0\le i<n} e(ij\alpha)
   =\int_0^n e(vj\gamma)\dd v+O(1).
\]
This follows by subtracting the two geometric expressions, using
the boundedness of $(e(t)-1)^{-1}-(2\pi it)^{-1}$ on $0<|t|\le1/2$.
The total cost of these errors is $O(r^{-1-\beta})$.
For $m/2\le |j|<m$ spacing from zero and from one another on
each side bounds the original sum by $O(m^{-\beta}\log(2m))$.
For $|j|\ge m$ use the tail estimate of Lemma~\ref{lem:transfer}.
The part of the integral coming from $|jr|\ge m/2$ costs
\[
 \ll \sum_{|j|\ge m/(2r)}(|j|r)^{-1-\beta}\,\frac U{|j|}
        \ll U/m^{1+\beta}=o(1).
\]
These estimates give \eqref{eq:global} after exponentiating.
\end{proof}

\subsection{Character coefficients}
For a function $f$ of period $q$ let
\[
 c_\chi(f)=\avgunit{q}{v}f(v)\overline{\chi(v)}.
\]
The characters modulo $q$ are extended by zero off the units.
The principal one is denoted by $\chi_0$, and the conductor of
$\chi$ by $f_\chi$. On units, $f=\sum_\chi c_\chi(f)\chi$.

We shall use the two identities
\begin{equation}\label{eq:parseval}
 \sum_{\chi\bmod q}|c_\chi(f)|^2=\avgunit{q}{v}|f(v)|^2,\qquad
 c_{\chi_0}(f)=\frac1q\sum_{0\le v<q}\rho_q(v)f(v).
\end{equation}
Consider the sampled graph
\begin{equation}\label{eq:sample}
 f(v)=\zeta\,e\big(\Phi_k(z+p_0v/q_0)+ A_0v/q\big)
\end{equation}
where $|\zeta|\le1$, $z\in\T$, $(p_0,q_0)=1$, $A_0\in\Z$,
$k$ is a convergent denominator, $q_0\ge k/2$ and $q_0\mid q$.
The following estimate separates small primitive conductors even for
a very large sampling period.
\begin{lemma}[Dependence on the primitive conductor]\label{lem:cond}
For any fixed $A>0$ there is $B_0>0$ such that if $q\le X$,
$k\ge L^{B_0}$, and $\chi\bmod q$ has conductor $f_\chi>L^{B_0}$,
then
\begin{equation}\label{eq:cond}
 |c_\chi(f)|\ll_{A,g,b,c} L^{-A}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $P$ coprime to $q$ with $P\equiv p_0\bmod q_0$, by imposing
$P\equiv1\bmod p$ for $p\mid q$, $p\nmid q_0$.
After the substitution $j=Pv\bmod q$, it suffices, up to the factor $\zeta\chi(P)q/\ph(q)$, to bound the average of
\[
 B_j=\overline{\chi(j)}
      e\big(\Phi_k(z+j/q_0)+A_0\overline P j/q\big),
\]
where $\overline P$ denotes the inverse of $P$ modulo $q$.
For this periodic sequence bounded by
one, apply Cauchy--Schwarz to averages of $J$ translates, first to
$B_j$ and then to $B_{j+u}\overline B_j$. This gives
\begin{equation}\label{eq:twodiff}
 \left|\E_{j\bmod q}B_j\right|^4\ll \frac1J+
 \frac1{J^2}\sum_{1\le u,w<J}
 \left|\E_{j\bmod q} B_{j+u+w}\overline B_{j+u}\overline B_{j+w}B_j\right|.
\end{equation}
For example, the first step bounds the square by
$J^{-1}+2J^{-1}\sum_{1\le u<J}|\E_j B_{j+u}\overline B_j|$.
The linear phase cancels in the double difference.
The remaining phase has absolute value $O(J^2k^{2-\beta}\log(2k)/q_0^2)$,
hence $O(J^2\log(2k)/k^\beta)$
by the fundamental theorem of calculus on the real lift and
\eqref{eq:derivs}.

Write $\chi^*$ for the inducing primitive character modulo $f_\chi$.
The unnormalized complete correlation of its four translates at $0,u,w,u+w$ has
absolute value at most
\[
 8^{\omega(f_\chi)} f_\chi^{1/2}\, 2J^3
\]
by Burgess \cite[Lemma~7, $r=2$]{Burgess}. There are at least three
distinct integer shifts even if $u=w$, and every nonzero product of the
three differences from one shift is at most $2J^3$ in modulus. \par
After division by the modulus, the corresponding correlation for
$\chi\bmod q$ equals the normalized primitive correlation times
\[
 \prod_{\substack{p\mid q\\p\nmid f_\chi}}
 \left(1-\frac{\#\{0,-u,-w,-u-w\bmod p\}}p\right),
\]
where the cardinality counts distinct residues. This follows by the
Chinese remainder theorem and the convention that characters vanish
on nonunits. Consequently
\[
 |c_\chi(f)|^4\ll
 \left(\frac q{\ph(q)}\right)^4
   \bigl(J^{-1}+J^2\log(2k)/k^\beta+J^3 f_\chi^{-1/3}\bigr).
\]
Here $8^{\omega(f_\chi)}\ll f_\chi^{1/6}$.
Take $J=\lceil L^{4A+10}\rceil$ and then $B_0=100(A+2)$.
\end{proof}

\begin{remark}
The following example illustrates the dependence on the conductor.
For $q=3^j$ let $\chi$ be induced from the nonprincipal character
modulo $3$. The mean of $\chi(n)e(n/3)$ on the integers is
$i/\sqrt3$ for every $j$. Its mean on the units modulo $q$ is
$i\sqrt3/2$. The linear factor in \eqref{eq:sample} can exhibit
this correlation even for an imprimitive character of large modulus.
\end{remark}

\section{A mean square for prime Dirichlet polynomials}\label{sec:ms}
Fix a smooth function $W$ supported in $[1/2,4]$, equal to one on
$[1,3]$, and write $L=\log X$ and
\[
 \cP_\chi(t)=\sum_{n\ge1}\frac{\Lambda(n)\chi(n)}{n^{1/2+it}}W(n/X).
\]
For sets of pairs $(\chi,t)$ let $|\cdot|_*$ denote counting measure
in the character variable times Lebesgue measure in the real variable.

\begin{lemma}[Mean square outside a small exceptional set]\label{lem:ms}
Fix $S_0>0$ and $0<\delta<10^{-5}$. Take any row of the table
\begin{equation}\label{eq:three-means}
\begin{array}{c|cc}
 &Q&\kappa_0\\ \hline
 1&6/7&6/7-9\delta\\
 2&13/15-10\delta&0.72\\
 3&5/6-\delta&5/6-3\delta
\end{array}
\end{equation}
For integers $2\le q\le X^{\kappa_0}$ put
\[
 T=X^Q/q,\qquad \Delta=X^{Q-\delta/2}/q,\qquad
 \TT=[-\Delta,\Delta].
\]
There is a measurable set $\cE$ with $|\cE|_*\ll L^E$,
for some $E=E(S_0,\delta)$, such that
\begin{equation}\label{eq:ms}
 \sum_{\substack{\chi\bmod q\\\chi\ne\chi_0}}
 \int_{\substack{t\in\TT\\(\chi,t)\notin\cE}}
        |\cP_\chi(t)|^2\dd t\ll X L^{-S_0}.
\end{equation}
The estimates are uniform in $q$.
\end{lemma}

\subsection{Moment and large-value estimates}
For $A_\chi(t)=\sum_{n\le M}a_n\chi(n)n^{-it}$,
$G=\sum |a_n|^2$, and an interval $I$ of length $U$, one has
\begin{equation}\label{eq:mean}
 \sum_{\chi\bmod q}\int_I |A_\chi(t)|^2\dd t
       \ll (qU+M\log(2M))G.
\end{equation}
Indeed, expand by orthogonality. Off the diagonal the two indices are
congruent modulo $q$ and the integral is $\ll M/|m-n|$.
Use $2|a_ma_n|\le |a_m|^2+|a_n|^2$ and the harmonic sum.
For a product of a fixed number of the dyadic factors below, and
any fixed power of such a product, $G\ll L^{O(1)}$.
The coefficients are bounded by a fixed divisor function times
$n^{-1/2}L^{O(1)}$. Use $\tau_j(n)^2\le\tau_{j^2}(n)$ and
$\sum_{n\le X^{O(1)}}\tau_k(n)/n\ll_k L^k$ for fixed orders.
Here $\tau_k$ is the ordered $k$-fold divisor function.

We use the fourth moment for a smooth factor
\[
 A_\chi(t)=\sum_n \chi(n)n^{-1/2-it}V(n/N),\quad 1\ll N\ll X,
\]
with fixed smooth $V$ compactly supported in $(0,\infty)$.
For $2\le T\ll X$, $q\le X$,
\begin{equation}\label{eq:four}
 \sum_{\chi\ne\chi_0}\int_{-T}^T|A_\chi(t)|^4\dd t
       \ll_V qT L^{O(1)}.
\end{equation}
Mellin inversion shifts the contour for the smooth weight to real
part zero, using the holomorphy of the nonprincipal $L$-functions.
Minkowski's inequality, rapid decay of the Mellin transform and the
hybrid fourth moment for $L(1/2+it,\chi)$
\cite[Lemma~4]{GMRR} give \eqref{eq:four}, using
$[-T-|u|,T+|u|]$ after a shift by $u$.
A factor $\log n$ costs at most a fixed power of $L$ by writing
$\log n=\log N+\log(n/N)$.

Here is the restricted large-value bound we need. Suppose $A_\chi$
as in \eqref{eq:mean} is supported on $n\asymp M$ with fixed
comparability constants, $G\ll L^{O(1)}$, $2\le T\ll X$, $q\le X$.
For fixed $\kappa>0$ and
\[
 V_0^2\ge X^\kappa(qT)^{1/2}
\]
we have
\begin{equation}\label{eq:high}
 \left|\{(\chi,t): |t|\le T,\ |A_\chi(t)|\ge V_0\}\right|_*
       \ll M L^{O(1)} V_0^{-2}.
\end{equation}
To see this, select pairs separated by at least one in $t$ for each
fixed character. For $R$ selected pairs, use unit phases to align
the values and apply Cauchy--Schwarz in $n$ with a smooth nonnegative
weight $w(n/M)$, $w\in C_c^\infty((0,\infty))$, equal to one on the support. This gives
\[
 R^2 V_0^2\le G\sum_{i,j}
 \left|\sum_n w(n/M)\chi_i(n)\overline{\chi_j(n)} n^{-i(t_i-t_j)}\right|.
\]
For any character $\psi\bmod q$ and $|v|\le2T$ the inner kernel is
\[
 \ll_{w,\epsilon} \one_{\psi=\chi_0}\frac M{(1+|v|)^2}
                      +(qT)^{1/2+\epsilon}.
\]
Indeed shift the Mellin integral for $L(s+iv,\psi)$ to
$\Re s=-\epsilon/2$. The possible residue gives the first term.
The primitive functional equation, Stirling's formula and absolute
convergence at $1+\epsilon/2$ give the second. For a character induced
from conductor $f$, the extra Euler factors cost at most
$2^{\omega(q)}(q/f)^{\epsilon/2}$, admissible since the primitive
bound contains $f^{1/2+\epsilon/2}$ and $2^{\omega(q)}\ll_\epsilon
q^{\epsilon/2}$. The Mellin transform decays faster than any fixed power.
The first term sums to $O(RM)$ by spacing, and the second is absorbed
on choosing $\epsilon$ small compared with $\kappa$.
Thus $R\ll GM/V_0^2$. Maximal separated subsets cover the set in
\eqref{eq:high} by intervals of bounded length for each character.

\subsection{Decomposition and a common exceptional set}
\begin{proof}[Proof of Lemma~\ref{lem:ms}]
Use Heath--Brown's identity with three
M\"obius variables cut at $Z=(4X)^{1/3}$. Explicitly, let
$u(n)=\mu(n)\one_{n\le Z}$, $\mathbf 1(n)=1$ and let $I_1$ be the
identity of Dirichlet convolution. For $n\le4X$,
\[
 \Lambda(n)=\sum_{j=1}^3(-1)^{j-1}\binom{3}{j}
        (u^{*j}*\mathbf 1^{*(j-1)}*\log)(n).
\]
This follows by expanding $\Lambda*(I_1-u*\mathbf 1)^{*3}$, which
vanishes there by support, and using $\Lambda*\mathbf 1=\log$.
Insert a fixed smooth dyadic partition on each variable. Only
$O(L^6)$ tuples with $\prod_i N_i\asymp X$ can contribute.
There are at most six factors of the form
\[
 D_{i,\chi}(t)=\sum_{n\asymp N_i}
      b_i(n)V_i(n/N_i)\chi(n)n^{-1/2-it},
 \qquad b_i(n)\in\{1,\log n,\mu(n)\one_{n\le Z}\},
\]
where each $b_i$ denotes one of the three sequences.
The individual $V_i$ are from a fixed finite family. A M\"obius factor
has $N_i\ll X^{1/3}$. Mellin inversion of the external $W$ now
leaves products of these factors at a common shift $t+u'$.
We may restrict to $|u'|\le L^2$ at cost $O(XL^{-S_0-10})$ in
the total mean square. Indeed, for every shift, \eqref{eq:mean} on
the translate of $\TT$ bounds the second moment of the product by
$XL^{O(1)}$. Apply Minkowski's inequality and rapid decay of the
Mellin transform of $W$. Since $Q-\kappa_0\ge2\delta$,
\[
 T-\Delta=T(1-X^{-\delta/2})\ge X^{2\delta}(1-X^{-\delta/2})>L^2
\]
for large $X$. All retained heights therefore satisfy $|t+u'|\le T$.
We work at the translated height, again denoted by $t$.
The fixed logarithmic losses outside the exceptional set, including
the count of dyadic tuples, are independent of the saving parameter
$A$ below.

If any individual length $N_i\ge X^{0.435}$ occurs, that factor
is smooth. Cauchy--Schwarz, \eqref{eq:four} and \eqref{eq:mean}
on the square of the remaining product bound the integral over the
whole translated range, summed over nonprincipal characters, by
\[
 \ll L^{O(1)}
   \left(X^Q\big(X^Q+(X/N_i)^2\big)\right)^{1/2}
 \ll X^{599/600}L^{O(1)},
\]
since $1+Q/2-0.435\le599/600$.
Here and below a length denotes the scale of the support, up to
constant factors.

For all other tuples combine the two shortest factors into their
product as long as the shortest length is below $X^{0.10}$.
The resulting coefficients are Dirichlet convolutions and lengths
multiply. To verify the stopping range write the ordered exponents
of the current lengths as $m_1\le\cdots\le m_k$, with sum
$1+O(1/L)$. If $m_1<0.10$ and all exponents are below $0.435$, then
$k\ge4$ and
\[
 m_1+m_2\le m_1+(1-m_1+O(1/L))/3\le0.40+O(1/L)<0.435 .
\]
Consequently each final product factor $F_{i,\chi}$ has length
$M_i=X^{m_i}$ with $0.10\le m_i<0.435$. There are at most six such
factors, determined before any choice of a height or a character.

For every final factor mark the pairs with $|t|\le T$ at which
$|F_{i,\chi}(t)|>\sqrt{M_i}L^{-A}$, where $A$ is a large fixed
constant. Include the neighborhoods of real radius $L^2$ of these points, for the
same character, in $\cE$. Its measure is $L^{O_A(1)}$. In fact,
apply \eqref{eq:mean} on $[-3X,3X]$ to $F_{i,\chi}^{20}$. Since
$M_i^{20}\ge X^2$, the moment is at most $M_i^{20}L^{O(1)}$.
Even at half the marking threshold the measure is therefore
$O(L^{40A+O(1)})$. By the product rule and the trivial bounds on
the original factors, only one of which can have a logarithmic
weight, $|F_{i,\chi}'|\ll\sqrt{M_i}L^2$. Around every marked point
an interval of radius $cL^{-A-2}$ stays above half the threshold
for a sufficiently small fixed $c>0$. Taking a maximal disjoint
subfamily for each character bounds the total measure after
enlargement by an additional factor $O(L^{A+4})$. Summing over the
$O(L^6)$ tuples proves the asserted bound for $\cE$.

For any retained shift, the translate of the complement of $\cE$
in the original range satisfies
\begin{equation}\label{eq:typ}
    |F_{i,\chi}(t)|\le\sqrt{M_i}L^{-A}
       \qquad\text{for every final factor}.
\end{equation}
If some $m_i\le1-Q$, take this bound on that factor and
\eqref{eq:mean} on the remaining product. Since $X/M_i\ge X^Q$
the result is $\ll XL^{O(1)-2A}$.

\paragraph{The remaining lengths.}\label{sec:full}
Suppose now that $1-Q<m_i<0.435$ for all $i$. Where all factors
have modulus at most one the integral is $O(qT)$. Otherwise choose
an index $j$ attaining
\[
 u_*=\min_i\frac{\log(\sqrt{M_i}/|F_{i,\chi}(t)|)}{\log M_i},
\]
interpreting a zero factor as giving $+\infty$. By \eqref{eq:typ},
$0<u_*<1/2$. Separate the choices of $j$ and split $u_*$ into bins
of width $1/L$, writing $u$ for a bin's lower endpoint. Within
the bin we have
\[
 \prod_i |F_{i,\chi}(t)|^2\ll X^{1-2u},\qquad
 u\ge A\log L/L-1/L .
\]
Put $m=m_j$, $g=\lfloor(1-\delta)/m\rfloor$, $v=gm$ and $N=X^v$.
Since $2/15<m<0.435$, we have $2\le g\le7$ and
\[
 \frac{g}{g+1}(1-\delta)<v\le1-\delta,\qquad
 |F_{j,\chi}(t)^g|\gg X^{v(1/2-u)} .
\]
The bin width changes the lower bound by at most a fixed factor.
All rows satisfy $Q\le7/8-\delta$.

If $u\le0.15$, the squared threshold has exponent at least
$0.70v>Q/2+0.02$. Thus \eqref{eq:high} applies with $\kappa=0.02$.
It bounds the measure by $L^{O(1)}X^{2vu}$, so the integral in
the bin is $\ll XL^{O(1)-2\delta A}$.

\paragraph{Intermediate values.}
Suppose $u>0.15$. Apply \eqref{eq:mean} and the hybrid large-value
estimate in \cite[Lemma~2]{GMRR} to $F_{j,\chi}^g$, of length $\asymp N$,
at a threshold $V_1\asymp X^{v(1/2-u)}$.
The first estimate bounds the measure by
$L^{O(1)}(N+X^Q)V_1^{-2}$.
For the second, insert $\one_{(n,q)=1}$ into the coefficients
and group the characters by conductor $f\mid q$, replacing them
by their distinct primitive inducing characters modulo $f$.
The sum of squared coefficients stays $\ll L^{O(1)}$.
Select one point from each occupied half-open unit interval
$[k,k+1)$ for each character and separate the two parities of $k$,
so the heights for a fixed character are $1$-separated.
The cited estimate bounds the measure by
\[
 L^{O(1)}\sum_{f\mid q}\left(N V_1^{-2}+fT N V_1^{-6}\right).
\]
For the measure $R$ of the bin, taking the smaller bound gives
\[
 RX^{-2u}\ll X^{o(1)}\left(X^{-2u(1-v)}+X^{H(v,u)}\right)
\]
since $\tau_2(q)=X^{o(1)}$, where
\[
 H(v,u)=\min\{Q-v-2u(1-v),\,Q-2v+(6v-2)u\}.
\]
Here $RX^{-2u}$ bounds the contribution divided by $X$ up to
a constant factor.
The first exponent is at most $-0.30\delta$.
The two affine functions of $u$ meet at $1/4$, one decreasing
and the other increasing. Hence
\[
 H(v,u)\le Q-1/2-v/2 .
\]
In row 3 this is at most $-2\delta/3$ since $v>2(1-\delta)/3$.
In rows 1 and 2 it is at most $-5\delta/8$ if
$v\ge3(1-\delta)/4$. For $u\ge1/3$ the first function in the
minimum gives $H(v,u)\le Q-2/3-v/3\le-1/72$ in every row.

\paragraph{Short Dirichlet polynomials in rows 1 and 2.}
This leaves $g=2$, $(1-\delta)/3<m<3/8$ and $0.15<u<1/3$.
We apply Wang and Li \cite[Theorem~1, (1.4)--(1.5)]{WL} directly
to $F_{j,\chi}$, of length $P=X^m\le\sqrt B$ with $B=qT=X^Q$.
In their notation take $K=\mathbb Q$, $\mathfrak c=\Z$,
$\mathfrak q=(q)$, $s_{\mathfrak c}=1$, $\lambda=0$,
$\mathbf S=P$ and $\mathbf U=T$. Thus $\mathcal B=B$.
Use only positive integers and reflect the height.
Writing $F_{j,\chi}(t)=\sum_{n\asymp P}a_n\chi(n)n^{-it}$,
take the coefficients in (1.4) to be $\sqrt P\,a_n/C_X$,
where $C_X\ge1$ is a common $X^{o(1)}$ making their moduli at most
one. Such a choice follows from the divisor bound.
The resulting polynomial at height $-t$ is
$P^{it}F_{j,\chi}(t)/C_X$, so we may take the threshold
$V=X^{m(1/2-u)-o(1)}$.
All characters are allowed. Selecting separated points as above
and using the second alternative in the minimum in (1.5) gives
\[
 RV^6\ll X^{o(1)}
   \left(P^2V^2+B^{3/4}P+BP^{2/3}V^{-2}\right).
\]
For $RX^{-2u}$ the corresponding exponents, up to $o(1)$, satisfy
\begin{align*}
 -2u(1-2m)&\le-0.075,\\
 3Q/4+(6u-2)m-2u&\le-1/96,\\
 Q+(8u-10/3)m-2u&\le-1/72.
\end{align*}
For the last two inequalities use $Q\le7/8-\delta$ and
$m\ge(1-\delta)/3$, and then $u\le1/3$ in the last one.

There are $O(L)$ bins for each of the boundedly many choices of $j$.
Summing the dyadic contributions by Minkowski's inequality and
integrating the retained shifts against the Mellin transform of $W$
cost only fixed powers of $L$ independent of $A$. Taking $A$
sufficiently large in terms of $S_0$ and $\delta$ gives \eqref{eq:ms}.
\end{proof}

\section{A comparison on varying residue classes}\label{sec:mellin}
We compare the principal components of the two weights by
short-interval estimates. For the remaining components of
$\Lambda$ we apply the mean square of Section~\ref{sec:ms}.

\begin{lemma}\label{lem:test}
Take any pair $(Q,\kappa_0)$ of Lemma~\ref{lem:ms}.
Let $2\le q\le X^{\kappa_0}$ and let $h_u(v)$ have the form
\eqref{eq:sample} with $k,q,q_0,p_0,A_0$ independent of $u$ and
$z,\zeta$ allowed to vary with $u\in[X,2X]$.
There is a constant $B_0$ depending on $\delta$ for which the
following holds. Suppose $k\ge L^{B_0}$,
$h$ is continuously differentiable in $u$, and
\begin{equation}\label{eq:drift}
 \sup_{u,v}|\partial_u h_u(v)|
       \ll \min\{X^{-0.17},X^{Q-1-\delta}L/q\}.
\end{equation}
Then $\sum_{X<n\le2X}\Omega_X(n) h_n(n)=o(X)$.
\end{lemma}
\begin{proof}
Write $C(u)=c_{\chi_0}(h_u)$. We first show
\begin{equation}\label{eq:bothmeans}
 \sum_{X<n\le2X}\Lambda^\sharp(n) h_n(n)
  =\int_X^{2X} C(u)\dd u+o(X)
  =\sum_{X<n\le2X}\Lambda(n) C(n)+o(X).
\end{equation}
For the first equality discard nonunits by \eqref{eq:nonunit}.
Split the range into intervals of length $q\lceil X^{1/20}\rceil$
and a final remainder. The remainder costs $o(X)$ since
$q\le X^{13/15}$ and $\Lambda^\sharp\ll L^{1/10}$.
On each full interval freeze $u$ at the left endpoint, at cost
$O(X^{Q-1+1/20-\delta}L)=o(1)$ per unit of mass.
On a reduced residue class $v\bmod q$, the mean of the sieve
weight on that interval is, by \eqref{eq:sieve-line},
\[
 R_{P(R)}\prod_{\substack{p<R\\p\nmid q}}(1-1/p)+O(L^{-10})
 =R_q\big(1+O(\omega(q)/R)\big)+O(L^{-10}).
\]
Summing over $v$ gives the stated integral by \eqref{eq:drift}.

For the second equality take $H=X^{0.168}$.
Zaccagnini's theorem \cite[Theorem, p.~225]{Zac}, with
$\epsilon(x)=0$, gives
\[
 \int_X^{2X}
   \abs{\pi(u)-\pi(u-H)-\frac H{\log u}}^2\dd u
    =o(XH^2/L^2).
\]
Consequently
\[
 \int_X^{2X}\abs{\frac1H\sum_{u-H<n\le u}\Lambda(n)-1}\dd u=o(X).
\]
Indeed use Cauchy--Schwarz, replace $\log u$ by $\log p$
at cost $O(H/X)$ per prime, and use the total weight
$O(\sqrt X L^2)$ of proper prime powers up to $2X$.
Multiply by $C(u)$, interchange the sum and the integral and
replace $C(u)$ by $C(n)$. The error is
$O(XHX^{-0.17}+HL)=o(X)$ by \eqref{eq:drift}, including the
two ends. This proves \eqref{eq:bothmeans}.

It remains to treat the nonprincipal characters in the expansion
of $h_n$ on the units with weight $\Lambda$. Throughout the rest
of the proof sums over $\chi$ exclude $\chi_0$. By \eqref{eq:nonunit}
the restriction to units in the principal term changes the
answer by $o(X)$.
Take a smooth $0\le w\le1$ supported
in $[0,1]$, equal to one on $[L^{-2},1-L^{-2}]$ and satisfying
$\|w'\|_\infty\ll L^2$. Inserting $w((n-X)/X)$ costs $O(X/L)$
because the combined nonprincipal sum is bounded by two.
Put
\[
 B_\chi(u)=w((u-X)/X)c_\chi(h_u),\quad
 \mathcal D=u\frac{d}{du}+\frac12,\quad
 \|B\|_2^2=\sum_\chi\int_0^\infty |B_\chi(u)|^2\dd u
\]
with $B$ extended by zero outside $[X,2X]$.
Set $\Delta=X^{Q-\delta/2}/q$ and $\TT=[-\Delta,\Delta]$.
By \eqref{eq:parseval} applied to both the weights and their
derivatives, and by \eqref{eq:drift}, we have
\begin{equation}\label{eq:dermellin}
 \|B\|_2\ll\sqrt X,\qquad
 \frac{\|\mathcal D B\|_2}{\Delta}
 \ll\frac{\sqrt X}{\Delta}\left(L^2+\frac{X^{Q-\delta}L}q\right)
 \ll\sqrt X L^{-5}.
\end{equation}
Use Lemma~\ref{lem:ms} with $S_0=10$. Fix $A>E+2$ and take
$B_0$ from Lemma~\ref{lem:cond} for this $A$. For $k\ge L^{B_0}$,
\begin{equation}\label{eq:condmellin}
 \sup_u|B_\chi(u)|\ll_A L^{-A}\qquad(f_\chi>L^{B_0}).
\end{equation}

We also need the small-conductor estimate, valid for all fixed
$A,B_0>0$,
\begin{equation}\label{eq:mellin-small}
 \sup_{|t|\le X}|\cP_\chi(t)|\ll_{A,B_0,W}\sqrt X L^{-A}
            \qquad(\chi\ne\chi_0,\ f_\chi\le L^{B_0}).
\end{equation}
Replacing $\chi$ by its inducing primitive character $\chi^*$ of
conductor $f=f_\chi$ costs $O(X^{-1/2}\log q)$. Only prime powers
over primes dividing $q$ can change, with at most four such powers
per prime in $[X/2,4X]$.
Take $A_1>A+B_0+5$. For $L^{A_1}\le |t|\le X$ use
\cite[Lemma 3.9(iii)]{MSTT} with exponent $A_1$, $T_0=L^{A_1}$,
$\varepsilon=1/12$ and $P=X/2,X,2X$ successively.
The prime sums of $\chi^*(p)p^{-1/2-it}$ on every subinterval
of $[P,2P]$ are $\ll\sqrt X L^{-A_1}$. Partial summation with
$(\log p)W(p/X)$ costs $O_W(L)$ and higher prime powers contribute
$O(L^2)$.

For $|t|<L^{A_1}$ we detail the use of \cite[Eq.~(1.13)]{MSTT},
which is stated for $\mu$. By $\Lambda=\mu*\log$, for $z\asymp X$
we have
\[
 \sum_{n\le z}\Lambda(n)\chi^*(n)
 =\sum_{dm\le z}\mu(d)\chi^*(d)\chi^*(m)\log m
 \ll_K f\sqrt z L + fz L^{2-K}
\]
for any fixed $K>0$. Indeed for $d\le\sqrt z$ the inner sum over
$m$ is $O(fL)$ by periodic cancellation and partial summation.
For $d>\sqrt z$ fix $m\le\sqrt z$ and split the $d$-sum into
classes modulo $f$. The cited bound for $\mu$ at the two endpoints
gives $O_K(f(z/m)L^{-K})$ before multiplying by $\log m$.
Partial summation with $u^{-1/2-it}W(u/X)$, of supremum plus total
variation $O_W(X^{-1/2}(1+|t|))$, proves \eqref{eq:mellin-small}
on taking $K>A+B_0+A_1+4$.

Define
\[
 M_\chi(t)=\int_0^\infty B_\chi(u)u^{-1/2+it}\dd u.
\]
Under $u=e^v$ this is the Fourier transform with positive sign of
$e^{v/2}B_\chi(e^v)$. Its derivative before transformation is
$e^{v/2}(\mathcal D B_\chi)(e^v)$. Plancherel gives
\begin{equation}\label{eq:mellin-plancherel}
 \sum_\chi\int_\R |M_\chi(t)|^2\dd t=2\pi\|B\|_2^2,\qquad
 \sum_\chi\int_\R t^2|M_\chi(t)|^2\dd t
       =2\pi\|\mathcal D B\|_2^2 .
\end{equation}
In particular each transform is absolutely integrable by Cauchy--Schwarz
with weight $(1+t^2)^{-1}$. As $W(n/X)=1$ on the support of $B$,
inversion gives the exact identity
\[
 \sum_n\Lambda(n)\sum_\chi\chi(n)B_\chi(n)
    =\frac1{2\pi}\sum_\chi\int_\R \cP_\chi(t)M_\chi(t)\dd t.
\]
On $t\in\TT$ outside $\cE$ the right side is $O(XL^{-5})$ by
Cauchy--Schwarz, \eqref{eq:ms} and \eqref{eq:mellin-plancherel}.
Here the whole vector $B$ is used at once.
On the exceptional pairs in $\TT$ use the given $A,B_0$ and
$|\cE|_*\ll L^E$.
We have $|\cP_\chi(t)|\ll\sqrt X$ by Chebyshev and
$|M_\chi(t)|\ll\sqrt X$ by Cauchy--Schwarz on $[X,3X]$.
For $f_\chi\le L^{B_0}$ the first bound gains $L^{-A}$
by \eqref{eq:mellin-small}, since $\TT\subseteq[-X,X]$.
For larger conductors the second gains $L^{-A}$ by the uniform
bound \eqref{eq:condmellin} and the support of $B$. Thus these pairs cost $O(XL^{E-A})$.

It remains to bound the integral outside $\TT$. By \eqref{eq:mean},
on every interval $I$ of length $U$,
\[
 \sum_\chi\int_I|\cP_\chi(t)|^2\dd t\ll(qU+XL)L^2.
\]
Summing on $2^k\Delta\le|t|<2^{k+1}\Delta$ for $k\ge0$
gives
\[
 \sum_\chi\int_{|t|\ge\Delta}
 \frac{|\cP_\chi(t)|^2}{|t|^2}\dd t
 \ll L^2\left(\frac q\Delta+\frac{XL}{\Delta^2}\right)
 \ll \frac{XL^3}{\Delta^2}.
\]
Cauchy--Schwarz and the second identity of \eqref{eq:mellin-plancherel}
bound the total by
\[
 \ll \frac{\sqrt X L^{3/2}}{\Delta}
              \|\mathcal D B\|_2
 \ll XL^{-7/2}.
\]
This proves the lemma.
\end{proof}

\section{Rational approximations to the rotation and the mean}\label{sec:drift}
We give two applications of Lemma~\ref{lem:test}. Use the $i$th row
of \eqref{eq:three-means}, so $1-Q+\delta=c_i$, and assume
$q\le X^{\kappa_0}$.

\paragraph{Sampling the transfer at $m$.}
Suppose $P,A_0$ are integers and $P/q=p_0/q_0$ in lowest terms,
with $q_0\ge m/2$. Write $\eta=\alpha-P/q$ and
$\theta=\lambda-A_0/q$. It suffices to have
\begin{equation}\label{eq:long-samp}
 q\big(\|\Phi_m'\|_\infty|\eta|+|\theta|\big)\ll LX^{-c_i}.
\end{equation}
Indeed, set
\[
 h_u(v)=e\big(c(y-U_m(x))+u\theta+
              \Phi_m(x+u\eta+Pv/q)+A_0v/q\big).
\]
At $u=v=n$ this agrees with $F(T_g^n Z)$ up to $o(1)$ by
Lemma~\ref{lem:transfer}. Also \eqref{eq:long-samp} divided by $q$ bounds the
derivative up to a fixed factor. As $q\ge m/2\ge X^S/2$,
both bounds in \eqref{eq:drift} hold. Apply Lemma~\ref{lem:test}
with $k=m$ and use $\sum_{X<n\le2X}|\Omega_X(n)|\ll X$ to get
\eqref{eq:dyadic}.

\paragraph{Sampling at a multiple of $r$.}
For $r\mid q$, it suffices to have
\begin{equation}\label{eq:rdrift}
 \theta=\lambda-A_0/q,\qquad
 q(r^{-1-\beta}+1/U+|\theta|)\ll X^{-c_i}.
\end{equation}
Indeed $r^\beta\gg X^{c_i}$ and $m/r\to\infty$. Put
$h_u(v)=e(G(u)+u\theta+A_0v/q)f_{x+u\gamma}(v)$.
This is of the form \eqref{eq:sample} with $k=q_0=r$, and
Lemma~\ref{lem:model} gives $h_n(n)=F(T_g^n Z)+o(1)$.
Equations~\eqref{eq:primitivebounds} and $r|\gamma|=1/U$ give
the estimate
$\sup|\partial_u h_u(v)|\ll X^{-c_i}/q$.
As $\beta<0.501$ and $c_i\ge2/15$, we have
$q\ge r\gg X^{c_i/\beta}\ge X^{1/4}$, so both bounds in
\eqref{eq:drift} hold. Again Lemma~\ref{lem:test} gives
\eqref{eq:dyadic}.

\subsection{Simultaneous approximation for an arbitrary mean}
In A, when $r\ge X^S$, use Dirichlet approximation to choose
$q=sr$ with $1\le s\le\lceil X^{c_1}\rceil$ and
$\|q\lambda\|_\T\le X^{-c_1}$. We have
$q\ll X^{2/3+c_1}$ and, by \eqref{eq:choice},
\[
 q/U+q/r^{1+\beta}\ll X^{c_1+\delta-S\beta}\ll X^{-c_1},
\]
since $S\beta>2c_1+\delta$. Thus \eqref{eq:rdrift} applies in row 1.

Suppose $r<X^S$ and $m\le X^S r^\beta$.
Here \eqref{eq:refined} gives $\|\Phi_m'\|_\infty\ll X^S L$.
Apply the pigeonhole principle to multiples of $(\alpha,\lambda)$
in a rectangular grid on $\T^2$. There are integers $q,P,A_0$ with
\begin{align}
 1\le q&\le \lceil X^{S+c_1}\rceil\lceil X^{c_1}\rceil
 \le X^{6/7-9\delta},\label{eq:joint}\\
 |q\alpha-P|&\le X^{-S-c_1},\qquad |q\lambda-A_0|\le X^{-c_1}.
 \notag
\end{align}
This uses $S+2c_1=6/7-10\delta$. Write $P/q=p_0/q_0$ in
lowest terms. For $q_0\ge m/2$ use \eqref{eq:long-samp} in row 1.
If $q_0<m/2$, then
\[
 \abs{q_0p/r-p_0}\le X^{-S-c_1}+q_0/(rU)<1/r.
\]
Thus $p_0/q_0=p/r$, so $r\mid q$ and $q/(rU)\le X^{-S-c_1}$.
Since $U<m+r\ll X^Sr^\beta$, we obtain
\[
 q/U\le rX^{-S-c_1}\le X^{-c_1},\qquad
 q/r^{1+\beta}\le U r^{-\beta}X^{-S-c_1}\ll X^{-c_1}.
\]
This gives \eqref{eq:rdrift} in row 1.

Finally suppose $X^{\rho-\delta}\le r<X^S$ and $m>X^S r^\beta$.
Choose $q=sr$ with $s\le\lceil X^{c_2}\rceil$ and
$\|q\lambda\|_\T\le X^{-c_2}$. Now $q\ll X^{S+c_2}<X^{0.72}$ and
\[
 q/U+q/r^{1+\beta}\ll X^{c_2}r^{-\beta}\ll X^{-c_2}
\]
since $\beta(\rho-\delta)>2c_2$ by \eqref{eq:exps}.
This proves \eqref{eq:rdrift} in row 2.

\subsection{Approximation along the convergent denominators}
In D use row $i=1$, and in $\mathrm D'$ use row $i=3$.
Write $\kappa=\kappa_0$ for the corresponding exponent in
\eqref{eq:three-means}. In both cases
\[
  \kappa-S>c_i,\qquad S\beta>c_i+\delta,\qquad
  \kappa>4/5 .
\]
For any sufficiently large convergent denominator $d$ we can use
$q=s_0d$, since \eqref{eq:dep} gives $\|q\lambda\|_\T\ll d^{-\beta}$.
If $r\ge X^S$, take $d=r$. Then $q\ll X^{4/5}$ and
$q/U\ll X^\delta r^{-\beta}$ by \eqref{eq:choice}.
This gives \eqref{eq:rdrift}.

If $r<X^S$ and $m\le X^S r^\beta$, take the largest
convergent denominator $d\le X^\kappa/s_0$. Thus $d\ge r$
and $\|d\alpha\|_\T\le s_0 X^{-\kappa}$.
If $d\ge m$, use the convergent of denominator $d$ for $P/q$.
By \eqref{eq:refined} the left side of \eqref{eq:long-samp}
is $\ll X^{S-\kappa}L+d^{-\beta}\ll LX^{-c_i}$.
Otherwise $d=r$ and $U>m>X^\kappa/s_0$. Since $m\le X^Sr^\beta$,
we have
\[
 r^{-\beta}+q/U\ll X^{S-\kappa}\ll X^{-c_i}.
\]
This proves \eqref{eq:rdrift}.

If $X^{\rho-\delta}\le r<X^S$ and $m>X^S r^\beta$, take $d=r$.
Use row $j=2$ in D and row $j=3$ in $\mathrm D'$.
We have $q\ll X^S<X^{0.72}$ and
\[
 q/U+q/r^{1+\beta}+\|q\lambda\|_\T\ll r^{-\beta}
        \ll X^{-c_j},
\]
since $\beta(\rho-\delta)>c_j$ in each case.
This establishes \eqref{eq:rdrift} and completes these ranges.

\section{Quadratic approximation on short intervals of primes}\label{sec:short}
It remains to consider
\begin{equation}\label{eq:last}
 r<X^{\rho-\delta},\qquad m>X^S r^\beta.
\end{equation}
In particular $U>X^S r^\beta$, $m/r\to\infty$, and
\eqref{eq:global} applies. Write $Y=X/U$. In this section assume
\begin{equation}\label{eq:mr-range}
 rU>X^{0.67}\ \text{in A},\qquad
 rU>X^S\ \text{in D and $\mathrm D'$}.
\end{equation}
For D and $\mathrm D'$ this follows from \eqref{eq:last}.
If $Y<L^{10000}$, \eqref{eq:mr-range} holds in every case.
For $r$ bounded by a fixed power of $L$, Section~\ref{sec:small-P}
treats the complementary range in A.
\subsection{The short-interval input}
Let $H=\lfloor X^{1/3+\delta}\rfloor$, $R=\exp(L^{1/10})$ and
$\Lambda^\sharp=\rho_{P(R)}$. For every fixed $A>0$ we have
\begin{equation}\label{eq:short}
 \sup_{\deg P\le2}\ \sup_J
 \abs{\sum_{n\in J}(\Lambda(n)-\Lambda^\sharp(n))e(P(n))}
 \ll_A H L^{-A}
\end{equation}
for all but a set of $y_0\in[X,2X-H]$ of measure $O_A(XL^{-A})$.
Here $J$ ranges over all arithmetic progressions in
$I_{y_0}=(y_0,y_0+H]\cap\Z$, and $P$ over real polynomials.
This is \cite[Theorem 1.1(ii), (1.1), (1.4)]{MRSTT}
with $\theta=1/3$ and $\ep=\delta/2$, applied to the fixed character
$t\mapsto e(-t)$ of the degree-two filtered circle. The maximum in
\cite[(1.4)]{MRSTT} allows the progression to depend on the polynomial and the interval.
We work with real starting points to apply \eqref{eq:primitiveinc}.

For any bounded $a(n)$ the elementary averaging identity
\begin{equation}\label{eq:moving}
 \sum_{X<n\le2X}\Omega_X(n)a(n)
 =\frac1H\int_X^{2X-H}\sum_{n\in I_{y_0}}\Omega_X(n)a(n)\dd y_0
       +O(HL\|a\|_\infty)
\end{equation}
holds because every integer away from the ends occurs over
a set of starts of length $H$.

\subsection{Quadratic approximation on average}
For almost every real $y$ set
\[
 P_y(y+h)=G(y)+hG'(y)+\tfrac12 h^2G''(y).
\]
Integrating twice, we get
\[
 \sup_{0\le h\le H}|G(y+h)-P_y(y+h)|
 \le H\int_0^H |G''(y+s)-G''(y)|\dd s.
\]
By Cauchy--Schwarz in $y$ and \eqref{eq:primitiveinc}, covering
$[X,2X]$ by at most $1+X/U$ periods, we have
\begin{equation}\label{eq:short-err}
 \frac1X\int_X^{2X}\sup_{0\le h\le H}|G(y+h)-P_y(y+h)|\dd y
 \ll\frac{H^{1+\sigma}}{r^\sigma U^\sigma}\sqrt{1+\frac UX}
 \ll X^{-\delta}.
\end{equation}
For $U>X$ first decrease $U$ to $X$ in the bound.
In A use $rU>X^{0.67}$ and
$(1/3+\delta)(1+\sigma)-0.67\sigma<-0.003$.
In D and $\mathrm D'$ use $U>X^S$ and
\[
 (1/3+\delta)(1+\sigma)-S\sigma
       \le-(\sigma-1)/3+(1+13\sigma)\delta<-\delta.
\]
We apply this estimate in two forms.

\begin{lemma}\label{lem:small}
Assume \eqref{eq:last} and \eqref{eq:mr-range}. Let $B,E_1>0$
be fixed, let $\xi$ be a function of period $f\le L^B$ on $\Z$
with $|\xi|\le1$ and let $|a(u)|\le1$ on $[X,2X]$ with
Lipschitz constant $O(1/U)$. Uniformly for $\theta\in\R$,
\begin{equation}\label{eq:smallweight}
 \sum_{X<n\le2X}\Omega_X(n)\xi(n)a(n)e(G(n)+\theta n)
       \ll_{B,E_1} X L^{-E_1}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $A>B+E_1+4$ in \eqref{eq:short}. In \eqref{eq:moving}
the exceptional starts cost $O_A(XL^{1-A})$ by the pointwise
bound $|\Omega_X|\ll L$. On the other intervals replace $G$
by $P_{y_0}$ and $a(n)$ by $a(y_0)$. The total error is
$O(XL(X^{-\delta}+H/U))$ by \eqref{eq:short-err}. Apply
\eqref{eq:short} on each class modulo $f$ with the polynomial
$P_{y_0}(n)+\theta n$, at cost $O_A(fHL^{-A})$ per interval.
This proves \eqref{eq:smallweight}.
\end{proof}

In particular suppose $r\le L^{D_0}$ for some fixed $D_0>0$.
For each residue $v$ put $\xi(n)=\one_{n\equiv v\bmod r}$,
$a(u)=f_{x+u\gamma}(v)$ and $\theta=\lambda$.
The Lipschitz bound follows from \eqref{eq:primitivebounds} and
$r|\gamma|=1/U$. Sum \eqref{eq:smallweight} over $v$ with
$B=D_0$, $E_1=D_0+2$, and use \eqref{eq:global} with the
bound for the total mass of $|\Omega_X|$. This proves
\eqref{eq:dyadic} in the stated range.

\section{Bilinear sums for the transfer and its periodic primitive}\label{sec:bilin}
Assume \eqref{eq:last}, $r>L^{D_0}$. The last step is to control
\begin{equation}\label{eq:targetlast}
 \sum_{X<n\le2X}\Omega_X(n)e(G(n)+\lambda n) f_{x+n\gamma}(n).
\end{equation}
Lemma~\ref{lem:model} and the total mass bound for $|\Omega_X|$
then give \eqref{eq:dyadic}. We specify the constants in the order
in which they may be chosen. Take
\[
 C_1=100,\quad C_3=10000,\quad C_2=10C_3,\quad
 A_*=10000 .
\]
Choose $B>A_*$, larger than the threshold $B_0$ of Lemma~\ref{lem:test} and large enough for Lemma~\ref{lem:cond} with saving
$L^{-A_*}$. Lastly choose
$D_0>10^4(B+C_2)/\delta$. In particular the savings needed in
\eqref{eq:short} can be fixed after $D_0$.

\begin{lemma}\label{lem:divshort}
If $D^{0.003}\le J\ll D$, $D\le X$, then the sum of the ordinary
divisor function $\tau$ on any interval of length $O(J)$ in
$[1,O(D^2)]$ is $\ll JL$.
\end{lemma}
\begin{proof}
On $[1,CJ]$ for any fixed $C$ this follows by summing
$\lfloor CJ/d\rfloor$ over $1\le d\le CJ$. Otherwise enlarge the interval to $(z,z+H]$ with
$H\asymp J$ and $H\le z$. Apply Shiu's bound in the form
\cite[Lemma 2.17]{MSTT} with modulus one and $\ep=0.001$.
Indeed $H\ge z^\ep$ for large $D$, $\tau(p^j)\le 2^j$ and
$\tau(n)\ll_\eta n^\eta$ for every $\eta>0$. Mertens' estimate gives
$\exp(\sum_{p\le2z}2/p)\ll(\log z)^2$, as required.
\end{proof}

\subsection{Rational approximation of the linear phase}
In A write
\[
 \eta_0=\max(L^{C_2}r^{-\beta},X^{-c_2}).
\]
Suppose an integer $s$ satisfies $1\le s\le L^{C_1}$ and $\|sr\lambda\|_\T\le\eta_0$.
If $\eta_0=X^{-c_2}$, put $q=sr$ and use
\eqref{eq:rdrift} with row 2. Indeed
\[
 q\ll X^{8/15}L^{C_1},\quad
 q/U\le L^{C_1}X^{-S}r^{1-\beta}\ll X^{-0.30},\quad
 q/r^{1+\beta}\le L^{C_1-C_2}X^{-c_2}.
\]
In the other case we have $r<X^{0.27}$, since
$\beta>1/2$ and $L^{C_2}r^{-\beta}>X^{-c_2}$.

We call this latter case the major arc case. In D and $\mathrm D'$
we are always in the major arc case, taking $s=s_0$ by
\eqref{eq:dep}. In all three instances put
\begin{equation}\label{eq:major}
 q=rs,\quad \theta=\lambda-A_0/q,\qquad
 |\theta|\le L^{C_2}r^{-1-\beta},\quad r<X^{1/2-\delta},
\end{equation}
where $A_0$ is a nearest integer to $q\lambda$. The remaining case
in A is the minor arc case, in which
\begin{equation}\label{eq:minor}
 q=r,\quad A_0=0,\qquad \|jr\lambda\|_\T>\eta_0
                    \quad (1\le j\le L^{C_1}).
\end{equation}

Write $h_z(v)=e(A_0v/q)f_z(v)$ and set
\[
 W(u)=
 \begin{cases}
 e(G(u)+\theta u)&\text{on the major arcs},\\
 e(G(u)+\lambda u)&\text{on the minor arcs}.
 \end{cases}
\]

\paragraph{Averaging the scalar factor on the major arcs.}
If $Y\ge L^{C_3}$ on the major arcs, put
\begin{equation}\label{eq:early}
 A'=qX^{0.17},\qquad W_0(u)=\int_0^1 W(u+A't)\dd t,\qquad
 W_*(u)=W(u)-W_0(u).
\end{equation}
In the other cases let $W_*=W$ and $A'=0$.
When \eqref{eq:early} applies, $|W_0|\le1$,
$|W_0'|\le 2/A'$ and $q/U\ll X^{-0.30}$ by \eqref{eq:last}
and the table \eqref{eq:exps}. Hence
\[
 q\sup_{u,v}|\partial_u(W_0(u)h_{x+u\gamma}(v))|
     \ll q/A'+q/U\ll X^{-0.17}.
\]
Apply Lemma~\ref{lem:test} with $k=r$, using row 3, to obtain
\[
 \sum_{X<n\le2X}\Omega_X(n)W_0(n)h_{x+n\gamma}(n)=o(X).
\]
In particular the average has been estimated before the use
of Vaughan's identity.

\paragraph{Characters of small conductor.}
On the major arcs with $Y<L^{C_3}$ let $K_z=\Pi h_z$, where
$\Pi$ is the orthogonal projection on the units modulo $q$
onto the span of the characters of conductor $>L^B$.
Extend by zero on the nonunits. In all other cases take
$K_z(v)=h_z(v)\one_{(v,q)=1}$.

\begin{lemma}\label{lem:bilin}
With the preceding choices,
\begin{equation}\label{eq:bilin}
 \sum_{X<n\le2X}\Omega_X(n)W_*(n)K_{x+n\gamma}(n)=o(X).
\end{equation}
\end{lemma}

To see that this suffices for \eqref{eq:targetlast}, discard
nonunits by \eqref{eq:nonunit}. The projection, where used,
removes $O(L^{2B})$ characters, including the principal one, since
$\sum_{f\le L^B}\ph(f)\ll L^{2B}$.
For each replace $\chi$ by its inducing primitive character
at cost $O_{E_1}(XL^{-E_1})$ by \eqref{eq:nonunit}.
Here $E_1=3B+10$. Its coefficient $a(u)=c_\chi(h_{x+u\gamma})$
is bounded by one with Lipschitz constant $O(1/U)$ by
\eqref{eq:primitivebounds}. Thus Lemma~\ref{lem:small} bounds
the total contribution by $O(XL^{2B-E_1})=o(X)$.

We will use the following bounds, uniform in $z$.
Orthogonal projection and \eqref{eq:primitivebounds}
give
\begin{align}
 \|K_z\|_\infty+r^{-1}\|\partial_z K_z\|_\infty
       &\ll L^{2B},\label{eq:ksup}\\
 \sum_{v\bmod q}|K_z(v)|^2&\le q,\qquad
 \sum_{v\bmod q}|\partial_z K_z(v)|^2\ll qr^2.\label{eq:ksq}
\end{align}
For the first inequality expand the at most $O(L^{2B})$ terms
removed by $\Pi$. When $\Pi$ is used, $K_z$ has zero principal
coefficient and also
\begin{equation}\label{eq:matrix}
 \big\|(K_z(ij))_{i,j\bmod q}\big\|_{\rm op}
      \le \ph(q)\max_{f_\chi>L^B}|c_\chi(h_z)|
      \ll qL^{-A_*}.
\end{equation}
Indeed the matrix sends the conjugate character basis on the units
to multiples of the character basis by orthogonality.
Use Lemma~\ref{lem:cond} with $k=q_0=r$.
In the absence of projection we have
$\|K_z\|_\infty\le1$.

\subsection{Vaughan's identity and the Type I sums}\label{sec:endpoint-I}

We begin the proof of Lemma~\ref{lem:bilin}. Put
\[
 \lambda_*=
 \begin{cases}
 0&\text{on the major arcs},\\
 \lambda&\text{on the minor arcs}.
 \end{cases}
\]
Then $|W_*|\le2$ and
\[
 \left|\frac{d}{du}\big(e(-\lambda_*u)W_*(u)\big)\right|
 \ll Z_0,\qquad
 Z_0=\begin{cases}
 L^{C_2}r^{-1-\beta}&\text{on the major arcs},\\
 r^{-1-\beta}&\text{on the minor arcs}.
 \end{cases}
\]
This follows from \eqref{eq:primitivebounds} since $W_0$ in
\eqref{eq:early} is an average of translates of $W$.

\paragraph{The decomposition.}
On the major arcs with $Y<L^{C_3}$ take $V=V_0=X^{1/3-\delta/4}$.
In all other cases take
\[
 V=\sqrt X\,r^a,\qquad V_0=X^{0.182}.
\]
Both choices give $VV_0^2<X$, since in the latter case
$1/2+\rho a+0.364\le1/2+2/15+0.364<1$.
Write $*$ for Dirichlet
convolution, $\one(n)=1$, and use subscripts to restrict support.
Vaughan's identity in the form needed here is
\begin{equation}\label{eq:ep-vaughan}
 \Lambda=\mu_{\le V}*\log+\Lambda_{\le V_0}
 -\mu_{\le V}*\Lambda_{\le V_0}*\one
 +\mu_{>V}*(\one*\Lambda_{>V_0}).
\end{equation}
Indeed, in $\Lambda=\mu*\log$ use $\log=\one*\Lambda$ in the
part with $\mu_{>V}$. Split $\Lambda$ there at $V_0$ and use that
$\mu*\one$ is the convolution identity.

The second term in \eqref{eq:ep-vaughan} vanishes on $(X,2X]$.
In the third term let $d$ be the product of the first two indices.
Its coefficient, before the minus sign, satisfies
\[
 c_d=\sum_{\substack{ab=d\\ a\le V,\ b\le V_0}}\mu(a)\Lambda(b),
 \qquad |c_d|\le\sum_{b\mid d}\Lambda(b)=\log d,\qquad
 c_d=0\quad(d>VV_0).
\]
By \eqref{eq:truncsieve} the weight $\Lambda^\sharp$
contributes another sum over $d\le V$ for large $X$. Its
truncation costs $O_A(XL^{2B-A})=o(X)$ on choosing $A>2B+1$,
by \eqref{eq:ksup}. Combine this sum with the first term and the
portion $d\le V$ of the third term in \eqref{eq:ep-vaughan}.
The resulting Type I sum is
\begin{equation}\label{eq:ep-type-I}
 \sum_{\substack{d\le V\\X<dn\le2X}}
       \big(\mu(d)\log n-c_d-\lambda_d\big)W_*(dn)K_{x+dn\gamma}(dn).
\end{equation}

\paragraph{Smoothing the Type I sum.}
We introduce a cutoff only in \eqref{eq:ep-type-I}. Take
$\Delta_0=X/L^{4B+10}$ and choose a smooth $0\le w\le1$ supported
in $[X,2X]$, equal to one on $[X+\Delta_0,2X-\Delta_0]$, with
$\|w^{(j)}\|_\infty\ll_j\Delta_0^{-j}$. For each $d$ the two
boundary intervals contain $O(1+\Delta_0/d)$ multiples of $d$.
Using $|K_z(v)|\ll L^{2B}$, the cost of replacing the interval
indicator by $w(dn)$ is
\[
 \ll L^{2B+1}\sum_{d\le V}(1+\Delta_0/d)
 \ll L^{2B+1}V+XL^{-2B-8}=o(X).
\]
Split $\log n=\log(dn)-\log d$. After extracting factors of
size $O(L)$ we have two sums with outer coefficients $|a_d|\le1$
and inner weights $w_1(u)=w(u)$ or $w_1(u)=w(u)\log u/\log(2X)$,
extended by zero outside $[X,2X]$. In either case
\begin{equation}\label{eq:ep-w}
 \|w_1\|_\infty\le1,\qquad
 \|w_1'\|_\infty\ll L^{4B+10}/X,\qquad
 L^{4B+10}/X+1/U\ll r^{-1-\beta}.
\end{equation}
Indeed $r<X^\rho$, $\rho(1+\beta)<1$, $U>X^S r^\beta$,
$S>\rho$.

\paragraph{Additive Fourier components.}
For $v,j\bmod q$ put
\[
 F_v(u)=w_1(u)e(-\lambda_*u)W_*(u)K_{x+u\gamma}(v),
 \qquad F_j^+(u)=\frac1q\sum_{v\bmod q}F_v(u)e(jv/q).
\]
We use
\[
 \frac1q\sum_{v\bmod q}|K_z(v)|^2\le1,\qquad
 \frac1q\sum_{v\bmod q}|\partial_z K_z(v)|^2\ll r^2 .
\]
These are precisely \eqref{eq:ksq}.
By Parseval on $\Z/q\Z$, with the following $L^2$ norms taken on
$\R$, this gives
\begin{equation}\label{eq:ep-parseval}
 \sum_{j\bmod q}\|F_j^+\|_2^2\ll X,\qquad
 \sum_{j\bmod q}\|(F_j^+)'\|_2^2\ll XZ_0^2 .
\end{equation}
Indeed the three terms in the derivative cost, in the normalized
quadratic norm over $v$, at most a constant times
$\|w_1'\|_\infty$, $Z_0$ and $r|\gamma|=1/U$, respectively.

Write $\widehat H(\xi)=\int_{\R} H(u)e(-u\xi)\dd u$.
If $(d,q)>1$ the entire row is zero. For $(d,q)=1$ let
$\bar d$ denote the inverse of $d$ modulo $q$. Additive inversion
and Poisson summation give
\begin{align}
 \sum_{n\in\Z}e(\lambda_*dn)F_{dn\bmod q}(dn)
 &=\frac1d\sum_{j\bmod q}\sum_{a\in\Z}
       \widehat F_j^+(a/d+j/q-\lambda_*)\notag\\
 &=\frac1d\sum_{h\in\Z}
       \widehat F_{h\bar d\bmod q}^+\big(h/(dq)-\lambda_*\big).
                                                        \label{eq:ep-poisson}
\end{align}
The second equality uses $h=aq+jd$. For the first equality,
periodize $F_j^+(dt)e((\lambda_*-j/q)dt)$ in $t$ with period one
and evaluate its Fourier series at zero. Compact support and a
square-integrable first derivative suffice, since the periodization
then has absolutely summable Fourier coefficients by
Cauchy--Schwarz with weights $1+a^2$.

On the major arcs the term $h=0$ is $\widehat F_0^+(0)/d$.
When $\Pi$ is used, $F_0^+=0$ identically by orthogonality.
Otherwise put
\[
 B_1(u)=w_1(u)\frac1q\sum_{v\bmod q}K_{x+u\gamma}(v).
\]
Changing variables in the translated integral in \eqref{eq:early}
yields
\[
 |\widehat F_0^+(0)|
 =\abs{\int_\R B_1(u)(W(u)-W_0(u))\dd u}
 \le A'\|B_1'\|_1
 \ll A'(L^{4B+10}+X/U).
\]
Here $A'/U\ll X^{-0.13}$ and $A'/X\ll X^{-0.29}$, so the total cost
is $o(X)$ even after the harmonic sum over $d$ and the factor $O(L)$.

\paragraph{Counting and sampling the frequencies.}
Restrict $d$ to $D\le d<2D$, $d\le V$, with $D$ dyadic.
Reduce $h/d=l/k$ with $k>0$ and $(l,k)=1$, using $0/1$ for zero.
Then $k\mid d$, $(k,q)=1$, and the component and frequency in
\eqref{eq:ep-poisson} are
\[
 j=l\bar k\bmod q,\qquad \xi=\frac{l}{kq}-\lambda_* .
\]
For fixed $l/k$ the sum of the absolute weights $|a_d|/d$ of its
occurrences is at most $\sum_{d\asymp D,\ k\mid d}1/d\ll1/k$,
since $k<2D$. Restrict further to $K\le k<2K$ with $K$ dyadic.
Within each such range we may split at $k=L^{C_1}$.

Use the central range $|\xi|\le Z_0$, indexed by $Z=Z_0$, and
the annuli $Z/2<|\xi|\le Z$ for $Z=2^iZ_0$, $i\ge1$.
For each $k$ the number of $l$ is $O(1+KqZ)$. In the major
case the center is zero and we have already treated $l=0$, so
the bound there is $O(KqZ)$. It follows that the sum of squared
absolute weights, after collecting repeated fractions, is
\begin{equation}\label{eq:ep-multiplicity}
 \ll qZ+\one_{\mathrm{minor}}/K .
\end{equation}
Here $\one_{\mathrm{minor}}$ equals one in the minor case and
zero otherwise.

Distinct reduced fractions in the same component $j$ have
\[
 |\xi-\xi'|=\frac{|lk'-l'k|}{qkk'}\ge\frac1{4K^2},
\]
since the nonzero numerator is divisible by $q$. On any such
separated set of points, a function $H$ supported on $[X,2X]$
satisfies
\begin{equation}\label{eq:ep-sampling}
 \sum_\xi|\widehat H(\xi)|^2\ll(K^2+X)\|H\|_2^2 .
\end{equation}
To see this, center disjoint intervals of length $1/(8K^2)$ at
the points. Bound each value of $|\widehat H|^2$ by the mean on
its interval plus the integral there of the absolute derivative.
The sum is at most
$8K^2\|\widehat H\|_2^2+2\|\widehat H\|_2\|(\widehat H)'\|_2$.
By Plancherel the last norm is $2\pi\|uH(u)\|_2\le4\pi X\|H\|_2$.

Apply \eqref{eq:ep-sampling} to $F_j^+$ for each $j$ and also,
on the annuli, to $(F_j^+)'$, whose transform equals
$2\pi i\xi\widehat F_j^+(\xi)$. By \eqref{eq:ep-parseval} the
sum of squared sampled values is
$\ll (K^2+X)X\min(1,Z_0^2/Z^2)$.
Combining with \eqref{eq:ep-multiplicity} by Cauchy--Schwarz,
the absolute contribution for $D,K,Z$, divided by $X$, is
\begin{equation}\label{eq:ep-samplebound}
 \ll\sqrt{1+K^2/X}
     \left(\sqrt{qZ}+\frac{\one_{\mathrm{minor}}}{\sqrt K}\right)
     \min(1,Z_0/Z).
\end{equation}

\paragraph{Summing the bounds.}
Retain the first factor in \eqref{eq:ep-samplebound}, since $V$
may exceed $\sqrt X$. As $K\le V$, the terms containing $\sqrt{qZ}$
sum geometrically over $Z$ to
\[
 \ll (1+V/\sqrt X)\sqrt{qZ_0}
 \ll L^{(C_1+C_2)/2} r^{a-\beta/2}\ll L^{-50}
\]
by $a-\beta/2=-e_0/2$ and $r>L^{D_0}$. In the minor case $k>L^{C_1}$ gives
$\sqrt{1+K^2/X}\,K^{-1/2}\ll K^{-1/2}+\sqrt{K/X}\ll L^{-50}$
before the convergent sum of $\min(1,Z_0/Z)$. For $k\le L^{C_1}$ we have $q=r$ and
\[
 |\xi|=\left|\frac l{kr}-\lambda\right|
 \ge\frac{\|kr\lambda\|_{\T}}{kr}
 > L^{C_2-C_1} Z_0 .
\]
Only annuli above this threshold can contribute, so the sum
of $Z_0/Z$ costs $O(L^{C_1-C_2})\ll L^{-50}$.
The $O(L^2)$ choices of $D,K$ and the extracted factor $O(L)$
therefore give $O(XL^{-47})$ for the smoothed Type I sum.
Including the boundary error proves that \eqref{eq:ep-type-I}
is $o(X)$.

\paragraph{The remaining Type II sums.}
In the third term of \eqref{eq:ep-vaughan} with $V<d\le VV_0$,
the free factor lies between $X/(VV_0)>V_0$ and $2X/V$. Use
it as the row variable. In the last term take the index of
$\mu_{>V}$ for the column and group the other two as a row. Again
the row index exceeds $V_0$, and
\[
 0\le(\one*\Lambda_{>V_0})(n)\le\sum_{j\mid n}\Lambda(j)=\log n .
\]
Split both variables dyadically, calling the row variable $d\asymp D$
and the column variable $n\asymp N$, $N=X/D$. In the symmetric
case take the shorter variable for the rows. Thus
\begin{equation}\label{eq:rows}
 \begin{aligned}
 X^{1/3-\delta/4}\ll D\ll\sqrt X
         &\qquad (Y<L^{C_3}\text{ on the major arcs}),\\
 X^{0.182}\ll D\ll \sqrt X\,r^{-a}
         &\qquad (\text{otherwise}).
 \end{aligned}
\end{equation}
Both dyadic intervals are taken in full, with coefficients set to
zero at excluded indices. In particular the column interval has
length comparable to $N$ and all its elements are $\asymp N$. After extracting
a factor $O(L^2)$ both coefficient sequences have modulus at most
one. Since there are $O(L^2)$ pairs of dyadic intervals, it remains
to prove, uniformly in these coefficients,
\begin{equation}\label{eq:bilin-target}
 \abs{\sum_{\substack{d\asymp D,\ n\asymp N\\X<dn\le2X}}
    a_db_n W_*(dn)K_{x+dn\gamma}(dn)}
 \ll DN L^{-10}.
\end{equation}
The original product restriction is unchanged in this estimate.

\subsection{Character sums on rectangles of consecutive rows}
Suppose $Y<L^{C_3}$ on the major arcs. Here the symmetric choice
$V=V_0=X^{1/3-\delta/4}$ in \eqref{eq:ep-vaughan} gives $V^3<X$.
Both variables in each remaining Type II sum exceed $V$.
Taking the shorter one for the rows, we prove \eqref{eq:bilin-target}
with
\[
 X^{1/3-\delta/4}\ll D\ll \sqrt X,\qquad N=X/D.
\]
Take $H_1=\lfloor r^{1/5}\rfloor$. Since $r<X^{1/2-\delta}$
and $q\le rL^{C_1}$, we have
\begin{equation}\label{eq:few-sizes}
 \frac{H_1}D+\frac qN\ll X^{-\delta/2},\qquad
 \sqrt{\frac qD}\frac1{H_1}+\frac{q^{1/4}}{\sqrt D}
 \ll L^{C_1}\frac{r^{3/10}}{\sqrt D}\ll X^{-1/60}.
\end{equation}
The last exponent uses
$(1/2-\delta)3/10-(1/3-\delta/4)/2=-1/60-7\delta/40$.

\paragraph{Averaging the starting row.}
We first record two complete moments. For a primitive nonprincipal
character $\psi^*$ modulo $f$, write
$S_J(t)=\sum_{0\le i<J}\psi^*(t+i)$ for integers $J\ge1$. Then
\begin{equation}\label{eq:row-character}
 \E_{t\bmod f}|S_J(t)|^2\le J,\qquad
 \E_{t\bmod f}|S_J(t)|^4\ll_\ep f^\ep(J^2+J^4/\sqrt f).
\end{equation}
For the second moment remove full periods and use additive Parseval.
The complete Gauss sums vanish at nonunit frequencies by primitivity
and have modulus $\sqrt f$ at units by a unit substitution and Parseval.
For the fourth moment expand in four shifts $i_1,\dots,i_4$.
Tuples with at most two distinct shifts cost $O(J^2)$.
For each other tuple Burgess \cite[Lemma 7, $r=2$]{Burgess} bounds
the absolute complete average by
\[
 8^{\omega(f)} f^{-1/2}(f,\Delta_j),\qquad
 \Delta_j=\prod_{k\ne j}(i_k-i_j),
\]
for some $j$ with $\Delta_j\ne0$. Sum this bound over all such
choices of $j$. For fixed $j,i_j$ use
$(f,\Delta_j)\le\prod_{k\ne j}(f,i_k-i_j)$ and
$\sum_{1\le |u|\le J}(f,u)\le2J\tau(f)$, by summing over divisors
of $f$. This gives the stated fourth moment.
See also \cite[Lemma~8]{Burgess} for the complete moment estimate.

For every nonprincipal $\psi\bmod q$ we claim
\begin{equation}\label{eq:row-local}
 \frac1D\sum_{a\asymp D}
   \abs{\frac1{H_1}\sum_{i=0}^{H_1-1}\psi(a+i)}^2
 \ll_\ep q^\ep\left(\frac1{H_1}
       +\sqrt{\frac qD}\frac1{H_1}+\frac{q^{1/4}}{\sqrt D}\right).
\end{equation}
Let $\psi^*$ induce $\psi$ from conductor $f$ and impose coprimality
at the extra primes by M\"obius inversion. A term with $d\mid q$,
$(d,f)=1$, uses the multiples of $d$ in $[a,a+H_1)$. For $d>H_1$
its normalized modulus is at most $1/H_1$. Otherwise fix $a\bmod d$.
After division by $d$ these multiples form an interval of fixed
length $J\le2H_1/d$, and its start runs through $\asymp D/d$
consecutive integers. Thus the mean of either moment over this class
is at most $O(1+fd/D)$ times the corresponding complete moment.
If $f\le D$, the normalized second moment is
$\ll (1+fd/D)J/H_1^2\ll 1/H_1$. If $f>D$, Cauchy--Schwarz and
\eqref{eq:row-character} bound it by
\[
 \ll_\ep f^\ep\sqrt{\frac{fd}D}
       \frac{J+J^2 f^{-1/4}}{H_1^2}
 \ll_\ep f^\ep\sqrt{\frac fD}\left(\frac1{H_1}+f^{-1/4}\right).
\]
Average over the residue classes and use the triangle inequality in
$L^2$ over the divisors, absorbing $\tau(q)^2$ by reducing $\ep$.
This proves \eqref{eq:row-local} since $f\le q$.

Fix a block of $q$ columns starting at $n_0\asymp N$. For each
starting row $a$ put $z_a=x+an_0\gamma$ and
\[
 M_a=(K_{z_a}(dv))_{a\le d<a+H_1,\ v\bmod q},\qquad
 p_\chi(a)=|c_\chi(K_{z_a})|^2 .
\]
We claim, uniformly in $n_0$, that
\begin{equation}\label{eq:joint-rectangle}
 \frac1D\sum_{a\asymp D}\frac{\|M_a\|_{\rm op}^4}{(H_1q)^2}
 \ll L^{-400}.
\end{equation}
First, $\sum_\chi p_\chi(a)\le1$ by projection. Viewing $a$ as
real on the same interval, we also have
\[
 \sum_\chi\sup_{a\asymp D}p_\chi(a)
 \le 1+\int_{a\asymp D}\sum_\chi|p_\chi'(a)|\dd a
 \ll 1+DrN|\gamma|\ll 1+Y .
\]
Indeed by \eqref{eq:parseval}, projection and \eqref{eq:primitivebounds},
the vector $(c_\chi(K_z))_\chi$ and its $z$-derivative have norms
at most $1$ and $O(r)$, respectively. Apply Cauchy--Schwarz to the
derivative of the squared moduli.

Column orthogonality gives
\[
 \|M_a\|_{\rm op}^4\le\|M_aM_a^*\|_{\rm HS}^2
 =\ph(q)^2\sum_{\chi,\psi\bmod q}p_\chi(a)p_\psi(a)
       \abs{\sum_{a\le d<a+H_1}\chi(d)\overline{\psi(d)}}^2 .
\]
The diagonal is $\ll(H_1q)^2L^{-2A_*}$ by \eqref{eq:matrix}.
Off the diagonal take the two suprema before averaging in $a$ and
apply \eqref{eq:row-local} to $\chi\overline\psi$. By
\eqref{eq:few-sizes} the resulting contribution to
\eqref{eq:joint-rectangle} is
\[
 \ll (1+Y)^2q^{0.01}(H_1^{-1}+X^{-1/60})\ll L^{-400},
\]
since $Y<L^{C_3}$ and $r>L^{D_0}$ with $D_0$ sufficiently large.

\paragraph{Separation of the phase.}
Tile by rectangles of $H_1$ rows and $q$ columns, allowing any
offset modulo $H_1$ in the rows. The edges and the two product
boundaries meet $O(1+D/H_1+N/q)$ rectangles by monotonicity.
Discard these and on each remaining rectangle $\mathcal R$ starting
at $(a,n_0)$ freeze the graph at $z_a$. By \eqref{eq:ksup} and
$r|\gamma|=1/U$, the two errors together, divided by $DN$, are
\[
 \ll L^{2B}(1+Y)(H_1/D+q/N)\ll L^{-100}.
\]
Set $P(u)=G(u)+\theta u$. Since $G'$ is locally absolutely
continuous, two integrations give
\begin{align*}
 P(dn)-P(dn_0)-P(an)+P(an_0)
 &=\int_a^d\int_{n_0}^n\mathcal H(s,t)\dd t\dd s,\\
 \mathcal H(s,t)&=P'(st)+stG''(st).
\end{align*}
By \eqref{eq:primitiveL2} we have
$\int_0^U|G''(u)|\dd u\ll r^{-1-\beta}$. Consequently
\begin{equation}\label{eq:joint-mixed}
 \int_{s\asymp D}\int_{t\asymp N}|\mathcal H(s,t)|\dd t\dd s
 \ll Xr^{-1-\beta}(1+L^{C_2}+Y).
\end{equation}
For the first term of $\mathcal H$ use \eqref{eq:primitivebounds}
and the bound on $\theta$. For the second substitute $u=st$,
use $\int_{s\asymp D}\dd s/s\ll1$ and cover the product range
by $O(1+Y)$ periods.

The absolute graph entries on each rectangle sum to at most $H_1q$
by \eqref{eq:ksq}, since a unit row permutes a full period and the
other rows vanish. The real rectangles have disjoint interiors.
Thus the total cost of separating the phase is bounded by $2\pi H_1q$
times the integral in \eqref{eq:joint-mixed}. Dividing by $DN$ gives
\[
 \ll r^{1/5-\beta}L^{C_1}(1+L^{C_2}+L^{C_3})\ll L^{-100}
\]
since $\beta>4/15$ and $D_0$ is sufficiently large.
Absorb the separated phases into the row and column coefficients.
Each rectangle now contributes at most $\sqrt{H_1q}\|M_a\|_{\rm op}$.
Averaging over the $H_1$ offsets counts each possible starting row
at most once per column block before division by $H_1$. By H\"older's
inequality and \eqref{eq:joint-rectangle} the average total is
\[
 \ll \frac Nq\frac{D}{H_1}\,H_1q L^{-100}=DN L^{-100}.
\]
The errors were uniform in the offset, proving \eqref{eq:bilin-target}
in this case.

\subsection{Correlations at shifts divisible by the modulus}\label{osc:section}
We treat the remaining Type II sums in \eqref{eq:rows}, namely
all minor arcs and the major arcs with $Y\ge L^{C_3}$. Here
$K_z$ is the restriction of $h_z$ to the units. Absorb the two
conditions $(d,q)=(n,q)=1$ into the coefficients. Up to a constant
of modulus one, the weight in \eqref{eq:bilin-target} becomes
\[
 \mathcal W(u)=W_*(u)e\big(\Phi_r(x+u\alpha)+A_0u/q\big),\qquad u=dn.
\]
This uses $p/r+\gamma=\alpha$. Put
\[
 R=\begin{cases}
 q\lceil L^{1000}\rceil&\text{on the major arcs},\\
 r\lfloor L^{C_1}\rfloor&\text{on the minor arcs}.
 \end{cases}
\]
We have $R\ll rL^{1100}$ and
\begin{equation}\label{eq:rowspan}
 R/N\ll L^{1100}X^{-1/2}r^{1-a}\ll X^{-0.06},\qquad
 A'/(DR)\ll X^{-0.012} .
\end{equation}
Indeed $(1-a)\rho\le13/30$ and $D\gg X^{0.182}$.

Partition the columns into consecutive blocks $I$ of length $R$.
For each row retain only the whole blocks inside its product
restriction. The normalized error is $O(R/N)$.
With $|a_{d,I}|,|b_n|\le1$, write the resulting sum as
\[
 \mathcal S=\sum_I\sum_{n\in I}b_n\sum_{d\asymp D}
                        a_{d,I}\mathcal W(dn).
\]
Cauchy--Schwarz in $n$, expansion of the square and subdivision
by $n\bmod q$ give
\[
 |\mathcal S|^2\ll N\sum_I\sum_{d,d'\asymp D}\sum_{v\bmod q}
 \abs{\sum_{\substack{n\in I\\n\equiv v\bmod q}}
       \mathcal W(dn)\overline{\mathcal W(d'n)}}.
\]
A second Cauchy--Schwarz inequality, in the $O((N/R)D^2q)$
outer indices, gives
\[
 |\mathcal S|^4\ll N^2\,\frac NR D^2q
 \sum_I\sum_{\substack{n,n'\in I\\n'\equiv n\bmod q}}
 \abs{\sum_{d\asymp D}\mathcal W(dn')\overline{\mathcal W(dn)}}^2.
\]
Indeed, after expanding the square the unrestricted sums in $d,d'$
give the displayed nonnegative quantity. Put $n'=n+h$, and now
drop the condition that $n+h$ belong to $I$. The blocks are disjoint,
so this proves
\begin{equation}\label{osc:four}
 \frac{|\mathcal S|^4}{(DN)^4}\ll\frac qR
 \sum_{\substack{|h|<R\\q\mid h}}\frac1N\sum_{n\asymp N}
 \abs{\frac1D\sum_{d\asymp D}
  B_{d,h}(dn/U)\,C_{d,h}(x+dn\alpha)}^2,
\end{equation}
where
\begin{align*}
 B_{d,h}(t)&=W_*(Ut+dh)\overline{W_*(Ut)},\\
 C_{d,h}(t)&=e\big(\Phi_r(t+dh\gamma)-\Phi_r(t)\big).
\end{align*}
The linear rational phase cancels since $q\mid h$, and $dhp/r$
is an integer. Both functions are one-periodic. The term $h=0$
costs $O(q/R)$. Henceforth $0<|h|<R$ and $q\mid h$.

There are two possibilities for the change of the transfer.
For $Dr/U\le X^{-50\delta}$,
\begin{equation}\label{eq:freeze}
 C_{d,h}(t)=1+O(X^{-40\delta})
\end{equation}
by \eqref{eq:derivs} and $|\gamma|=1/(rU)$.
In the range
\begin{equation}\label{eq:moving-range}
 Dr/U>X^{-50\delta}
\end{equation}
we use a second convergent below. This range entails
$U\ll X^{1/2+50\delta}r^{1-a}\ll X^{14/15+50\delta}$, so it
occurs only for $Y\ge L^{C_3}$.

\paragraph{Minor arcs with $Y<L^{C_3}$.}
On the minor arcs the nonzero shifts in \eqref{osc:four} are
$h=rj$, $0<|j|<L^{C_1}$, and hence
\begin{equation}\label{osc:minor}
 \|h\lambda\|_\T>\eta_0\ge\max(L^{C_2}r^{-\beta},X^{-c_2}).
\end{equation}
For $Y<L^{C_3}$ use \eqref{eq:freeze}. For each $n\asymp N$, consider
$P(d)=G(d(n+h))-G(dn)$ for real $d$ in the dyadic row interval.
By \eqref{eq:primitiveL2} and Cauchy--Schwarz,
$\int_0^U|G''(t)|\dd t\ll r^{-1-\beta}$.
Since $G'$ is locally absolutely continuous, \eqref{eq:primitivebounds}
gives, with a sufficiently large absolute constant $c_0$,
\begin{align*}
 \int_{d\asymp D}|P'(d)|\dd d
 &\ll D|h|r^{-1-\beta}
   +n\int_{d\asymp D}\int_{|w|\le c_0D|h|}
                     |G''(dn+w)|\dd w\dd d\\
 &\ll D|h|r^{-1-\beta}(1+Y).
\end{align*}
Indeed for fixed $w$ the change of variable $t=dn+w$ gives
an interval of length $O(X)$, covered by $O(1+Y)$ periods.
For $Y<L^{C_3}$, partial summation against $e(h\lambda d)$ now
bounds the normalized inner sum in \eqref{osc:four} by
\[
 \ll X^{-40\delta}+\frac1{\eta_0}\left(\frac1D+\frac{R(1+Y)}{r^{1+\beta}}\right)
 \ll L^{-100},
\]
since $1/(D\eta_0)\ll X^{c_2-0.182}$ and $C_2>C_1+C_3+100$.

\paragraph{Approximation of the correlation of the primitive.}
Suppose henceforth $Y\ge L^{C_3}$. We have $|B_{d,h}|\le4$.
Put $Z_1=c_0(DR+A')$ with $c_0$ a sufficiently large constant.
By \eqref{eq:rowspan}, $1\le Z_1\ll DR=o(X)$.
For all rows and shifts under
consideration,
\[
 |B_{d,h}'(t)|\le E(t),\qquad
 E(t)=8\pi U\int_{|w|\le Z_1}|G''(Ut+w)|\dd w .
\]
Indeed $W_*$ is an integral of translates of $W$ by amounts in
$[0,A']$, against a measure of total variation at most two.
In each product of two translates the linear phase is constant
in $t$. Differentiating the remaining phase gives $U$ times the
difference of two values of $G'$ in $[Ut-Z_1,Ut+Z_1]$.

Uniformly for all real $s$ we claim
\[
 \sum_{m\asymp X}E(m/U+s)^2 \ll X Z_1^2 r^{-2-2\beta}.
\]
Here the range contains all products $dn$ of the dyadic rectangle.
Cauchy--Schwarz in $w$ bounds each squared term by a constant times
$U^2Z_1$ times the integral of $|G''|^2$ over
$[m+Us-Z_1,m+Us+Z_1]$. These intervals overlap at most $O(Z_1)$
times, and their union lies in an interval of length $O(X)$.
As $U\le X$, \eqref{eq:primitiveL2} bounds the integral there by
$O(Xr^{-2-2\beta}/U^2)$, proving the claim. Since each product $m$
occurs at most $\tau(m)$ times, another Cauchy--Schwarz inequality
gives
\[
 \frac1{DN}\sum_{d\asymp D,n\asymp N} E(dn/U+s)
 \ll L^{3/2}Z_1r^{-1-\beta}.
\]
We used $\sum_{m\ll X}\tau(m)^2\ll XL^3$, which follows by
majorizing $\tau^2$ by the fourfold divisor function and summing
three harmonic series.

Let $\widetilde B_{d,h}$ be the convolution of $B_{d,h}$ with
the Fej\'er kernel of order
\[
 M_1=\begin{cases}
 \lfloor D/r^{1/10}\rfloor& (Dr/U\le X^{-50\delta}),\\
 \lceil X^{10\delta}D/r^\beta\rceil& (Dr/U>X^{-50\delta}).
 \end{cases}
\]
This kernel has mass one and first absolute moment
$O(\log(2M_1)/M_1)$ by the bound $\ll\min(M_1,1/(M_1\|t\|_\T^2))$.
For a translation $v\in[-1/2,1/2]$, integrate the derivative
bound between $dn/U$ and $dn/U+v$ and apply the preceding
estimate at each intermediate translate. Averaging against the
kernel gives
\begin{align*}
 &\frac1{DN}\sum_{d\asymp D,n\asymp N}
   \abs{B_{d,h}(dn/U)-\widetilde B_{d,h}(dn/U)}\\
 &\qquad\ll \frac{L^{5/2}Z_1}{M_1 r^{1+\beta}}
 \ll L^{1103}(r^{1/10-\beta}+X^{-10\delta})\ll L^{-800}.
\end{align*}
Here $D\gg X^{0.182}$, $\beta>4/15$ and $r>L^{D_0}$.
Both the original functions and their approximants are bounded
by four, so the change in the normalized mean square in
\eqref{osc:four} for each such $h$ is $O(L^{-800})$ by
$\big||z|^2-|z'|^2\big|\le(|z|+|z'|)|z-z'|$.
The constant coefficient is unchanged and the sum of the squared
moduli of the Fourier coefficients of each approximant is at
most $16$ by Parseval.

\paragraph{Nonconstant frequencies when $Dr/U\le X^{-50\delta}$.}
Use \eqref{eq:freeze}.
For each nonzero shift $h$ in the many-period range, the normalized
mean square in \eqref{osc:four} formed from the nonconstant modes of
$\widetilde B_{d,h}$ is
\begin{equation}\label{osc:spacing}
 \ll\frac LD\max_{\xi\in\T}
 \#\{(k,d):0<|k|\le D/r^{1/10},\ d\asymp D,\
                         \|kd/U-\xi\|_\T\le1/N\}.
\end{equation}
To see this, expand the square and bound the normalized geometric
sum at frequency difference $t$ by
$O(\min(1,1/(N\|t\|_\T)))$. Bound each product of coefficients by
half the sum of their squared moduli. For each fixed frequency,
group the distances to it in bins of width $1/N$.
The harmonic sum costs $O(L)$ and the coefficient squared sum
over all $k,d$ is $O(D)$, proving \eqref{osc:spacing}.

For a fixed $\xi$ in \eqref{osc:spacing}, the counted products
$kd$ have magnitude $O(D^2/r^{1/10})$ and lie in
$O(1+D^2/(r^{1/10}U))$ intervals of length $O(J)$, where
$J=1+U/N=1+D/Y\ll D$. A nonzero product has at most $\tau(|kd|)$
representations. If $J<D^{0.003}$, use
$\tau(|kd|)\ll D^{0.001}$ to bound the count divided by $D$ by
\[
 \ll D^{-0.996}+\frac{D^{1.004}}{r^{1/10}U}
 \ll D^{-0.996}+X^{0.502-S}r^{-1/10-\beta},
\]
since $D\ll\sqrt X$ and $U>X^Sr^\beta$.
If $J\ge D^{0.003}$, Lemma~\ref{lem:divshort} gives $O(JL)$
representations per interval, reflecting negative products as needed.
Thus in this range \eqref{osc:spacing} is
\[
 \ll L^2\left(\frac1D+\frac1Y+\frac{D}{r^{1/10}U}
                       +\frac{D^2}{r^{1/10}X}\right)\ll L^{-800}
\]
by $Y\ge L^{10000}$ and \eqref{eq:rows}, $r>L^{D_0}$ and $U>X^S$. The same final bound holds
in the first range of $J$.

\paragraph{A second convergent for the increment of the transfer.}
We treat \eqref{eq:moving-range}, where $Dr/U>X^{-50\delta}$.
Throughout this part $0<|h|<R$, $q\mid h$ and $R\ll rL^{1100}$.
We use $U>X^S r^\beta$, $D\ll\sqrt X r^{-a}$ and $r\le X^\rho$.
Here $b_*=2a$ and $S_*=(1+3a)^{-1}$ by \eqref{eq:exps}.

First,
\[
 U\ll X^{1/2+50\delta}r^{1-a}\ll X^{14/15+50\delta},\qquad
 \frac D{r^\beta}>\frac{X^{S-50\delta}}r\gg X^{0.037}.
\]
Also $r^{1-a-\beta}\gg X^{S_*-1/2-62\delta}$, so $1-a-\beta>0$.
As
\[
 (1-a-\beta)S_*/2=S_*-1/2-e_0S_*/2,
\]
we obtain $r\ge X^{S_*/2}$ for large $X$.
Since $1-3a-3\beta<0$, it follows that
\begin{equation}\label{eq:second-powers}
 \begin{aligned}
 \frac{D^2}{r^\beta U}
    &\ll X^{1-S}r^{-2a-2\beta}\le X^{12\delta-S_*e_0},\\
 \frac{D^3r^{1-\beta}}{U^2}
    &\ll X^{3/2-2S}r^{1-3a-3\beta}\le X^{24\delta-3S_*e_0/2}.
 \end{aligned}
\end{equation}
Both right sides are $O(X^{-1000\delta})$.

Let $r_0$ be the largest convergent denominator of $\alpha$ at most
$X^{-100\delta}U/D$, and let $v$ be the next denominator.
The cutoff tends to infinity since $U/D\gg X^{S-1/2}r^{\beta+a}$.
By \eqref{eq:moving-range} it is less than $r$, so
\[
 r_0\le X^{-100\delta}U/D<v\le r,\qquad
 r_0\alpha-p_0=\iota/U_0,\qquad
 \iota\in\{-1,1\},\quad v<U_0<v+r_0 ,
\]
where $p_0/r_0$ is the corresponding convergent.
Define the real trigonometric polynomial
\[
 \mathcal H(t)=c\sum_{0<|l|<v/(2r_0)}
       \frac{a_{lr_0}}{e(lr_0\alpha)-1}e(lt).
\]
On this range $\|lr_0\alpha\|_\T=|l|/U_0$, so
$|\widehat{\mathcal H}(l)|\ll v r_0^{-1-\beta}|l|^{-2-\beta}$
for $l\ne0$. We claim that
\begin{equation}\label{eq:second-derivatives}
 \|\mathcal H'\|_\infty+\|\mathcal H''\|_{L^2(\T)}
       \ll v r_0^{-1-\beta}.
\end{equation}
The first derivative bound follows by summation.
For the second, Parseval reduces the claim to
$\sum_{l\ne0}l^2|a_{lr_0}|^2\ll r_0^{-2-2\beta}$.
In case $\mathrm{A}$ use $\sum_{l\ge1}l^{-2\beta}<\infty$.
In cases $\mathrm{D}'$ and $\mathrm{D}$ use the tail bound
on dyadic bands,
\[
 \sum_{K\le|l|<2K}l^2|a_{lr_0}|^2
 \ll K^2(Kr_0)^{-2\sigma}\le r_0^{-2-2\beta}K^{-2\beta}.
\]

The increment of the graph phase satisfies, uniformly for
$t\in\R$ and $|z|\ll L^{1100}D/U$,
\begin{equation}\label{eq:second-increment}
 \Phi_r(t+z)-\Phi_r(t)
 =\mathcal H(r_0t+r_0z)-\mathcal H(r_0t)+O(X^{-90\delta}).
\end{equation}
Indeed, the frequencies below $r_0$ together with the linear term
cost $O(r_0|z|)$ by \eqref{eq:derivs}. For
$r_0\le |j|<v/2$ with $r_0\nmid j$, we have
$\|j\alpha\|_\T\ge\|jp_0/r_0\|_\T/2$. Using
$|e(jz)-1|\ll |jz|^\beta$, these frequencies cost
\[
 \ll |z|^\beta
 \sum_{\substack{r_0\le |j|<v/2\\r_0\nmid j}}
       \frac1{|j|\|jp_0/r_0\|_\T}
 \ll |z|^\beta L^2 .
\]
For the last bound sum over blocks of $r_0$ consecutive indices,
using the permutation of the residues in each block.
The multiples of $r_0$ in this range give the displayed increment
of $\mathcal H$. For $\max(r_0,v/2)\le |j|<r$ the spacing at
denominator $r$ bounds the cost by $O(Lr v^{-1-\beta})$.
To bound this term, use $v\gg X^{S_*-1/2-112\delta}r^{\beta+a}$
and $\beta\ge b_*$. With $w_+=\max(w,0)$ this gives
\[
 r v^{-1-\beta}\ll
 X^{-(1+b_*)(S_*-1/2-112\delta)
        +\rho(1-(1+b_*)(b_*+a))_+}.
\]
At $\delta=0$ the three exponents in the order of \eqref{eq:exps} are
$-3/28,-1/18,-13/525$. Thus $Lr v^{-1-\beta}\ll X^{-0.02}$.
These estimates prove \eqref{eq:second-increment}, including the
case of an empty sum for $\mathcal H$.

Put
\[
 C^0_{d,h}(t)=e\big(\mathcal H(t+r_0dh\gamma)-\mathcal H(t)\big).
\]
As $|dh\gamma|\ll L^{1100}D/U$, we obtain
\begin{equation}\label{eq:second-graph}
 C_{d,h}(x+dn\alpha)
   = C^0_{d,h}(r_0x+\iota dn/U_0)+O(X^{-90\delta}).
\end{equation}

\paragraph{Approximating the graph increment on the products.}
Let $\widetilde C^0_{d,h}$ be the Fej\'er polynomial of $C^0_{d,h}$
of order
\[
                     M_2=\lceil X^{10\delta}(1+rD/U)\rceil .
\]
For a sufficiently large constant $c_*$ put
$Z_2=c_*L^{1100}r_0D/U=o(1)$. The derivative has a common majorant
\[
 |(C^0_{d,h})'(t)|\le E_2(t),\qquad
 E_2(t)=2\pi\int_{|w|\le Z_2}|\mathcal H''(t+w)|\dd w .
\]
For every real $s$, the points $\iota m/U_0+s\bmod 1$
on any block of $v$ consecutive integers $m$ are
$1/(2v)$-separated since $v<U_0<2v$.
The corresponding intervals of radius $Z_2$ on the circle
therefore overlap $O(1+v Z_2)$ times in each block.
Applying Cauchy--Schwarz in $w$ and covering $m\asymp X$ by
$O(X/v)$ such blocks gives
\begin{align*}
 \frac1X\sum_{m\asymp X}E_2(\iota m/U_0+s)^2
 &\ll Z_2(Z_2+1/v)\|\mathcal H''\|_{L^2(\T)}^2\\
 &\ll (1+L^{1100}rD/U)^2
\end{align*}
by \eqref{eq:second-derivatives}, $v\le r$ and $r_0\ge1$.
The range of $m$ here contains the products $dn$ of the dyadic
rectangle. By Cauchy--Schwarz and $\sum_{m\ll X}\tau(m)^2\ll XL^3$,
\[
 \frac1{DN}\sum_{d\asymp D,\ n\asymp N} E_2(\iota dn/U_0+s)
     \ll L^{3/2}(1+L^{1100}rD/U).
\]
Integrating this uniform bound along each translate in the
Fej\'er convolution and using the first absolute moment
$O(L/M_2)$ of the kernel, we get
\[
 \frac1{DN}\sum_{d\asymp D,\ n\asymp N}
 \abs{(C^0_{d,h}-\widetilde C^0_{d,h})(r_0x+\iota dn/U_0)}
   \ll \frac{L^{1103}(1+rD/U)}{M_2}\ll X^{-8\delta}.
\]

\paragraph{Joint frequencies.}
Write $M_1=\lceil X^{10\delta}D/r^\beta\rceil$ for the order
of the approximation $\widetilde B_{d,h}$ in this range.
In the normalized mean square of \eqref{osc:four} we can now use
\[
 \widetilde B_{d,h}(dn/U)\,
 \widetilde C^0_{d,h}(r_0x+\iota dn/U_0)
\]
in place of $B_{d,h}(dn/U)C_{d,h}(x+dn\alpha)$.
Indeed the error is bounded by a constant times the sum of
the two mean absolute approximation errors and the error in
\eqref{eq:second-graph}, since all functions are bounded by four.
For each $d$, before collecting any equal frequencies, the sum
of squared coefficient moduli of the product is at most $16$ by
Parseval applied separately to the two factors.

We reserve the pair $(k,l)=(0,0)$ for the constant term.
For every other pair the frequency in the variable $n$ is
$kd/U+\iota ld/U_0$. The argument of \eqref{osc:spacing} bounds
the mean square formed from these pairs by
\begin{equation}\label{eq:second-spacing}
 \ll \frac LD\max_{\xi\in\T}\#
 \left\{(k,l,d)\ \middle|\
 \begin{aligned}
 &d\asymp D,\quad |k|\le M_1,\quad |l|\le M_2,\quad (k,l)\ne(0,0),\\
 &\|kd/U+\iota ld/U_0-\xi\|_\T\le 1/N
 \end{aligned}\right\}.
\end{equation}
This bound counts coincidences with multiplicity.
We have $DM_1/U=o(1)$ by \eqref{eq:second-powers}.
For $l=0$, the nonzero products $kd$ therefore lie in $O(1)$
intervals of length $O(U/N)$. Each product has $X^{o(1)}$
representations, so the count divided by $D$ is
$\ll X^{o(1)}(D^{-1}+U/X)$.

For $l\ne0$ first count $m=ld$. We have $|m|\ll M_2D$ and
\[
 \|\iota m/U_0-\xi\|_\T\ll DM_1/U+1/N .
\]
As $U_0\asymp v$, the number of such integers $m$ is
\[
 \ll (1+M_2D/v)(1+vDM_1/U+v/N).
\]
For every $m\ne0$ there are $X^{o(1)}$ choices of $d$ by the
divisor bound, and then $l$ is fixed. There are $O(1)$ possible
$k$, since $DM_1/U=o(1)$ and $U/(DN)=o(1)$.
After division by $D$ the six terms, apart from $X^{o(1)}$, are
\[
 \frac1D,\qquad \frac{vM_1}U,\qquad \frac vX,\qquad
 \frac{M_2}v,\qquad \frac{M_2DM_1}U,\qquad \frac{M_2}N .
\]
The fifth term is bounded by $O(X^{20\delta})$ times the sum
of the two left sides of \eqref{eq:second-powers}. For the
second, fourth and sixth terms use $v\le r$ and
$v>X^{-100\delta}U/D$ to obtain
\begin{align*}
 \frac{vM_1}U&\ll X^{10\delta+1/2-S}r^{1-a-2\beta},\\
 \frac{M_2}v&\ll X^{110\delta}
   \left(\frac DU+X^{1-2S}r^{1-2a-2\beta}\right),\\
 \frac{M_2}N&\ll X^{10\delta}
   \left(\frac1N+X^{-S}r^{1-2a-\beta}\right).
\end{align*}
Each bound is $O(X^{-0.03})$. Indeed, in the first line
$1/2-S_*+\rho(1-a-2b_*)_+$ equals $-1/14,-1/12,-1/21$
in the order of \eqref{eq:exps}. In the second and third lines use
$D/U\ll X^{1/2-S}$, $N\gg\sqrt X$,
$1-2a-2\beta\le 1/5$ and $1-2a-\beta\le7/15$,
together with $S\ge4/7-12\delta$ and $r\le X^{8/15}$.
Since $D\gg X^{0.037}$, $v\le r$ and $U\ll X^{14/15+50\delta}$,
these estimates give $O(X^{-100\delta})$ in \eqref{eq:second-spacing}.
Both Fej\'er approximations preserve their respective constant
coefficients.

\paragraph{The constant term in the two Fourier expansions.}
Let $w_k$ be the Fourier coefficients of $e(G(Ut))$. In
\eqref{eq:moving-range} let $v_l$ be those of $e(\mathcal H(t))$
and put $\Delta_l=lr_0\gamma$. In \eqref{eq:freeze} put
$v_l=\one_{l=0}$ and $\Delta_l=0$.
By Parseval and \eqref{eq:primitivebounds}, \eqref{eq:second-derivatives},
\begin{align*}
 \sum_k|w_k|^2&=\sum_l|v_l|^2=1,\\
 \sum_k(k/U)^2|w_k|^2&\ll r^{-2-2\beta},\qquad
 \sum_l\Delta_l^2 |v_l|^2\ll U^{-2}.
\end{align*}
For the last bound in \eqref{eq:moving-range} use
$r_0^2\gamma^2\|\mathcal H'\|_2^2\ll v^2r_0^{-2\beta}/(rU)^2$ and
$v\le r$.

On the major arcs let
$\sigma_k=\theta+k/U$ and $m_0(s)=1-\int_0^1e(st)\dd t$.
On the minor arcs use $\sigma_k=\lambda+k/U$ and $m_0(s)=1$.
The product of the two constant coefficients for each $d,h$ is
\begin{equation}\label{osc:constant}
 \sum_{k,l}|w_k|^2 |v_l|^2 |m_0(A'\sigma_k)|^2
                  e\big((\sigma_k+\Delta_l)dh\big).
\end{equation}
Indeed, on the major arcs the Fourier coefficients of
$e(-\theta Ut)W_*(Ut)$ are $w_k m_0(A'\sigma_k)$ by
\eqref{eq:early}. On either set of arcs take the inner product
of the function with its translate. The second factor follows
by the same identity applied to $e(\mathcal H)$ in
\eqref{eq:second-graph}.

On the major arcs discard pairs with $|\sigma_k|\ge1/(8R)$ or
$|\Delta_l|\ge1/(8R)$. Their total contribution is
\[
 \ll R^2(L^{2C_2}r^{-2-2\beta}+U^{-2})\ll L^{-800}.
\]
Otherwise set $t=\sigma_k+\Delta_l$, so $|ht|\le1/4$.
Use the normalized geometric sum over $d$ and the bound
\[
 |m_0(A'\sigma_k)|^2
 \ll \min(1,|A't|^2)+(A')^2\Delta_l^2 .
\]
The first summand times $\min(1,1/(D|ht|))$ is
$\ll\min(1,A'/(D|h|))$, also at $t=0$ by continuity.
The second costs $O((A'/U)^2)$ after summation.
Thus the contribution to the mean square averaged over the nonzero
shifts is
\[
 \ll L^{-800}+\frac qR\sum_{1\le j\le R/q}
                 \min\big(1,(A'/(Dqj))^2\big)
 \ll L^{-800}+\frac{A'}{DR}\ll L^{-500}
\]
by \eqref{eq:rowspan}.

On the minor arcs discard pairs with $|k|/U>\eta_0/(8R)$ or
$|\Delta_l|>\eta_0/(8R)$. Their mass is
$\ll (R/\eta_0)^2(r^{-2-2\beta}+U^{-2})\ll L^{-800}$,
since $\eta_0\ge L^{C_2}r^{-\beta}$ and $r^{1+\beta}/U\le r/X^S$.
For the remaining frequencies, \eqref{osc:minor} gives
$\|h(\sigma_k+\Delta_l)\|_\T\ge3\eta_0/4$.
The normalized geometric sum is $O(1/(D\eta_0))\ll X^{c_2-0.182}$.

In \eqref{osc:four} combine the constant and nonconstant terms
by $|z+w|^2\le2|z|^2+2|w|^2$. The approximation errors, the
bounds for nonzero shifts and the contribution $O(q/R)$ of the
zero shift give $|\mathcal S|^4/(DN)^4\ll L^{-100}$.
This yields \eqref{eq:bilin-target} after restoring the discarded
blocks. Together with the rectangle estimate this proves
Lemma~\ref{lem:bilin}.

\section{Prime sums for a periodic amplitude and a linear phase}
\label{sec:small-P}

Consider the arbitrary-mean case of \eqref{eq:last} with
\begin{equation}\label{eq:small-P}
 r\le L^{D_0},\qquad X^{0.57}<P=rU\le X^{0.67},\qquad \beta>1/2 .
\end{equation}
We use the first mean in Lemma~\ref{lem:ms} and the bounds
\eqref{eq:primitivebounds}, \eqref{eq:primitiveL2} on the periodic
primitive. The argument uses two lengths of column blocks. On short
blocks we can control the variation of a difference of phases.
For the terms with frequencies near rationals of small denominator
we use longer blocks, after averaging against a linear phase.

Put $\ep=10^{-4}$. We allow slopes
$\lambda'=\lambda+b'/r$ with $b'\in\Z$,
choosing representatives in $[-1/2,1/2]$. Write
$\omega_k=\lambda'+k/P$ for $k\in\Z$.

\subsection{A rational approximation to one frequency}
Suppose for some such slope and some integers $k,a_1,l$ that
\begin{equation}\label{eq:small-P-rat}
 |k|\le PX^\ep,\qquad 1\le l\le X^{20\ep},\qquad
 |\omega_k-a_1/l|\le X^{-1+30\ep}.
\end{equation}
Dirichlet approximation gives integers $1\le B'\le\lceil H\rceil$
and $A$ with $|B'U-A|\le H^{-1}$, where $H=rlX^{c_1+\ep}$
and $c_1=1/7+\delta$. Take $q'=rl A$ and $j=l B'$. Then
\[
 q'\ll Prl^2 X^{c_1+\ep}<X^{0.819},\qquad
 |q'/P-j|\le X^{-c_1-\ep}/P .
\]
In fact $0.67+40\ep+c_1+\ep<0.818$ for $\delta<10^{-5}$.
Thus $p'=q'p/r\pm j$, with the sign in $\alpha=p/r\pm1/P$, satisfies
\[
 |q'\alpha-p'|\le X^{-c_1-\ep}/P,\qquad
 \|q'\lambda\|_\T\le q'X^{-1+30\ep}+|k|\,|q'/P-j|\ll X^{-c_1}.
\]
The reduced denominator $q_0$ of $p'/q'$ is at least $m/2$.
Otherwise the two distinct fractions $p'/q'$ and $p/r$ would satisfy
$q_0|p'/q'-p/r|\le X^{-c_1-\ep}/P+q_0/(rU)<1/r$.
Since $\|\Phi_m'\|_\infty\ll m\le P$, these estimates give
\eqref{eq:dyadic} by the $q_0\ge m/2$ argument of
Section~\ref{sec:drift}, using Lemma~\ref{lem:test} with modulus $q'$
and $Q=6/7$.

\subsection{The remaining frequencies}
Assume henceforth that \eqref{eq:small-P-rat} fails for every allowed
slope. Expand the conditions $n\equiv v\bmod r$ in \eqref{eq:global}
by additive orthogonality. This costs a factor at most $r$.
For each residue $v$ and each resulting slope $\lambda'$ put
\[
 F_0(u)=f_{x+u\gamma}(v)e(G(u)),\qquad Z(u)=e(\lambda'u)F_0(u).
\]
The function $F_0$ has period $P$ since $P|\gamma|=1$ and $P/U=r$.
Its first factor has derivative $O(1/U)$.
We will prove, for some absolute $\ep_0>0$,
\begin{equation}\label{eq:small-P-prime}
 \sum_{X<n\le2X}\Lambda(n)Z(n)\ll X^{1-\ep_0}.
\end{equation}

Let $w_k$ be the Fourier coefficients of $F_0(Pt)$. Parseval gives
\begin{equation}\label{eq:small-P-energy}
 \sum_k |w_k|^2\le1,\qquad \sum_k(k/P)^2|w_k|^2\ll1 .
\end{equation}
For $1\le M,R\le 3X$ we have
\begin{equation}\label{eq:small-P-geom}
 \mathcal T(\omega;M,R):=\frac1R\sum_{1\le h\le R}
 \min\left(1,\frac1{M\|h\omega\|_\T}\right)
 \ll L^3\left(\frac1M+
 \max_{\substack{(a_1,l)=1\\1\le l\le R}}
 \frac1{l(1+MR|\omega-a_1/l|)}\right).
\end{equation}
The minimum equals one for $h\omega\in\Z$.
Round $h\omega$ to the nearest integer and divide by $h$ to obtain
the reduced fraction $a_1/l$. Group by dyadic $l\asymp J$ and
$1+MR|\omega-a_1/l|\asymp B$. There are $O(1+J^2B/(MR))$
fractions by spacing. For each, the sum over multiples $h$ of $l$
after division by $R$ is $O(L/(JB))$, by the harmonic sum when
$B\ge2$ and by counting for $B=1$. The term involving $J^2$
therefore costs $O(L/M)$ per group. This proves \eqref{eq:small-P-geom}.

\paragraph{Type I sums.}
Use \eqref{eq:ep-vaughan} with $V=X^{0.55}$ and $V_0=X^{0.20}$.
As $VV_0^2<X$, the same grouping gives Type I sums with $D\le V$,
and Type II sums with
\begin{equation}\label{eq:small-P-rows}
 X^{0.20}\ll D\ll X^{0.45},\qquad N=X/D .
\end{equation}
Fixed powers of $L$ from coefficients and dyadic subdivisions are
absorbed by the power savings below. In Type I put $N=X/D$ as well.
Replace $F_0(Pt)$ by its Fej\'er polynomial of order
$\lfloor PX^\ep\rfloor$ at uniform cost $O(LX^{-\ep})$ by the
$O(P)$ derivative bound. Sum first over the free factor using the
geometric sum, with partial summation for a logarithm. By
\eqref{eq:small-P-energy} and Cauchy--Schwarz it suffices to save
a power in the $\ell^2$ norm over $|k|\le PX^\ep$ of
$\mathcal T(\omega_k;N,2D)$.

The $1/N$ term of \eqref{eq:small-P-geom} has norm
$O((PX^\ep)^{1/2}/N)$. For the maximum, group again by
$l\asymp J$ and $1+X|\omega_k-a_1/l|\asymp B$, using the bound
$O(1/(JB))$ on each group. One can restrict to $B\ll X$ by choosing
the numerator nearest to $l\omega_k$ among those coprime to $l$.
For $B\ge X^{20\ep}$ there are
$O(X^\ep J^2(1+PB/X))$ possible $k$, since $|a_1|\ll l X^\ep$.
The norm is thus $\ll X^{\ep/2}(1+\sqrt{PB/X})/B$.

For $B<X^{20\ep}$ we have $2J>X^{20\ep}$ by the failure of
\eqref{eq:small-P-rat}. Choose integers $1\le b_1\le\lceil X^{0.02}\rceil$
and $A_1$ with $|b_1P-A_1|\le X^{-0.02}$. Then
\[
 \|A_1a_1/l-b_1P\lambda'\|_\T
 \ll b_1PB/X+X^{-0.02+\ep}\ll X^{-0.018}.
\]
Counting residues modulo $l$ gives
$O(X^\ep((A_1,l)+lX^{-0.018}))$ possible numerators per $l$,
each allowing at most one $k$ since $PB/X=o(1)$. Summing over $l$
gives $O(X^\ep(J X^{o(1)}+J^2X^{-0.018}))$ choices, using
$\sum_{l\asymp J}(A_1,l)\ll J\tau(A_1)$ and $1\le A_1\ll X^{0.69}$.
The square root divided by $JB$ saves a power, proving the Type I bound.
This proof applies to arbitrary coefficients $O(L)$ on $d\le V$.
In particular, by \eqref{eq:truncsieve}, for every fixed $A>0$ it gives
\begin{equation}\label{eq:small-P-sieve}
  \sum_{X<n\le2X}\Lambda^\sharp(n) Z(n)\ll_A XL^{-A}.
\end{equation}

\paragraph{Averages against rational phases.}
In \eqref{eq:small-P-rows} put $A=X^{0.47}$ and let $\mathcal A$
be the reduced fractions $\nu$ of denominator at most $X^\ep$
with $|\nu|\le X^\ep/2$. Write
\[
 Z_\nu(u)=\frac1A\int_0^A Z(u+v)e(-\nu v)\dd v,\qquad
 Z_*(u)=Z(u)-\sum_{\nu\in\mathcal A} Z_\nu(u).
\]
We have $\|Z_\nu\|_\infty\le1$ and
$\|Z_*\|_\infty\le1+\#\mathcal A\ll X^{3\ep}$.
After removal of $e(\lambda'u)$ each term is $P$-periodic with
Fourier coefficients $w_k m(\omega_k)$, where respectively
\[
 m_\nu(\omega)=\int_0^1 e(A(\omega-\nu)v)\dd v,\qquad
 m_*(\omega)=1-\sum_{\nu\in\mathcal A}m_\nu(\omega).
\]
All multipliers are $O(1)$ and, for every $\nu\in\mathcal A$,
\begin{equation}\label{eq:small-P-mult}
 |m_*(\omega)|\ll\min(1,A|\omega-\nu|)+X^{-0.4}.
\end{equation}
Indeed there are $O(X^{3\ep})$ fractions, separated by at least
$X^{-2\ep}$. All terms except a nearest one in the sum of $m_\nu$
cost $O(X^{5\ep}/A)$. For that nearest one use
$|1-m_\nu(\omega)|\ll\min(1,A|\omega-\nu|)$.

\paragraph{Constant Fourier coefficient of the shifted product.}
For $Z_\diamond=Z_*$ or $Z_\nu$ take, respectively,
\[
 R=\lfloor X^{0.48}/D\rfloor\quad\text{or}\quad
 R=\lfloor NX^{-5\ep}\rfloor .
\]
The Type II sums have coefficients of modulus at most one after
normalization. Dropping the boundary blocks costs
$O(\|Z_\diamond\|_\infty R/N)$ after division by $DN$.
For the sum $S_\diamond$ on complete blocks
apply \eqref{osc:four} with modulus one, graph identically one
and weight $Z_\diamond$. Put
$B_{d,h}(t)=Z_\diamond(Pt+dh)\overline{Z_\diamond(Pt)}$. This gives
\begin{equation}\label{eq:small-P-four}
 \frac{|S_\diamond|^4}{(DN)^4}
 \ll\frac1R\sum_{|h|<R}\frac1N\sum_{n\asymp N}
 \abs{\frac1D\sum_{d\asymp D}B_{d,h}(dn/P)}^2 .
\end{equation}
The diagonal costs $O(X^{12\ep}/R)$. By the translation identity
as in \eqref{osc:constant}, the constant coefficient of $B_{d,h}$
is $\sum_k|w_k m(\omega_k)|^2e(\omega_k dh)$.
Using Cauchy--Schwarz with \eqref{eq:small-P-energy} and summing
geometrically in $d$, its contribution for nonzero shifts is
\[
 \ll \sum_k |w_k m(\omega_k)|^2\mathcal T(\omega_k;D,R).
\]
For $Z_*$ discard $|k|>PX^\ep/4$ at cost $O(X^{-2\ep})$.
In \eqref{eq:small-P-geom} fractions outside $\mathcal A$ cost
$O(X^{-\ep})$ inside the maximum, by their denominator or distance
from $\omega_k$. For $\nu\in\mathcal A$ multiplication by
$|m_*(\omega_k)|^2$ gives $O(A/(DR)+X^{-0.8})$ by
\eqref{eq:small-P-mult}. Thus this contribution is $O(L^3X^{-\ep})$.
For $Z_\nu$ the terms $|k|>PX^\ep$ cost $O(A^{-2})$ since then
$|m_\nu(\omega_k)|\ll1/A$. For the rest the failure of
\eqref{eq:small-P-rat} bounds the maximum by
$O(X^{-20\ep}+X^{1-30\ep}/(DR))=O(X^{-20\ep})$.

\paragraph{Nonconstant Fourier coefficients.}
Approximate each $B_{d,h}$ by its Fej\'er polynomial of order
$M=\lfloor\sqrt X\rfloor$. As in \eqref{osc:spacing}, the nonconstant
contribution to \eqref{eq:small-P-four} is
\[
 \ll X^{12\ep+o(1)}
       (D^{-1}+P/X+M/P+M/N)\ll X^{-0.04}.
\]
Indeed the squared coefficient sum per row is $\ll X^{12\ep}$.
The products $kd\ne0$, $|k|\le M$, for each frequency interval of
length $1/N$ lie in $O(1+MD/P)$ intervals of length $O(1+P/N)$,
each integer having $X^{o(1)}$ representations.

For $Z_\nu$ the derivative of $e(-\nu u)Z_\nu(u)$ is bounded by $2/A$
by sliding the interval of integration. Hence $|B_{d,h}'|\ll P/A$,
giving a uniform approximation error $O(LP/(AM))$.
For $Z_*$ the translation parameters belong to $[0,A]$, and $D R\asymp X^{0.48}$.
Put $Z_1=C X^{0.48}$ for a sufficiently large absolute $C$.
Differentiating the products of translates as in
Section~\ref{osc:section} gives
\[
 |B_{d,h}'(t)|\ll X^{6\ep}
 \left(r+P\int_{|v|\le Z_1}|G''(Pt+v)|\dd v\right).
\]
The linear phases cancel upon differentiation, and the amplitude
derivatives cost $O(P/U)=O(r)$. At $t=j/P+s$, uniformly in $s$,
the bracket has root mean square $O(Z_1)$ over $j\asymp X$.
Indeed Cauchy--Schwarz in $v$ and overlap $O(Z_1)$ bound the
mean square of the integral term by
$O(Z_1^2P^2 r^{-2}/U^2)$ using \eqref{eq:primitiveL2} and $U\le X$.
Passing to $j=dn$ by $\sum_{j\ll X}\tau(j)^2\ll XL^3$ and integrating
against the Fej\'er kernel gives mean absolute error
$O(X^{6\ep}L^{5/2}Z_1/M)$ over the rectangle. Both functions have
modulus $O(X^{6\ep})$, so the change in \eqref{eq:small-P-four}
is $O(X^{-0.01})$.

Taking fourth roots and restoring boundary blocks gives a power
saving for $Z_*$ and $O(LX^{-5\ep})$ for each $Z_\nu$.
Since $\#\mathcal A\ll X^{3\ep}$, their sum still saves a power.
This proves \eqref{eq:small-P-prime}. Take $A>D_0+2$ in
\eqref{eq:small-P-sieve} and restore the factor $r\le L^{D_0}$.
Thus \eqref{eq:dyadic} follows from \eqref{eq:global} and the
mass bound for $|\Omega_X|$, completing the proof of
\eqref{eq:dyadic} in all cases.

\section{Prime averages and convergence of orbit measures}\label{sec:conclusion}
\subsection{Proof of the comparison theorems}\label{sec:progressions}
We return to $s\ge1$ and write $T=T_g$. Suppose the Fourier
and mean hypotheses of Theorem~\ref{thm:main}
or~\ref{thm:dependent} hold. Fix integers $\ell,d\ge1$ with
$\mathfrak m(T)\mid d$, and put $d_\ell=\operatorname{lcm}(d,\ell)$.
For every $a\bmod\ell$ we claim
\begin{equation}\label{eq:fixed-class}
 \frac1N\sum_{\substack{p\le N\\p\equiv a\bmod\ell}}
   (\log p) F(T^pZ)
 =\frac1N\sum_{\substack{1\le n\le N\\n\equiv a\bmod\ell}}
   \rho_{d_\ell}(n)F(T^nZ)+o(1)
\end{equation}
with the uniformity of the two theorems. It suffices to take
$F(x,y)=e(bx+k\cdot y)$, $k\in\Z^s$, by uniform approximation.

First reduce to one vertical coordinate. For $0\le h<\ell$ set
$g_h=k\cdot g+h/\ell$, $Z_k=(x,k\cdot y)$ and $F_1(x,v)=e(bx+v)$.
Then
\[
 e(hn/\ell)F(T^nZ)=F_1(T_{g_h}^n Z_k).
\]
The scalar families are compact and satisfy the same type of
Fourier bound. For \eqref{eq:dep} take $\ell s_0$ in place
of $s_0$ and multiply $M$ by $\ell(1+|k|)$.
This works also for $k=0$.
By \eqref{eq:dyadic} and Fourier inversion modulo $\ell$,
\[
 \frac1X\sum_{\substack{X<n\le2X\\n\equiv a\bmod\ell}}
       \big(\Lambda(n)-\rho_{P(R)}(n)\big)F(T^nZ)=o(1).
\]

Next, \eqref{eq:tailall} and $\sigma>1$ give a uniform $L^2$
bound for the weak derivative of $g_h$, hence a common
$1/2$-H\"older bound by Cauchy--Schwarz.
We have $\ell(P(R))\le 2(\log X)^{1/4}$, where $\ell(\cdot)$
denotes the function of Lemma~\ref{lem:sift}.
Apply \eqref{eq:sieve-removal} to $T_{g_h}$ with initial point
$T_{g_h}^{X+1}Z_k$, $l=1$, $b_0=X+1$ and
$B$ larger than the primes dividing $d_\ell$.
The choice of $d'$ there depends only on $P(R)$ and $B$.
Thus in the last display we may replace $\rho_{P(R)}$
by $\rho_{d'}$ at cost $O(B^{-2})$, with $\rad d_\ell\mid d'$
for large $X$.

For fixed $B$ there are finitely many $d'$. We show that
each $\rho_{d'}$ can be replaced by $\rho_{d_\ell}$ at cost
$o(1)$. Put $D=\operatorname{lcm}(d_\ell,d')$.
Along any sequence with $X\to\infty$ pass to a subsequence on
which the maps converge to a member $T_0$ of the family and the
orbit measures on the class $0\bmod D$, normalized to have
mass one, converge weakly to a measure $\nu$. The initial
points may vary. Translation of the summation interval shows that
$\nu$ is $T_0^D$-invariant and the limit on the class $j\bmod D$
is $(T_0^j)_*\nu$. By Lemma~\ref{lem:rational} this depends only
on $j\bmod\gcd(D,t(T_0))$. All prime divisors of this gcd divide $d$.
The extra factors of $\rho_{d'}$ are $\rho_p$ for $p\mid d'$,
$p\nmid d_\ell$. On averaging over $j\bmod D$ each has mean one
independently of the limiting measures, $\rho_{d_\ell}(j)$ and
the class $j\bmod\ell$, by the Chinese remainder theorem.
This proves the replacement uniformly.

Let $X$ tend to infinity and then let $B$ tend to infinity.
Summation over dyadic intervals proves \eqref{eq:fixed-class}.
Indeed the initial segment has weight bounded by a constant
times its length, rounding costs $O((\log N)^2)$ and proper
prime powers have total weight $O(\sqrt N(\log N)^2)$.
By the prime number theorem the sum over all $p\le N$ of
$|(\log p)/N-1/\pi(N)|$ is $o(1)$, as is seen by first restricting
to $p>N/(\log N)^2$. This gives the same comparison for ordinary
prime averages.

Taking $\ell=1$ proves sufficiency in both theorems. For necessity
suppose $p_0\mid t(T)$ is prime and $p_0\nmid d$.
Let $H$ be an eigenfunction with eigenvalue $\zeta$ of order
$p_0$ and choose a continuous $F$ with
$\langle F,H\rangle_{L^2(m_{s+1})}\ne0$.
Taking the inner product with $H$ multiplies this scalar by
$\zeta^n$ for $F\circ T^n$. The period mean of $\rho_d(n)\zeta^n$
is zero, whereas that of $\rho_{\mathfrak m(T)}(n)\zeta^n$ is
$-1/(p_0-1)$. Applying sufficiency with $\mathfrak m(T)$
therefore excludes the comparison with $d$, for either prime
weight. This proves Theorems~\ref{thm:main} and~\ref{thm:dependent}.

\begin{corollary}\label{cor:progressions}
Under the hypotheses of Corollary~\ref{cor:regularity}, suppose
$T$ is uniquely ergodic. For fixed $\ell\ge1$, $a\bmod\ell$
and $F\in C(\T^{s+1})$,
\[
 \frac1N\sum_{\substack{p\le N\\p\equiv a\bmod\ell}}
   (\log p) F(T^pZ)
 \longrightarrow \frac{\one_{(a,\ell)=1}}{\ph(\ell)}\int F\dd m_{s+1}
\]
with the same uniformity and the same limit for weight $1/\pi(N)$
per prime.
\end{corollary}
\begin{proof}
Take $d=1$ in \eqref{eq:fixed-class} and apply the uniform
ergodic theorem to $T^\ell$, using Lemma~\ref{lem:rational}.
\end{proof}

\paragraph{Sifted averages on progressions.}
Under the same assumptions, if $\int F\dd m_{s+1}=0$, then for
every fixed $h\in\Z$,
\[
 \sup_{Z\in\T^{s+1},\ u\in\Z}
 \abs{\frac1N\sum_{0\le n<N}\rho_d(n+u)e(hn/\ell)
                        F(T^nZ)}=o(1)
 \qquad\big(\log\log(100d)\le2(\log N)^{1/4}\big).
\]
Indeed for a nonconstant character use the same scalar twist
and \eqref{eq:sieve-removal}. For each fixed terminal modulus
split into classes modulo its least common multiple with $\ell$.
Apply the uniform ergodic theorem to the corresponding power of
$T$, then let $B\to\infty$. The mass bound in \eqref{eq:sift}
gives the result by uniform approximation. Fourier inversion
in $h$ gives the same cancellation on each class modulo $\ell$.

\subsection{Visits to open sets along the primes}
Kanigowski, Lema\'nczyk and Radziwi{\l}{\l}
\cite[p.~5, item~(1)]{KLR} announced density of every prime
orbit for minimal non-uniquely ergodic analytic circle extensions.
Huang, Shao, Xu and Ye \cite[Theorems A and B, Conjecture~1]{HSXY}
proved that every totally minimal system has a point with dense
prime orbit. For totally minimal point-distal systems they proved
density at every point under the Dickson--Hardy--Littlewood
conjecture and asked for an unconditional result. The following
gives this conclusion for the extensions considered here.
They are distal, since distinct base points retain their distance
and so do two points in a common fibre.

\begin{corollary}\label{cor:minimal}
Assume either comparison theorem, and let $(a,\ell)=1$.
If $T$ is minimal, then for every nonempty open set $V$,
\[
 \liminf_{N\to\infty}\ \inf_Z
 \frac{\#\{p\le N:p\equiv a\bmod\ell,\ T^pZ\in V\}}{\pi(N)}>0.
\]
In general, put $D=\operatorname{lcm}(\mathfrak m(T),\ell)$ and
$M_Z=\overline{\{T^{Dn}Z:n\ge0\}}$. For every $Z$, the set of
accumulation points along these primes is
\begin{equation}\label{eq:prime-support}
 \bigcup_{\substack{0\le j<D\\(j,D)=1\\j\equiv a\bmod\ell}}
       T^j M_Z .
\end{equation}
Every subsequential limit of the prime orbit measures on the class
has precisely this support.
\end{corollary}
\begin{proof}
Take a minimal set for $T^D$. It projects onto the base, so its
vertical translates are minimal sets covering the whole space.
In particular each $M_Z$ is minimal. Any limit of the ordinary
$T^D$-orbit measures at $Z$ has full support on $M_Z$.
By \eqref{eq:fixed-class}, passing to a further subsequence
if needed, each prime limit is a positive multiple of the sum
of the images of such a measure under the $T^j$ in
\eqref{eq:prime-support}. This proves the support assertion.
All primes except the divisors of $D$ in the class yield points
of the displayed union, and every point in the support is an
accumulation point.

If $T$ is minimal then so is $T^D$, since the finitely many
$T$-translates of one minimal $T^D$-set cover the connected torus
and intersecting translates coincide. Choose a nonzero continuous
$0\le F\le\one_V$. Its integral has a positive minimum over
the compact set of $T^D$-invariant probabilities by full support.
This gives a positive uniform lower bound for its sufficiently
long $T^D$-averages by compactness. Keep one class $j$ in
\eqref{eq:fixed-class} lifting $a$ to a unit modulo $D$.
Such a class exists by the Chinese remainder theorem.
\end{proof}

\subsection{Inversion at a fixed starting point}
Let $m=\mathfrak m(T)$. For a fixed reduced class $a\bmod\ell$
put $D=\operatorname{lcm}(m,\ell)$ and
\[
   \mathcal J=\{j:0\le j<D,\ (j,D)=1,\ j\equiv a\bmod\ell\},
   \qquad
   \mathcal A_{a,\ell}\nu=\frac1{|\mathcal J|}
                            \sum_{j\in\mathcal J}(T^j)_*\nu .
\]
Here $|\mathcal J|=\ph(D)/\ph(\ell)$. For $\ell=1$ write
$\mathcal A_m$ for this operator. We use weak convergence against
continuous functions.

\begin{proposition}\label{prop:inversion}
Under either comparison theorem, for each $Z$ the sets of
subsequential limits of
\[
 \nu_N=\frac1N\sum_{0\le j<N}\delta_{T^{Dj}Z},
 \qquad
 \pi_N^{Z,a,\ell}=\frac{\ph(\ell)}{\pi(N)}
       \sum_{\substack{p\le N\\p\equiv a\bmod\ell}}\delta_{T^p Z}
\]
correspond bijectively under $\nu\mapsto\mathcal A_{a,\ell}\nu$.
In particular the two sequences converge simultaneously.
\end{proposition}
\begin{proof}
For each continuous test the difference between $\pi_N^{Z,a,\ell}$
and $\mathcal A_{a,\ell}\nu_{\lfloor N/D\rfloor}$ tends to zero
by \eqref{eq:fixed-class}, after separating the classes modulo $D$.
Every limit of $\nu_N$ is $T^D$-invariant.
On the space of $T^D$-invariant finite complex measures the
operator $T_*$ has $D$th power equal to the identity.
Decompose by the finite Fourier projections
$D^{-1}\sum_{j=0}^{D-1}e(-uj/D)T_*^j$, $0\le u<D$.
On the $u$th summand the multiplier of $\mathcal A_{a,\ell}$
is the average of $e(uj/D)$ on $\mathcal J$. Now $D/\ell$ is
squarefree and coprime to $\ell$. By the Chinese remainder
theorem the multiplier is a unit complex number from the fixed
class modulo $\ell$ times
\[
 \prod_{\substack{p\mid D/\ell\\p\nmid u}}\frac{-1}{p-1}.
\]
Thus $\mathcal A_{a,\ell}$ is injective on these measures,
and compactness of the space of probabilities gives the result.
\end{proof}

In particular, convergence on one reduced class implies convergence
on every reduced class of that modulus. For every $T$-invariant
probability all these limits exist almost everywhere, by the
pointwise ergodic theorem for the powers of $T$ on a countable
dense set of tests.

\subsection{Orbit measures with varying initial point}
For a continuous map $S$ on a compact metric space $M$, let
$\mathcal V(S)$ be the set of all weak limits of
\[
  \nu_N^Z(S)=\frac1N\sum_{0\le n<N}\delta_{S^n Z}
\]
along sequences with $N\to\infty$ and $Z\in M$ allowed to vary.
This is a compact set of invariant probabilities.
Winkler \cite[Theorem, p.~157]{Winkler} proved that for a system
with a recurrent transitive point, a residual set of points realizes
the union of the limit sets over all transitive starting points.
For minimal systems we include varying starts in the description.

\begin{lemma}\label{lem:dense-limits}
If $M$ is connected, $\mathcal V(S)$ is connected.
If $S$ is minimal, the set of initial points at which the
subsequential limits are exactly $\mathcal V(S)$ is a dense
$G_\delta$. For a minimal torus extension of the form $T_g$ or a power of it, this set consists of all points above a dense $G_\delta$
in the base.
\end{lemma}
\begin{proof}
In the first case the image of $M$ under $Z\mapsto\nu_N^Z(S)$ is
connected at each $N$. Successive images are at distance tending
to zero in the Hausdorff metric for weak convergence, by the
uniform $O(1/N)$ change on functions bounded by one.
If two open sets with disjoint closures separated the limiting
set, their union would contain all sufficiently late images by
compactness. Thus all late images would lie in just one of the
two sets.

For the second assertion take any basic open set $U$ of measures
meeting $\mathcal V(S)$ and any $J\ge1$. The open set
$\bigcup_{N\ge J}\{Z:\nu_N^Z(S)\in U\}$ is dense. Indeed for any
nonempty open set $V\subset M$, finitely many $S^{-j}V$ with
$j\ge0$ cover $M$. Move a sequence of starts realizing a limit
in $U$ into $V$ by these bounded shifts. Its limit is unchanged.
Intersect over a countable base and all $J$ and use the Baire
theorem. For such an extension the vertical translations commute with
$S$, so the resulting set is invariant under every vertical
translation. Its section at fibre coordinate zero has the
required property.
\end{proof}

\subsection{Convergence and divergence of character averages}
With $\mathcal K$ and $\zeta_k$ as in Lemma~\ref{lem:rational},
write $\mathcal K_m=\{k\in\mathcal K:\zeta_k^m=1\}$ and choose
a transfer $\xi_k$ in \eqref{eq:rat-section} for each
$k\in\mathcal K$. As before $m=\mathfrak m(T)$. Consider the
condition
\begin{equation}\label{eq:every-cob}
 k\cdot(g-\mu_g)=h_k\circ R_\alpha-h_k,\qquad h_k\in C(\T,\R).
\end{equation}

\begin{theorem}\label{thm:torusconvergence}
Assume either comparison theorem. For each character
$e(bx+k\cdot y)$ the following assertions hold for both prime weights.
\begin{enumerate}
\item If $k\notin\mathcal K_m$, the averages tend uniformly to zero.
\item If $k\in\mathcal K_m$ and \eqref{eq:every-cob} holds,
      the averages converge uniformly.
\item If $k\in\mathcal K_m$ and \eqref{eq:every-cob} fails,
      there is a number $a(k)\in[0,1]$, independent of $b$,
      such that the set of subsequential limits is
      \begin{equation}\label{eq:annulus}
       \{z\in\C:a(k)c(b,k)\le|z|\le c(b,k)\},\qquad
       c(b,k)=\frac{|\widehat{\xi_k}(-b)|}
                        {\ph(\operatorname{ord}\zeta_k)}
      \end{equation}
      for a dense $G_\delta$ of $x$ and all $y$.
      One can take the same set of $x$ for all these characters.
\end{enumerate}
Convergence of the prime averages for every continuous function
at every point is equivalent to \eqref{eq:every-cob} for every
$k\in\mathcal K$. In this case convergence is uniform in the
initial point.
\end{theorem}
\begin{proof}
If $k\notin\mathcal K_m$ every $T^m$-invariant probability
has vanishing conditional coefficient $u_k$ by the proof of
Lemma~\ref{lem:rational}. Thus on each class modulo $m$ the
ordinary averages of this character tend uniformly to zero,
by taking limits with varying starts. Apply \eqref{eq:maincompare}.
Under \eqref{eq:every-cob} we have
\[
 k\cdot S_ng(x)=n k\cdot\mu_g+h_k(x+n\alpha)-h_k(x).
\]
Approximate $e(h_k)$ by trigonometric polynomials. Uniform
convergence on each class follows from the geometric sum formula.

In the third case set $R=T_{k\cdot g}$.
We first show that $R$ is minimal. To see this,
take a minimal closed invariant subset $M$ and let $H$ be
its group of vertical translation symmetries. The projection of
$M$ on the base is the whole circle. Two translates of $M$
which meet coincide, so each fibre $M_x$ is one coset of $H$.
If $H$ is proper it is finite, of order $d$. The map
$\psi(x)=e(dv)$ for $v\in M_x$ is continuous by compactness, and
$\psi(x+\alpha)=e(dk\cdot g(x))\psi(x)$. Write
$\psi(x)=e(jx+h(x))$ with $j\in\Z$, $h$ real continuous and periodic.
The difference $dk\cdot g-j\alpha-h\circ R_\alpha+h$ is a
continuous integer-valued function, hence constant. Subtracting
its mean and dividing by $d$ gives \eqref{eq:every-cob},
a contradiction. Thus $M=\T^2$. The same holds for $R^m$, since the finitely
many $R$-translates of a minimal set for $R^m$ cover the connected
torus and intersecting translates coincide.

For each $R^m$-invariant probability $\nu$, disintegrate over
the base and write
\[
  \int e(v)\dd\nu_x(v)=z_\nu\,\xi_k(x),\qquad |z_\nu|\le1.
\]
Indeed the quotient by $\xi_k$ is invariant under the rotation
by $m\alpha$. The function $\nu\mapsto z_\nu$ is continuous
on these probabilities, since for any $b$ with
$\widehat{\xi_k}(-b)\ne0$ the integral of $e(bx+v)$ is
$z_\nu\widehat{\xi_k}(-b)$. The image of $\mathcal V(R^m)$
is compact, connected by Lemma~\ref{lem:dense-limits} and
invariant under all rotations of the complex plane about zero.
It contains $1$, since the invariant graph $e(v)=\xi_k(x)$ for
$R^m$ carries an ergodic measure isomorphic to the base rotation,
and almost every point for that measure is generic.
Consequently the image is the closed annulus $a(k)\le |z|\le1$.

The action of $R_*$ on $z_\nu$ is multiplication by $\zeta_k$.
The average over the units modulo $m$ therefore multiplies it by
$\mu(o)/\ph(o)$ with $o=\operatorname{ord}\zeta_k$, as in the
proof of Proposition~\ref{prop:inversion}. Apply
Lemma~\ref{lem:dense-limits} to $R^m$ and use the comparison
for $T$ with $v=k\cdot y$. This gives \eqref{eq:annulus},
simultaneously for all characters by countable intersection.

If \eqref{eq:every-cob} fails at some $k\in\mathcal K$, it still
fails at $(\operatorname{ord}\zeta_k)k\in\mathcal K_m$ by division.
Choose $b$ with nonzero outer radius for this multiple. We obtain
divergence on the stated set. The converse follows by uniform
trigonometric approximation.
\end{proof}

For $s=1$, either $\mathcal K=\{0\}$, which is equivalent
to unique ergodicity by Lemma~\ref{lem:rational}, or
\eqref{eq:every-cob} for a single nonzero $k\in\mathcal K$
is equivalent to the continuous coboundary condition for $g-\mu_g$.
This proves Theorem~\ref{thm:allpoints}.

\section{Fourier criteria for cohomology and unique ergodicity}\label{sec:spectral}\label{sec:endpoint-examples}

We take $s=1$. For real $g$ we determine the nonzero $\tau\in\R$
for which $e(\tau g)$ is measurably cohomologous to a constant,
and we compute all such constants.
Our first test uses all frequencies below successive convergent
denominators and applies to every absolutely continuous lift.
A second test uses only selected multiples of each denominator.
The prime conclusions in this section assume the hypotheses of
Theorem~\ref{thm:main} or Theorem~\ref{thm:dependent}.

\subsection{Truncated transfers and resonant blocks}

Write $p_j/q_j$ for the convergents of $\alpha$, retaining the later
one if the initial denominator repeats. Put $Q_j=q_{j+1}$ and
$B_j=Q_j/q_j^2$. For real $g\in L^2(\T)$ let $a_m=\widehat g(m)$
and $v=a_0$. Write $\Delta V(x)=V(x+\alpha)-V(x)$.
For fixed $\tau\in\R\setminus\{0\}$ define
\[
 V_j(x)=\sum_{0<|m|<Q_j}\frac{a_m e(mx)}{e(m\alpha)-1},\qquad
 F_j=e(\tau V_j),\qquad A_j(\tau)=\max_{b\in\Z}|\widehat F_j(b)|.
\]
In each block $q_j\le m<Q_j$ retain the frequencies
$\mathcal R_j=\{lq_j: l\in\Z,\ 1\le l<Q_j/(2q_j)\}$. Set
\[
 P_j(t)=2\operatorname{Re}\!\sum_{lq_j\in\mathcal R_j}
 \frac{a_{lq_j}}{e(lq_j\alpha)-1}e(lt),\qquad
 u_j=e(\tau P_j),\qquad M_j=\max_{\ell\in\Z}|\widehat u_j(\ell)|.
\]
Choose a maximizing index $\ell_j$ for $M_j$. Both maxima are attained
and positive by Parseval. The hypotheses below are alternatives,
\begin{equation}\label{eq:spec-raj}
 |ma_m|\longrightarrow0\qquad(|m|\to\infty)
\end{equation}
and
\begin{equation}\label{eq:spec-hyp}
 \sum_j E_j^2<\infty,\qquad
 E_j^2=q_j^2\sum_{m\in\mathcal R_j}|a_m|^2+
 \sum_{\substack{q_j\le m<Q_j\\m\notin\mathcal R_j}}
 \frac{|a_m|^2}{\|m\alpha\|_\T^2}.
\end{equation}

\begin{theorem}\label{thm:spectral}
Assume either \eqref{eq:spec-raj} or \eqref{eq:spec-hyp}.
Then $A_j(\tau)$ has a limit. The equation
\begin{equation}\label{eq:spec-equation}
 e(\tau g(x))=\lambda\,\xi(x+\alpha)\overline{\xi(x)}
 \quad\text{a.e.},\qquad |\xi|=|\lambda|=1,
\end{equation}
has a measurable solution for some constant $\lambda$ if and only
if $\lim_j A_j(\tau)>0$. In this case $M_j\to1$, the series
$D_\tau=\sum_j\ell_j(q_j\alpha-p_j)$ converges absolutely and
the possible constants are exactly
\[
 \lambda=e(\tau v+D_\tau+m\alpha),\qquad m\in\Z.
\]
In the soluble case $D_\tau\in\mathbb Q+\mathbb Q\alpha$ if and only if
$\ell_j=0$ eventually.

Under \eqref{eq:spec-hyp} the condition $\lim_j A_j(\tau)>0$ is equivalent
to $\sum_j(1-M_j)<\infty$. In particular, under \eqref{eq:spec-hyp}
and $\tau v\in\mathbb Q+\mathbb Q\alpha$, a solution with $\lambda=1$
exists precisely when
\begin{equation}\label{eq:spec-centred}
 \tau v\in\Z+\Z\alpha\quad\text{and}\quad
 \sum_j\left(1-\abs{\int_\T e(\tau P_j(t))\dd t}\right)<\infty .
\end{equation}
\end{theorem}

Host and Kra \cite[\href{https://sites.math.northwestern.edu/brk762/papers/odd.pdf}{authors' version}, Proposition 3, p.~8]{HK}
characterize cohomology
to a constant by convergence of cocycle products to one in $L^2$
after scalar normalization along every return sequence.
For a centred interval indicator and nonintegral
$\tau$, Guenais and Parreau \cite[Theorem 1, p.~5]{GP} give
an arithmetic criterion and determine the admissible constants by an expansion
of the interval length in terms of convergents. In
Theorem~\ref{thm:spectral} the maximizing Fourier indices determine
the correction $D_\tau$. For a related product condition see
Wang \cite[Hypothesis 2.4 and Lemma 7.2, pp.~6--7 and 20--21]{Wang}.
Under his degree-zero, regularity and Fourier support hypotheses,
a measurable invariant section implies a nonvanishing tail product
of the moduli of phase averages over the selected Ostrowski digit
ranges.

\paragraph{Fourier decay and integrability of the derivative.}
Absolute continuity implies \eqref{eq:spec-raj} by the
Riemann--Lebesgue lemma applied to $g'$.
We have $E_j\ll\max_{q_j\le m<Q_j}m|a_m|$. Indeed, put
$q=q_j$, $Q=Q_j$. The first sum in $E_j^2$ costs at most the
squared maximum times $\sum_{l\ge1}l^{-2}$. For $Q/2\le m<Q$
the points $m\alpha$ together with zero are $1/(2Q)$-separated
by best approximation. The sum of inverse squared distances to zero
is therefore $O(Q^2)$. For $m<Q/2$ with $q\nmid m$,
$\|m\alpha\|_\T\ge\|mp_j/q\|_\T/2$. On $lq\le m<(l+1)q$
permutation of the residues bounds the corresponding sum by $O(q^2)$.
Summing with the weight $(lq)^{-2}$ proves the assertion.
Thus $E_j\to0$ in either case, and $|a_m|\ll |m|^{-1-\beta}$
for any $\beta>0$ gives \eqref{eq:spec-hyp} since $q_{j+2}\ge2q_j$.

Condition \eqref{eq:spec-hyp} also holds for absolutely continuous $g$ with
$\Phi_{1/2}(|g'|)\in L^1$, where
$\Phi_{1/2}(t)=t\sqrt{\log(\mathrm e+t)}$. This includes $W^{1,p}$
for $p>1$. We give a proof of Zygmund's lacunary estimate.
If $n_j$ are positive integers with $n_{j+3}\ge2n_j$, then for
finite sums and integers $k\ge1$,
\begin{equation}\label{eq:end-lac}
 \norm{\sum_j z_j e(n_jx)}_{2k}\ll\sqrt{k}
 \left(\sum_j |z_j|^2\right)^{1/2}.
\end{equation}
Split into three residue classes of $j$ and work in one, with
$\sum|z_j|^2=1$. For $P=\sum z_je(n_jx)$ and real $s$,
\[
 \exp(s\operatorname{Re}P)
 \le \exp(2s^2)\prod_{|sz_j|\le1/2}
       (1+s\operatorname{Re}(z_je(n_jx))).
\]
This follows from $\exp(t)\le(1+t)\exp(2t^2)$ for $|t|\le1/2$
and $|sz_j|\le2|sz_j|^2$ on the omitted indices.
The product integrates to one since each frequency exceeds the sum
of all preceding ones. Applying the bound to $\pm P,\pm iP$ with
$s=u/8$ gives $|\{x:|P(x)|>u\}|\ll\exp(-cu^2)$ for $u>0$
and an absolute $c>0$. Integration gives \eqref{eq:end-lac}
and $\int\exp(c|P|^2/2)\ll1$. By duality and
$ab\ll\Phi_{1/2}(a)+\exp(cb^2/2)$ for $a,b\ge0$, we get
\begin{equation}\label{eq:end-zyg}
 \left(\sum_j|\widehat f(n_j)|^2\right)^{1/2}
 \ll 1+\int_\T\Phi_{1/2}(|f|).
\end{equation}
Take $n_j\in[q_j,Q_j)$ maximizing $m|a_m|$ and $f=g'$.
Then $n_{j+3}\ge2n_j$ and $2\pi n_j|a_{n_j}|=|\widehat f(n_j)|$.
This proves the assertion. Both estimates also hold for $n_j=lq_j$
uniformly in $l\in\Z\setminus\{0\}$, by reflection for negative $l$.

For rotations with bounded partial quotients, Rozhdestvenskii
\cite[Theorem 2 and Corollary 2, p.~778]{Roz} proved additive
cohomology to the mean under this first derivative condition and
deduced an ergodicity criterion. His examples also show why the
two tests have different hypotheses. For $\alpha=(\sqrt5-1)/2$,
all $\mathcal R_j$ are empty and $M_j=1$. For this rotation and
each $0<\epsilon<1/2$, \cite[Theorem 1 and Remark 1, p.~778]{Roz}
gives an absolutely continuous real periodic lift with
$|g'|\log^{1/2-\epsilon}(\mathrm e+|g'|)$ integrable for which
\eqref{eq:spec-equation} fails at every nonzero integer $\tau$
and every constant $\lambda$.

\begin{proof}[Proof of Theorem~\ref{thm:spectral}]
\emph{Truncation errors.}
Write $A_j=A_j(\tau)$ and $R_j=g-v-\Delta V_j$.
Let $C_j$ be the part of $V_j$ with $q_j\le|m|<Q_j$ outside
$\pm\mathcal R_j$. Thus
$V_j-V_{j-1}=P_j(q_j\,\cdot)+C_j$ for consecutive indices.
Under either hypothesis $E_j\to0$. By Parseval,
\[
 \|C_j\|_2\ll E_j,\qquad
 \|P'_j\|_2\ll E_jQ_j/q_j,\qquad
 \|V'_j\|_2\ll\sum_{h\le j}E_h Q_h=o(Q_j).
\]
Indeed $\|lq_j\alpha\|_\T\asymp l/Q_j$ on the retained frequencies
and $\|C_j'\|_2\ll Q_j E_j$. The last estimate uses geometric
growth every two indices.
We claim
\begin{equation}\label{eq:full-tail}
 \sup_{1\le n\le Q_j}\|S_n R_j\|_2=o(1).
\end{equation}
Under \eqref{eq:spec-raj} put $Q=Q_j$. On any $lQ\le m<(l+1)Q$,
$l\ge1$, the points $m\alpha$ are $1/(2Q)$-separated.
Hence $\sum_m\min(Q^2,\|m\alpha\|_\T^{-2})\ll Q^2$ on that
interval, even if one point is exceptionally close to zero.
By Parseval and the geometric sum bound this part of the squared
norm costs $\ll l^{-2}\sup_{m\ge Q}|ma_m|^2$. Summation proves
\eqref{eq:full-tail}. Under \eqref{eq:spec-hyp}, orthogonality gives
\begin{equation}\label{eq:end-blocks}
 U=\sum_j C_j\in L^2,\qquad
 g=v+\Delta U+\sum_j\Delta(P_j(q_j\,\cdot))\quad\text{in }L^2.
\end{equation}
The discarded tail costs at most $2\|\sum_{h>j}C_h\|_2=o(1)$
after telescoping. For the remaining terms use
$\|nq_h\alpha\|_\T\le Q_j/Q_h$ and the derivative bound to obtain
a total cost $\ll Q_j\sum_{h>j}E_h/q_h=o(1)$.

\emph{The full transfer.}
Suppose first that $\limsup_j A_j>0$. Along a subsequence choose
maximizers $\kappa_j$ with $A_j$ bounded away from zero. After multiplying
by scalar phases, the functions $e(-\kappa_jx)F_j(x)$ have positive real
means bounded away from zero. Pass to a weak $L^2$ limit $H\ne0$
and a limit $\gamma$ of $e(\kappa_j\alpha)$ on a further subsequence.
Since $\Delta V_j\to g-v$ in $L^2$, the translation quotients
converge in $L^2$ to
$\bar\gamma e(\tau(g-v))$. Hence
$H(x+\alpha)=\bar\gamma e(\tau(g(x)-v))H(x)$, by testing against
bounded functions and using weak convergence. Ergodicity makes
$|H|$ a positive constant and normalization gives
\eqref{eq:spec-equation} with $\lambda=\gamma e(\tau v)$.
Guenais and Parreau \cite[p.~18]{GP} also use nonzero weak limits
of approximate transfers for step functions.

Conversely suppose \eqref{eq:spec-equation} holds. Put
$H_j=F_j\bar\xi$. By \eqref{eq:full-tail},
\[
 H_j(x+n\alpha)\overline{H_j(x)}
 =(\lambda e(-\tau v))^n e(-\tau S_n R_j(x))
 =(\lambda e(-\tau v))^n+o_{L^2}(1)
\]
uniformly for $1\le n\le Q_j$. Every point of $\T$ lies within
$2/Q_j$ of one of these $n\alpha$, since the convergent grid
of mesh $1/Q_j$ moves by at most $1/q_{j+2}$.
Since $\|F_j'\|_2=o(Q_j)$ and translations of $\xi$ are continuous
in $L^2$, we obtain
\[
 \inf_{t\in\T}\abs{\int_\T H_j(x+t)\overline{H_j(x)}\dd x}=1-o(1).
\]
Integrating the squared modulus and applying Parseval gives
$1-o(1)=\sum_b|\widehat H_j(b)|^4\le\max_b|\widehat H_j(b)|^2$.
Choose $b_j$ maximizing $|\widehat H_j(b)|$ and take
$c_j=\widehat H_j(b_j)/|\widehat H_j(b_j)|$.
Since $\|H_j-c_je(b_j\,\cdot)\|_2^2=2-2|\widehat H_j(b_j)|$,
\begin{equation}\label{eq:spec-align}
 F_j(x)=c_je(b_jx)\xi(x)+o_{L^2}(1),\qquad
 e(b_j\alpha)\longrightarrow\lambda e(-\tau v).
\end{equation}
The second assertion follows by taking translation quotients with
$n=1$. The Fourier supremum changes by at most the $L^2$ error,
so $A_j\to\max_b|\widehat\xi(b)|>0$.
If no solution exists, the first implication already gives $A_j\to0$.

\emph{Identifying the constant.}
Taking the product of $F_j$ with $\overline{F_{j-1}}$ in
\eqref{eq:spec-align}, and using $\|C_j\|_2=o(1)$, gives
\[
 u_j(q_jx)=c_j\bar c_{j-1}e((b_j-b_{j-1})x)+o_{L^2}(1).
\]
The left side has Fourier support in $q_j\Z$. Thus $M_j\to1$
and $b_j-b_{j-1}=\ell_j q_j$ eventually, since the maximizing
index is then unique by Parseval.
Integration by parts gives
$|\ell_j|M_j\le(2\pi)^{-1}\|u_j'\|_1\ll_\tau E_j Q_j/q_j$.
Since $|q_j\alpha-p_j|<1/Q_j$, the series for $D_\tau$ converges
absolutely. Write $L_j=\sum_{h\le j}\ell_hq_h$. Then $b_j-L_j$
is eventually constant, and $e(L_j\alpha)\to e(D_\tau)$. Thus
\eqref{eq:spec-align} gives $\lambda=e(\tau v+D_\tau+m\alpha)$
for some integer $m$. Multiplying $\xi$ by characters realizes all
such constants. Any change among the finitely many possible ties changes
$D_\tau$ by an element of $\Z+\Z\alpha$.

The bound for $|\ell_h|$ gives
$L_j=o(Q_j)$ and $\sum_{h>j}|\ell_h(q_h\alpha-p_h)|=o(1/Q_j)$
by geometric growth and $E_h\to0$. If $dD_\tau=m\alpha+b$ with
$d,m,b\in\Z$, $d>0$, then $|dL_j-m|<Q_j$ eventually and
$\|(dL_j-m)\alpha\|_\T=o(1/Q_j)$. Best approximation forces
$dL_j=m$ for all large $j$, giving $\ell_j=0$ eventually.
Conversely eventual vanishing gives $D_\tau\in\Z+\Z\alpha$.

\emph{Successive integration.}
We now assume \eqref{eq:spec-hyp}.
For smooth unimodular $G_r$ with
$\|G_r'\|_2\ll_\tau E_rQ_r/q_r$ and $m_r=\int_\T G_r$ we claim
\begin{equation}\label{eq:spec-products}
 \abs{\int_\T\prod_{r=i}^j G_r(q_rx)\dd x-\prod_{r=i}^j m_r}
 \ll_\tau\left(\sum_{r=i}^j E_r^2\right)^{1/2}.
\end{equation}
Replace the factors by their means in descending order.
A periodic primitive of $G_r(q_rx)-m_r$ has supremum norm at most
$\|G_r-m_r\|_1/q_r\le(1-|m_r|^2)^{1/2}/q_r$, by integration over
one period. The derivative of the product of the remaining lower
factors has $L^1$ norm $\ll_\tau\sum_{h=i}^{r-1}E_hQ_h$.
Thus integration by parts at step $r$ costs
\[
 \ll_\tau J_r(1-|m_r|^2)^{1/2}\prod_{s=r+1}^j|m_s|,
 \qquad J_r=q_r^{-1}\sum_{h=i}^{r-1}E_h Q_h.
\]
Since $Q_h/q_r\le2^{-\lfloor(r-h-1)/2\rfloor}$ for $h<r$,
the triangle inequality in $\ell^2$ over the differences $r-h$ gives
$\sum_{r=i}^j J_r^2\ll\sum_{h=i}^j E_h^2$. Now use Cauchy--Schwarz and
\[
 \sum_{r=i}^j(1-|m_r|^2)\prod_{s=r+1}^j|m_s|^2
 =1-\prod_{r=i}^j|m_r|^2\le1 .
\]

\emph{The individual blocks.}
Either existence of a solution or convergence of $\sum_j(1-M_j)$
implies $M_j\to1$. In either case the integration by parts estimate
for $|\ell_j|M_j$ ensures that $G_j(t)=u_j(t)e(-\ell_jt)$ satisfies
the derivative bound in \eqref{eq:spec-products} eventually.
Put $Z_j(x)=F_j(x)e(-L_jx)$, with $L_j$ as above.
Since $\sum C_j$ converges in $L^2$,
$Z_j\overline{Z_{i-1}}=\prod_{r=i}^j G_r(q_r\,\cdot)+o_{L^2}(1)$.
Hence \eqref{eq:spec-products} gives
\[
 \abs{\int_\T Z_j\overline{Z_{i-1}}}
 =\prod_{r=i}^j M_r+o(1)
\]
uniformly in $j\ge i$ as $i\to\infty$.
If a solution exists, $b_j-L_j$ is eventually constant, so the
left side tends uniformly to one by \eqref{eq:spec-align}. This
gives $\sum_j(1-M_j)<\infty$ by taking logarithms of tail products.
Conversely if this sum converges, fix $i$ large enough that the
left side exceeds $1/2$ for all $j\ge i$. Choose a trigonometric
polynomial $P$ with $\|Z_{i-1}-P\|_2<1/4$. Then
$1/4<|\int Z_j\bar P|\le A_j\sum_b|\widehat P(b)|$, since
$\max_b|\widehat Z_j(b)|=A_j$.
This proves the equivalence. Finally \eqref{eq:spec-centred}
follows from the drift assertion, since the series there forces
the maximizing indices to vanish eventually.
\end{proof}

\subsection{Spectral type and shifts of the mean}

\begin{corollary}\label{cor:spec-spectrum}
Fix real $h\in L^2(\T)$ of mean zero satisfying \eqref{eq:spec-raj}
or \eqref{eq:spec-hyp}. For $g=h+v$ put
\[
 \Gamma=\{0\}\cup\{k\in\Z\setminus\{0\}:\lim_j A_j(k)>0\}.
\]
This is a subgroup of $\Z$ independent of $v$. The Haar Koopman
operator of $T_g$ is rigid. On the vertical Fourier subspace
$e(ky)L^2(\T)$ its spectral type is pure point for $k\in\Gamma$
and singular continuous otherwise. On the orthogonal complement
of the base the spectrum is mixed precisely when
$\Gamma=d\Z$ with $d\ge2$.

Suppose further that $h$ is continuous. If $\Gamma=\{0\}$, then
$T_g$ is uniquely ergodic for every $v$. If $\Gamma=d\Z$, $d\ge1$,
the means for which unique ergodicity fails form the countable dense set
\begin{equation}\label{eq:bad-means}
 -D_d/d+\mathbb Q+\mathbb Q\alpha .
\end{equation}
For a mean in this set write $dv+D_d=a+b\alpha$ with
$a,b\in\mathbb Q$ and let $B$ be the least positive integer
with $Bb\in\Z$. Then
\begin{equation}\label{eq:explicit-modulus}
 \mathcal K=dB\Z,\qquad t(T_g)=\operatorname{den}(Ba),
\end{equation}
where $\operatorname{den}$ denotes the positive denominator in
lowest terms. For each $v$ for which $h+v$ satisfies the hypotheses
of either comparison theorem, \eqref{eq:finalprime} fails for some
continuous observable exactly when $v$ belongs to the set
\eqref{eq:bad-means}.
\end{corollary}

For absolutely continuous lifts, Gabriel, Lema\'nczyk and Liardet
\cite[Theorem 1.1, p.~31]{GLL} proved uniform convergence of the
centred return sums to zero at convergent denominators. They
established rigidity and singularity of the maximal spectral type
in \cite[Proposition 1.6, p.~36 and Corollary 1.1, p.~18]{GLL}.
Here an $L^2$ estimate suffices under either Fourier hypothesis.

\begin{proof}
Theorem~\ref{thm:spectral} identifies $\Gamma$ with the set of integers
$k$ for which \eqref{eq:spec-equation} holds at $\tau=k$ for some
constant, including the trivial case $k=0$. Multiplication and
conjugation of solutions give the subgroup property. Changing $v$
only multiplies the constant by a phase. On the $k$th subspace the
operator is $f(x)\mapsto e(kg(x))f(x+\alpha)$. For $k\in\Gamma$,
multiplication by a solution $\xi$ conjugates it to
$\lambda$ times the base rotation.
Conversely any eigenfunction has constant modulus by base ergodicity,
and its conjugate after normalization gives a solution. For
$\Gamma=d\Z$, taking powers of a solution at $d$ gives the eigenvalues
on the subspace of index $nd$,
\[
 e\big(n(dv+D_d)+m\alpha\big),\qquad m\in\Z .
\]

For rigidity we use \eqref{eq:full-tail} to obtain
\[
 \|S_{Q_j}g-Q_jv\|_2\le
 \|Q_j\alpha\|_\T\|V_j'\|_2+\|S_{Q_j}R_j\|_2=o(1).
\]
Along a subsequence with $Q_jv$ converging modulo one, the
$Q_j$th Koopman powers therefore converge strongly to a vertical
translation, first on characters and then by density.
By unitarity the powers at successive differences of these
denominators converge strongly to the identity. The differences
tend to infinity, so any nonzero absolutely continuous spectral
component would contradict the Riemann--Lebesgue lemma.

For continuous $h$ use Lemma~\ref{lem:rational}.
If $\Gamma=\{0\}$ it gives $\mathcal K=\{0\}$. For
$\Gamma=d\Z$ with $d>0$ the eigenvalue at $nd$ can be a root of
unity for some $n\ne0$ exactly when $dv+D_d\in\mathbb Q+\mathbb Q\alpha$.
This gives \eqref{eq:bad-means}. In the stated representation the
condition is $nb\in\Z$, and the root of unity then equals $e(na)$.
This proves \eqref{eq:explicit-modulus}, which is unchanged by
adding an element of $\Z+\Z\alpha$ to $D_d$. The prime assertion
follows from Corollary~\ref{cor:regularity}.
\end{proof}

\paragraph{Graph measures for centred lifts.}
For continuous $g$ of mean zero under either Fourier hypothesis,
unique ergodicity is equivalent to weak convergence of the images of
Lebesgue measure under $x\mapsto(x,V_j(x)\bmod1)$ to Haar measure
on $\T^2$. Indeed this convergence means that $e(kV_j)$ tends weakly
to zero in $L^2$ for every nonzero integer $k$, by the character
criterion. A nonzero weak limit along a subsequence gives a solution
with $\lambda=1$ by the weak limit argument above without modulation.
Conversely $\lambda=1$ forces $\ell_j=0$ eventually by the drift
assertion, so $b_j$ in \eqref{eq:spec-align} is eventually fixed and
a fixed
translate of any nonzero coefficient of $\xi$ has positive limiting
modulus, which rules out weak convergence to zero.

For continuous $g$ satisfying \eqref{eq:spec-hyp} with
$v\in\mathbb Q+\mathbb Q\alpha$, unique ergodicity is equivalent to
\[
 \sum_j\left(1-\abs{\int_\T e(kP_j(t))\dd t}\right)=\infty
 \qquad\text{for every } k\in\Z\setminus\{0\}.
\]
Indeed \eqref{eq:bad-means} reduces the question to $v=0$, where
\eqref{eq:spec-centred} applies.

\subsection{A criterion in terms of the block norms}

\begin{proposition}\label{prop:end-test}
Suppose $g$ is continuous, satisfies \eqref{eq:spec-hyp} and
$\|P_j'\|_2\ll1+\|P_j\|_2$. Then $T_g$ is uniquely ergodic if and only if
\[
 \sum_j\|P_j\|_2^2=\infty
 \quad\text{or}\quad 1,\alpha,v\ \text{are linearly independent over }\mathbb Q.
\]
When the series diverges, \eqref{eq:spec-equation} has no solution
for any $\tau\ne0$ and any $\lambda$. Under the hypotheses of
either comparison theorem the criterion also characterizes \eqref{eq:finalprime} for all continuous observables.
The derivative condition holds if $|a_m|\ll |m|^{-2}$ and
$\sup_j B_j<\infty$. It also holds if, for all sufficiently large $j$,
\begin{equation}\label{eq:harmonic}
 \sum_{lq_j\in\mathcal R_j}|a_{lq_j}|^2\ll |a_{q_j}|^2 .
\end{equation}
In this case the series can be replaced by
$\sum_j Q_j^2|a_{q_j}|^2$.
\end{proposition}
\begin{proof}
Write $b_j=\|P_j\|_2$. For fixed $\tau\ne0$ we show
$1-M_j\asymp_\tau\min(1,b_j^2)$, allowing dependence on the derivative
bound. If $b_j\to0$ along a subsequence, then
$\|P_j\|_\infty^2\le2b_j\|P_j'\|_2\to0$ since $P_j$ has a zero.
The zero mode maximizes eventually, and Taylor expansion using
$\int P_j=0$ gives $1-M_j=(2\pi^2\tau^2+o(1))b_j^2$.

For $b_j\ge\epsilon>0$ choose $\theta$ so that
$A(t)=\tau P_j(t)-\ell_jt-\theta$ satisfies $\int_0^1e(A)=M_j$.
Its range on $[0,1]$ has width $w\ge|\ell_j|$ by the endpoints,
and $2w\ge|\tau|b_j$ by the oscillation of $\tau P_j$.
Thus $\|A'\|_2\ll_{\tau,\epsilon}w$. Integrating between points of
minimum and maximum gives
\[
 \sqrt{2(1-M_j)}\|A'\|_2\ge\int_0^1|1-e(A)||A'|
 \ge\int_{\min A}^{\max A}|1-e(s)|\dd s\gg_{\tau,\epsilon} w,
\]
by periodicity and $w\ge|\tau|\epsilon/2$. This proves the estimate.

If $\sum_j b_j^2=\infty$, Theorem~\ref{thm:spectral} excludes all
nonzero $\tau$. Otherwise $\ell_j=0$ eventually at every fixed
$\tau$, so the only obstruction is $kv\in\Z+\Z\alpha$ for some
nonzero integer $k$. Finally, for $|a_m|\ll |m|^{-2}$,
we have $E_j\ll q_j^{-1}$ and hence $\|P_j'\|_2\ll B_j$.
On each nonempty block
$|\widehat P_j(1)|\asymp Q_j|a_{q_j}|$ and
$\|lq_j\alpha\|_\T\asymp l/Q_j$ for $lq_j\in\mathcal R_j$.
Hence \eqref{eq:harmonic} gives
\[
 \|P_j'\|_2^2\ll Q_j^2\sum_{lq_j\in\mathcal R_j}|a_{lq_j}|^2
 \ll Q_j^2|a_{q_j}|^2\ll b_j^2 .
\]
On empty blocks $q_j\notin\mathcal R_j$, so
$Q_j^2|a_{q_j}|^2\le E_j^2$ by \eqref{eq:spec-hyp}.
\end{proof}

\section{Subsequential limits for circle extensions}\label{sec:cluster}
For a circle fibre we can compute the limiting measures in
the divergent case from the individual polynomials $P_j$ of
Section~\ref{sec:spectral}. In this section assume the hypotheses
of Theorem~\ref{thm:allpoints} and suppose its equivalent
conditions fail. Put $m=\mathfrak m(T)$ and write
$\mathcal K_m=h\Z$ with $h>0$. In the notation of Corollary~\ref{cor:spec-spectrum},
$\mathcal K=dB\Z$ and $\zeta_{dB}$ has order $t(T)$, so that
$h=dB\,t(T)/m$.
Fix a solution $\xi=\xi_h$ in \eqref{eq:rat-section}.
For $|z|=1$ denote by $\nu_z$ the measure projecting to Lebesgue
measure whose conditional distribution over $x$ gives equal
weights to the $h$ roots of $e(hy)=z\xi(x)$. For a probability
$\sigma$ on the unit circle set $\nu_\sigma=\int\nu_z\dd\sigma(z)$,
using $\nu_{\delta_z}=\nu_z$.

Take $\tau=h$ in Theorem~\ref{thm:spectral} and put
\[
 W_j(t)=e(hP_j(t)-\ell_jt).
\]
Let $\mathcal B$ be the set of weak limits along subsequences
$j\to\infty$ of the distributions of
\begin{equation}\label{eq:arc-law}
 z\,W_j(t+sU),\qquad |z|=1,\quad t\in\T,\quad 0\le s\le1,
 \qquad U\ \text{uniform on }[0,1].
\end{equation}
The parameters $z,t,s$ may vary with $j$.

\begin{theorem}\label{thm:cluster}
For a dense $G_\delta$ of $x$ and every $y$, the set of weak limits
of the prime orbit measures at $(x,y)$ is exactly
\begin{equation}\label{eq:all-laws}
             \{\mathcal A_m\nu_\sigma:\sigma\in\mathcal B\}.
\end{equation}
In particular the inner radius factor in \eqref{eq:annulus} is
\begin{equation}\label{eq:radius}
 a(lh)=\liminf_{j\to\infty}\inf_I
          \abs{\frac1{|I|}\int_I W_j(t)^l\dd t}
 \qquad(l\in\Z\setminus\{0\}),
\end{equation}
where $I$ ranges over arcs in $\T$ of positive length.
\end{theorem}
\begin{proof}
Put $S=T^m$. The proof of minimality in
Theorem~\ref{thm:torusconvergence} uses only the failure of
\eqref{eq:every-cob}. For $k=1$ this follows from
Theorem~\ref{thm:allpoints}. Hence $T$ and $S$ are minimal.
Every $S$-invariant probability has the form $\nu_\sigma$.
Indeed, by Lemma~\ref{lem:rational} the conditional coefficients
vanish off $h\Z$, and at $lh$ they are $c_l\xi(x)^l$ with
$c_l$ constant by ergodicity of $R_\alpha^m$.
The $c_l$ are the moments of the law $\sigma$ of
$e(hy)\overline{\xi(x)}$ under this probability. This identifies
all coefficients with those of $\nu_\sigma$.
Conversely each $\nu_z$ is $S$-invariant by \eqref{eq:rat-section}
and $\zeta_h^m=1$. The map $\sigma\mapsto\nu_\sigma$ is continuous
as one sees first on characters.

\paragraph{Approximation on one denominator interval.}
Let $q_j\le N<Q_j$, put $\epsilon_j=q_j\alpha-p_j$ and
$(x_n,y_n)=S^n(x,y)$. Write
\[
 H_j(x)=\bar c_j e(hV_j(x)-b_j x)
\]
with the choices in \eqref{eq:spec-align} for the solution
$(\lambda,\xi)=(\zeta_h,\xi_h)$. We have $H_j\to\xi$ in $L^2$,
$\|H'_j\|_1=o(Q_j)$ and eventually
$b_j-b_{j-1}=\ell_j q_j$. For the derivative use $b_j=o(Q_j)$
and $\|V'_j\|_2=o(Q_j)$ from the proof of
Theorem~\ref{thm:spectral}.

The bound $|a_d|\ll |d|^{-1-\beta}$ with $\beta>0$ gives
\begin{equation}\label{eq:cluster-sup}
 \sup_{0\le n\le mQ_j}\|S_n(g-v-\Delta V_j)\|_\infty
     \ll_m Q_j^{-\beta}\log(2Q_j),\qquad
 \|C_j\|_\infty=o(1),
\end{equation}
where $C_j$ is the discarded part of the $j$th block.
The first estimate follows as in Lemma~\ref{lem:transfer} by
spacing in blocks of $Q_j$ indices. For $C_j$ use spacing at
$Q_j$ on $Q_j/2\le|d|<Q_j$. On $q_j\le|d|<Q_j/2$, $q_j\nmid d$,
use $\|d\alpha\|_\T\ge\|dp_j/q_j\|_\T/2$ in blocks of $q_j$
indices as in Lemma~\ref{lem:model}. The two bounds are
$O(Q_j^{-\beta}\log(2Q_j))$ and $O(q_j^{-\beta}\log(2q_j))$.
Also
\begin{equation}\label{eq:arc-step}
 \|W'_j\|_\infty\ll Q_j q_j^{-1-\beta}.
\end{equation}
Indeed $|\widehat P_j(l)|\ll Q_j q_j^{-1-\beta}|l|^{-2-\beta}$
for $l\ne0$, and $|\ell_j|M_j\le |h|\|P_j'\|_1$ with $M_j\to1$.

By \eqref{eq:cluster-sup},
\[
 e(hS_{mn}g(x))=
   e(mn(hv+b_j\alpha)) H_j(x_n)\overline{H_j(x)}+o(1)
\]
uniformly for $0\le n<N$. The scalar factor is $1+o(1)$
uniformly in $n$. Indeed the left side equals
$\xi(x_n)\overline{\xi(x)}$ almost everywhere. Replacing $H_j$
by $\xi$ costs $o(1)$ in $L^2$, uniformly by translation
invariance. Splitting off the last block of $V_j$ and using
\eqref{eq:cluster-sup}, we obtain, uniformly in $x,y,n$,
\begin{equation}\label{eq:cluster-motion}
 e(hy_n)=z\,H_{j-1}(x_n)W_j(t+mn\epsilon_j)+o(1),
 \qquad t=q_jx,\quad z=e(hy)\overline{H_{j-1}(x)W_j(t)}.
\end{equation}

\paragraph{Averaging the preceding blocks.}
For fixed $b,l\in\Z$ we claim
\begin{equation}\label{eq:cluster-moment}
 \frac1N\sum_{0\le n<N} e(bx_n+lhy_n)
 =\widehat{\xi^l}(-b)\, z^l\int_0^1 W_j(t+mN\epsilon_j u)^l\dd u+o(1).
\end{equation}
Approximate $\xi^l$ in $L^1$ by a fixed smooth $f$. In each block
of $q_j$ indices the points $x_n$ are within $m/Q_j$ of a
translated grid of mesh $(m,q_j)/q_j$, repeated $(m,q_j)$ times.
Their discrepancy is $O_m(1/q_j)$. The total variation of
$|H_{j-1}^l-f|$ is $o(q_j)$ by the derivative bound above.
Integration by parts against the empirical distribution on a block,
and covering the interval by at most $2N/q_j$ blocks, give
\[
 \frac1N\sum_{0\le n<N}|H_{j-1}(x_n)^l-f(x_n)|
 \le 2\|\xi^l-f\|_1+o(1).
\]
By \eqref{eq:arc-step} the factor $W_j(t+mn\epsilon_j)^l$
changes by $O_{m,l}(q_j^{-1-\beta})$ per step. Freeze it on
intervals of fixed length, apply the uniform ergodic theorem
for $R_\alpha^m$ to $e(bx)f(x)$ and then let this length tend
to infinity. The same step bound gives the Riemann sum for the
integral in \eqref{eq:cluster-moment}. Letting $\|\xi^l-f\|_1$
tend to zero proves the claim.

\paragraph{Lengths of the arcs.}
As $x,y$ vary, $t$ and $z$ in \eqref{eq:cluster-motion} vary
independently. The sign of $\epsilon_j$ changes only the initial
point of the arc after reversing its parametrization.
By $(Q_j+q_j)^{-1}<|\epsilon_j|<Q_j^{-1}$, the lengths
$mN|\epsilon_j|$, $q_j\le N<Q_j$, approximate every $s\in[0,1]$
to within $O_m(q_j/Q_j)$. This error contributes $o(1)$ by
\eqref{eq:arc-step}. Lengths greater than one yield only limits
already obtained with $s=1$, since $|\int W_j|=M_j\to1$.
Indeed $W_j$ approaches a constant of modulus one depending on
$j$ in $L^2$, and the average of the squared difference over any
interval of length at least one is at most twice its period mean.

For vertical indices outside $h\Z$, the ordinary $S$-averages
tend uniformly to zero by invariance of every subsequential
limit. Thus \eqref{eq:cluster-moment}, compactness and approximation
by characters give
$\mathcal V(S)=\{\nu_\sigma:\sigma\in\mathcal B\}$.
Lemma~\ref{lem:dense-limits} and Proposition~\ref{prop:inversion}
prove \eqref{eq:all-laws}. On the character $e(bx+lhy)$
the modulus of the integral against $\mathcal A_m\nu_\sigma$
equals $c(b,lh)|\int z^l\dd\sigma(z)|$, since one may take
$\xi_{lh}=\xi^l$. Choose $b$ with $c(b,lh)>0$. Minimizing the
last factor over \eqref{eq:arc-law} in the limit gives
\eqref{eq:radius}. Degenerate arcs give modulus one and can
be approximated by arcs of positive length.
\end{proof}

\subsection{Analytic examples with prescribed annuli}\label{sec:annuli}

Furstenberg \cite[Theorem~3.1 and the example on pp.~584--585]{Furstenberg}
constructed a smooth skew product for which ordinary ergodic
averages diverge for some continuous functions and initial points. His example is minimal and real analytic, as
recalled in \cite[p.~2]{KLR}. We determine its limiting measures
below. First we prescribe the mixtures of graph measures that occur
as limits and determine both radii for the character $e(y)$.

We now fix the irrational rotation and allow $g$ to vary.
For $0\le A\le1$ let $\mathcal P_A$ consist of the probabilities
on the unit circle supported on some rotation of
$\{e(t):|t|\le A/2\}$. Put
\[
 \mathcal L(\alpha)=\limsup_{j\to\infty}\frac{\log Q_j}{q_j}.
\]

\begin{theorem}\label{thm:annuli}
If $\mathcal L(\alpha)=0$, every real analytic $g$ has a continuous
real transfer for $g-\mu_g$. If $\mathcal L(\alpha)<\infty$, every
real analytic $g$ in the divergent case of
Theorem~\ref{thm:allpoints} has $\mathcal B=\mathcal P_0$.

Suppose $\mathcal L(\alpha)>0$. Take $A=0$ if $\mathcal L(\alpha)$
is finite and any $A\in[0,1]$ if $\mathcal L(\alpha)=\infty$.
For every $0\le R<1$ there exists a centred real analytic $g$ for
which $T_g$ is minimal, $t(T_g)=m=h=1$ and
\[
 \mathcal B=\mathcal P_A,\qquad c(0,1)=R,\qquad
 a(l)=\cos\big(\pi\min\{|l|A,1/2\}\big)\quad(l\in\Z\setminus\{0\}).
\]
For each fixed $\alpha$ with $\mathcal L(\alpha)=\infty$ we can
take $g$ entire. In this case every annulus
$r\le |w|\le R$ with $0\le r\le R<1$ occurs as the set of limits
of the prime averages of $e(y)$ for a dense $G_\delta$ of $x$
and all $y$.
\end{theorem}

\begin{proof}
Write $|a_n|\ll\exp(-c|n|)$ with $c>0$. For $q_j\le|n|<Q_j$
we have $|e(n\alpha)-1|^{-1}\ll Q_j$, so if $\mathcal L(\alpha)=0$
the Fourier series of the transfer converges absolutely.
For finite $\mathcal L(\alpha)$ choose $C$ with $Q_j\ll\exp(Cq_j)$.
Since
\[
 |\widehat P_j(l)|\ll Q_j\exp(-c|l|q_j)/|l|\qquad(l\ne0),
\]
the sum over $|l|>C/c+1$ tends to zero in $C^1$.
Thus $\|P_j'\|_2\ll1+\|P_j\|_2$. In the divergent case
Proposition~\ref{prop:end-test} gives $\sum_j\|P_j\|_2^2<\infty$.
It follows that $P_j\to0$ uniformly, so $\ell_j=0$ eventually
and \eqref{eq:arc-law} gives $\mathcal B=\mathcal P_0$.

For the construction choose $\epsilon>0$ with
$2\pi\epsilon<\min(1-R,1/2)$. We use odd real trigonometric
polynomials $D_i$ of degrees at most $d_i\ge1$ with
$\sum_{i\ge1}\|D_i\|_2^2<\epsilon^2$.
For $A=0$ take $D_i(t)=\epsilon i^{-1}\sin(2\pi t)$, $d_i=1$.

For $A>0$ choose a sequence of finitely supported probabilities
$\sigma_i$ on $[-A/2,A/2]$ whose subsequential limits comprise all
probabilities there. For instance repeat a countable dense family
infinitely often, including $\delta_{A/2}$. Choose $0<\eta_i<1/4$
with $\sum_i\eta_i<\epsilon^2$. On $I_i=[\eta_i,2\eta_i]$ take a
step function with law $\sigma_i$ for normalized length measure.
Insert linear ramps of total length at most $\eta_i^2$ to make it
continuous, zero at the endpoints and still valued in $[-A/2,A/2]$.
Extend by odd reflection to $-I_i$ and by zero elsewhere on $\T$.
Take a Fej\'er mean $D_i$ within $\eta_i$ uniformly of this function.
Then $\|D_i\|_\infty\le A/2$, $\|D_i\|_2^2\le\eta_i/2$ and
$\limsup_i\|D_i\|_\infty=A/2$.

Choose increasing indices $j_i$ with $q_{j_i}\ge4$ such that
\[
 Q_{j_i}>4d_iq_{j_i},\qquad
 \frac1{Q_{j_i}}\sum_{l\ne0}|l\widehat D_i(l)|
            \exp(\gamma_i |l|q_{j_i})<2^{-i}.
\]
For infinite $\mathcal L(\alpha)$ take $\gamma_i=i$. For finite
positive $\mathcal L(\alpha)$ we have $d_i=1$ and take
$\gamma_i=\mathcal L(\alpha)/2$. When $A=0$ we can also require
$\sin(2\pi q_{j_i}x_0)>1/2$ for some fixed $x_0$. Indeed, along
a sequence realizing the limsup defining $\mathcal L(\alpha)$,
the sets of such $x_0$ each have measure $1/3$, so some point
belongs to infinitely many of them.

The series $H(x)=\sum_i D_i(q_{j_i}x)$ converges in $L^2$ by disjoint
Fourier supports and $\|H\|_2<\epsilon$. Since
$|e(lq_{j_i}\alpha)-1|\le2\pi|l|/Q_{j_i}$, the series for
$\Delta H$ converges uniformly on $|\operatorname{Im}x|\le
(\inf_i\gamma_i)/(2\pi)$ and, when $\gamma_i=i$, on every strip
of finite width about the real axis.
We show that $H$ has no continuous representative. For $A=0$ its Fej\'er means
at $x_0$ tend to infinity. For $A>0$ let $F_n$ denote the Fej\'er
operator of degree $n-1$ and put $K_n=2F_{2n}-F_n$. Its multiplier
is one on $|k|\le n$ and zero on $|k|\ge2n$. By the gaps between
the blocks,
\[
 (K_{d_iq_{j_i}}-K_{\lfloor q_{j_i}/2\rfloor})H=D_i(q_{j_i}\,\cdot).
\]
For continuous $H$ the left side would tend uniformly to zero.

Choose an odd real trigonometric polynomial $P$ with
$\int_\T e(P)<-1/2$ by taking a Fej\'er mean of
$\tfrac12\operatorname{sgn}(\sin(2\pi x))$. By oddness the continuous
function $u\mapsto\int_\T e(H+uP)$ is real. It differs from
$\int_\T e(uP)$ by at most $2\pi\epsilon$, so it takes the value $R$
between $u=0$ and $u=1$. Fix such a $u$ and set
\[
 g=\Delta(H+uP),\qquad \xi=e(H+uP).
\]
Here we take the analytic representative of $g$.
Equation~\eqref{eq:rat-section} holds for $k=1$ with $\zeta_1=1$,
so $t(T_g)=m=h=1$ and $c(0,1)=R$.
A continuous real transfer would agree with $H+uP$ up to a constant
by ergodicity of the base. Thus $T_g$ is minimal by the proof of
Theorem~\ref{thm:torusconvergence}, and Theorem~\ref{thm:cluster} applies.

Apart from finitely many indices, $P_{j_i}=D_i$ and all other
$P_j$ vanish. Since $\|P_j\|_2\to0$, we have $\ell_j=0$ eventually.
For $A=0$ the uniform convergence $D_i\to0$ gives the claim.
For $A>0$ every limiting law in \eqref{eq:arc-law} belongs to
$\mathcal P_A$, by compactness of the rotations. Conversely the laws
of $D_i$ on $I_i$ have the same weak limits as $\sigma_i$, by the
uniform error and the relative length of the ramps. Exponentiating
and rotating gives all of $\mathcal P_A$. Thus $a(l)$ is the minimum
modulus of the $l$th moment on $\mathcal P_A$. For $|l|A<1/2$ the
midpoint of the chord joining the extreme phases realizes this
minimum by projection onto the central direction. For $|l|A\ge1/2$
the phases include an antipodal pair. This proves the formula.
For the last assertion, if $R>0$ take
$A=\pi^{-1}\arccos(r/R)$ in \eqref{eq:annulus}.
If $R=0$ take $A=0$.
\end{proof}

The bound $R<1$ is necessary for minimal systems here. Every
limiting prime orbit measure has full support by
Corollary~\ref{cor:minimal}, so its integral of $e(y)$ has modulus
strictly less than one.

On the residual set of Theorem~\ref{thm:cluster}, the limits for
$A=0$ are exactly the ergodic graph measures. For $A=1$ every
invariant probability occurs. For $A=1/2$ the averages of $e(y)$ have a disk as their limit set.
Haar measure corresponds to the uniform law on the circle, which
lies outside $\mathcal P_{1/2}$. By the description of $\mathcal V(T_g)$
in the proof of Theorem~\ref{thm:cluster}, this excludes Haar measure
even from the limits of ordinary empirical measures with varying
initial points.

\paragraph{Furstenberg's example.}
Furstenberg \cite[p.~585]{Furstenberg} takes
$v_1=1$, $n_k=2^{v_k}$, $v_{k+1}=v_k+n_k+1$ and
$\alpha=\sum_{k\ge1}1/n_k$. Summing the tail gives
(with the inequality in (3) on that page corrected)
\[
 2^{-n_k-1}<\|n_k\alpha\|_\T
       =\sum_{j>k}n_k/n_j<2^{-n_k}.
\]
In particular $\alpha$ is irrational. The partial sum through $k$
has odd numerator over $n_k$ and is
a convergent by Legendre's criterion. Thus $Q_j\asymp 2^{n_k}$ when
$q_j=n_k$, while $Q_j\le n_{k+1}=2n_k2^{n_k}$ whenever
$n_k\le q_j<n_{k+1}$. Hence $\mathcal L(\alpha)=\log 2$.

In additive notation the lift is $g=\lambda(H\circ R_\alpha-H)$,
where $\lambda\in\R\setminus\{0\}$ and
$H(x)=\sum_{k\ge1}2\cos(2\pi n_k x)/k$ in $L^2$.
The bound $|\widehat g(\pm n_k)|\le 2\pi|\lambda|2^{-n_k}/k$
gives real analyticity. The Fej\'er sums of $H$ at zero tend to
infinity, so by ergodicity $g$ has no continuous real transfer.
The proof of Theorem~\ref{thm:torusconvergence} gives minimality,
and $\xi=e(\lambda H)$ gives $t(T_g)=m=h=1$ by
Lemma~\ref{lem:rational}. Theorem~\ref{thm:annuli} gives $\mathcal B=\mathcal P_0$.
By Theorem~\ref{thm:cluster} and \eqref{eq:maincompare} with $d=1$,
on a common residual set the subsequential limits of both the
ordinary and the prime orbit measures are precisely the ergodic
graph measures $\nu_z$, $|z|=1$. Since every invariant probability is
a mixture of these measures, this also gives the scalar limsup
formula of Pinheiro \cite[Corollary~5.2.3, p.~36]{Pinheiro}.

Every minimal homeomorphism is strongly transitive in the sense of
\cite[\S5.2]{Pinheiro}, since every backward orbit is dense.
In both Furstenberg's example and the example with $A=1/2$,
Haar measure lies outside $\mathcal V(T_g)$ by the proof of
Theorem~\ref{thm:cluster}. These examples
therefore contradict the assertion of maximal oscillation in
\cite[Corollary~5.2.2 and (12), pp.~34--35]{Pinheiro}.

\section{Regularity, arithmetic conditions and rates of convergence}\label{sec:examples}
We use the notation of Section~\ref{sec:spectral}, with
$B_j=Q_j/q_j^2$. The prime limit denotes the convergence in \eqref{eq:finalprime} for every continuous observable.

\paragraph{Piecewise affine cocycles with two corners.}
Let $b(x)=\{x\}^2-\{x\}+1/6$ and $h_t(x)=b(x+t)-b(x)$.
Since $b''=2-2\delta_0$, we have $\widehat b(m)=1/(2\pi^2m^2)$
for $m\ne0$. The centred piecewise affine function $h_t$ satisfies
\eqref{eq:harmonic}, since $|e(lz)-1|\le l|e(z)-1|$ gives
$|\widehat h_t(lq_j)|\le |\widehat h_t(q_j)|/l$ for $l\ge1$. Hence its prime limit holds
exactly when
\[
                 \sum_j B_j^2\|q_jt\|_\T^2=\infty .
\]
In particular $h_{1/2}(x)=\|x\|_\T-1/4$ requires precisely
$\sum_{q_j\ {\rm odd}}B_j^2=\infty$.
If $\sum B_j^2=\infty$, the limit holds for almost every $t$. For
$w_j=\min(1,B_j^2)$, orthogonality gives
$\sum_{j\le J} w_j \sin^2(\pi q_j t)/\sum_{j\le J}w_j\to1/2$
in $L^2$, whereas on the exceptional set these averages tend to zero.

\subsection{Integrability of the second derivative}\label{sec:orlicz}
For $0\le\gamma\le1/2$ put $\Phi_\gamma(t)=t\log^\gamma(\mathrm e+t)$
for $t\ge0$, and write $X_\gamma$ for the centred real cocycles in
$W^{2,1}(\T)$ with $\int_\T\Phi_\gamma(|g''|)<\infty$.
Best approximation gives
\[
 \min_{q_j\le n<Q_j}n^2\|n\alpha\|_\T
 =q_j^2\|q_j\alpha\|_\T\asymp B_j^{-1}.
\]
Thus for bounded $B_j$, Rozhdestvenskii
\cite[Theorem 5.1, $d=\beta=1$]{Roz04} obtained an additive transfer
for every $g\in X_{1/2}$. When $0<\limsup B_j<\infty$, he showed
that a generic $g\in X_0$ in the topology of convergence in measure
has no measurable additive transfer \cite[pp.~728, 753, Theorem 5.2(2)]{Roz04}.
Under the same arithmetic condition his Theorem~7.1(2)
\cite[p.~760]{Roz04} gives a dense $G_\delta$ of weakly mixing
multiplicative cocycles in $\Phi(W^{2,1}(\T))$ for his metric
$\rho_2$, where $\Phi$ denotes passage to circle-valued cocycles.
For unbounded $B_j$, Iwanik
\cite[Theorem 2, $r=2$]{Iwa95} proved generic absence of eigenfunctions
off the base for $C^2$ cocycles of degree zero.
Rozhdestvenskii \cite[Theorems 3 and 4, pp.~240--241]{Roz08}
constructed cocycles whose Birkhoff sums have Gaussian limits along
returns. His examples belong to $W^{2,1}$ when $0<\limsup B_j<\infty$
and to $C^2$ when $\sup B_j=\infty$.
Such limits exclude \eqref{eq:spec-equation} for every $\tau\ne0$,
since a solution forces $|\int e(\tau S_ng)|\to1$ as
$\|n\alpha\|_\T\to0$ (see \cite[p.~230, (3)]{Roz08}).
The following criterion distinguishes
the intermediate spaces even when $B_j\to0$.

\begin{theorem}\label{thm:orlicz}
There exists a cocycle in $X_\gamma$ with the prime limit if and only if
\begin{equation}\label{eq:orlicz-test}
 K_\gamma^2:=
 \sup_{0<|S|<\infty}|S|^{-2\gamma}\sum_{j\in S} B_j^2=\infty .
\end{equation}
Here $S$ ranges over finite nonempty sets of indices.
The endpoint tests are $\sum B_j^2=\infty$ for $X_0$ and
$\sup B_j=\infty$ for $X_{1/2}$. The latter test also characterizes
existence among centred $C^2$ cocycles and among centred $W^{2,p}$
cocycles for each $p>1$.
\end{theorem}

\begin{proof}
Suppose $K_\gamma<\infty$ and $g\in X_\gamma$. We claim that $F=g''$
satisfies
\begin{equation}\label{eq:orlicz-restriction}
 \sup_{l\in\Z,\ l\ge1}\sum_j B_j^2|\widehat F(lq_j)|^2<\infty .
\end{equation}
Take a finite sum $P(x)=\sum_j B_j z_j e(lq_j x)$ with
$\sum|z_j|^2\le1$. For $k\ge1$ up to the $k$ largest weights $B_j$ in
the support contribute at most $K_\gamma k^\gamma$ in supremum norm
by Cauchy--Schwarz. Every remaining weight is at most
$K_\gamma k^{\gamma-1/2}$, so \eqref{eq:end-lac} gives
$\|P\|_{2k}\ll K_\gamma k^\gamma$.
For $\gamma>0$, Markov's inequality with $k$ a small constant times
$t^{1/\gamma}$, rounded down for large $t$, gives
$m_1\{|P|>K_\gamma t\}\ll\exp(-c_\gamma t^{1/\gamma})$.
Thus $\int |FP|\ll_{F,\gamma} K_\gamma$ by
\[
 uv\ll_{\gamma,c}\Phi_\gamma(u)+\exp(c v^{1/\gamma})
       \quad(u,v\ge0,\ 0<c<c_\gamma).
\]
Indeed split at $v=C\log^\gamma(\mathrm e+u)$ with $C$ large.
For $\gamma=0$ use $\|P\|_\infty\le K_0$ directly.
Duality proves \eqref{eq:orlicz-restriction}.

Since $|a_m|\ll |m|^{-2}$, the discarded frequencies have an
$L^2$ transfer by \eqref{eq:spec-hyp}. On the retained frequencies
$\|lq_j\alpha\|_\T\asymp l/Q_j$, so the squared transfer norm there
is bounded by a constant times
\[
 \sum_{l\ge1}l^{-6}\sum_j B_j^2|\widehat F(lq_j)|^2<\infty .
\]
Hence $g$ is an additive coboundary, precluding unique ergodicity.
When $K_0<\infty$ this obstruction holds for every centred $g$ with
$|a_m|\ll |m|^{-2}$, since spacing bounds the full squared transfer
norm on $q_j\le |m|<Q_j$ by $O(B_j^2)$.

For $K_\gamma=\infty$ we adapt Rozhdestvenskii's construction
with a Bernoulli kernel and Riesz products \cite[Theorem 3, p.~240]{Roz08}.
Empty blocks contribute a finite sum since $B_j^2\le4/q_j^2$ there.
Among the other indices one residue class modulo four still gives
infinite supremum in \eqref{eq:orlicz-test}, even after any finite
deletion. Choose disjoint finite sets $S_i$ in that class with
$\sum_{j\in S_i}B_j^2\ge4^i|S_i|^{2\gamma}$ and set
\[
 R_i(x)=\prod_{j\in S_i}(1+\cos(2\pi q_jx)),\qquad
 H=\sum_{i\ge1}2^{-i}|S_i|^{-\gamma}R_i,\qquad g=b*H .
\]
The selected denominators have ratios at least four. Every nonempty
signed sum of distinct such denominators with largest term $q_m$
has modulus between $2q_m/3$ and $4q_m/3$. Thus $\int R_i=1$,
and its Fourier coefficients are nonnegative with
$\widehat R_i(q_j)\ge1/2$ for $j\in S_i$. Since $0\le R_i\le2^{|S_i|}$,
we have $\int\Phi_\gamma(|S_i|^{-\gamma}R_i)\ll1$. Convexity gives
$\int\Phi_\gamma(H)<\infty$, hence $g\in X_\gamma$ by
$g''=2\int H-2H$.

In $\mathcal R_j$ only the first harmonic can occur. Indeed the
signed sum above has modulus greater than $Q_j/2$ if $m>j$ and
less than $2q_j$ otherwise. For $j\in S_i$ we have
$Q_j^2|a_{q_j}|^2\gg 4^{-i}|S_i|^{-2\gamma}B_j^2$.
Each group contributes a positive absolute lower bound, so
Proposition~\ref{prop:end-test} gives the prime limit.
Finally, if $\sup B_j=\infty$ take singleton groups at $\gamma=1/2$.
Then $H$ is continuous by uniform convergence and $g\in C^2$.
The remaining assertions follow from $C^2\subset W^{2,p}$ and
$L^p\subset L^{\Phi_{1/2}}$ for $p>1$.
\end{proof}

For instance, take $q_0=1$, $q_1=3$ and for $j\ge1$ choose the
next partial quotient nearest to $q_j j^{\delta-1/2}$ among positive
even integers, with $0\le\delta<1/2$. Then all $q_j$ are odd and
$B_j\sim j^{\delta-1/2}$. The tent function has the prime limit
for all these rotations. For $\delta=0$ only $X_0$ admits an
example. For $0<\delta<1/2$ the
admissible exponents are exactly $\gamma<\delta$, since the largest
sum over $n$ indices is comparable to $\sum_{j\le n}j^{2\delta-1}$.

\subsection{Mean shifts and mixed spectrum}\label{sec:sawtooth}
Suppose $\sup_j B_j=\infty$. We construct a centred $g_0\in C^2$
and $D>0$ such that $g_0$ and $g_0+D$ have the prime limit, while
$g_0-D$ fails it. Moreover $g_0/d$ has the prime limit and mixed
spectrum off the base for every integer $d\ge2$.

Let $S(t)=\{t\}-1/2$ and let $S_N$ be its Fej\'er mean of degree
$N-1$. By Parseval, $\|S_N-S\|_2^2\ll1/N$ since
$|\widehat S(l)|\ll1/|l|$. Take $N_i=2^{i+i_0}$ for $i\ge1$ with
$i_0$ large. Choose increasing indices $j_i$ with
$Q_{j_i}\ge2^i N_i^3q_{j_i}^2$. Put
\[
 \epsilon_i=\operatorname{sgn}(q_{j_i}\alpha-p_{j_i}),\qquad
 g_0=\sum_{i\ge1}\epsilon_i\Delta(S_{N_i}(q_{j_i}\,\cdot)).
\]
Each summand has $C^2$ norm $O(N_i^3q_{j_i}^2/Q_{j_i})$ by
$|e(lq_{j_i}\alpha)-1|\ll |l|/Q_{j_i}$. Its frequencies lie in
$\pm\mathcal R_{j_i}$, so $P_{j_i}=\epsilon_i S_{N_i}$ and all
other blocks vanish. Since $e(S(t))=-e(t)$, at $\tau=1$ we have
$1-|\widehat u_{j_i}(\epsilon_i)|\ll1/N_i$ by the squared $L^2$
error. Thus $\sum(1-M_j)<\infty$ and $\ell_{j_i}=\epsilon_i$ for
$i_0$ large. Theorem~\ref{thm:spectral} gives
\[
 D=D_1=\sum_i|q_{j_i}\alpha-p_{j_i}|
             \notin\mathbb Q+\mathbb Q\alpha .
\]
The equation \eqref{eq:spec-equation} for $g_0$ is soluble with
$\lambda=e(D)$ at $\tau=1$, hence with $e(kD)$ at every nonzero
integer $k$. For $\tau\notin\Z$ we have
\[
 \abs{\widehat{e(\tau S)}(l)}
       =\frac{|\sin(\pi\tau)|}{\pi|\tau-l|}<1\qquad(l\in\Z).
\] By the $L^2$ approximation, $M_{j_i}$ stays bounded
away from one, ruling out any solution at such $\tau$.
Consequently for $g_0/d+v$ with $d\ge1$ integral we have
$\Gamma=d\Z$, and Corollary~\ref{cor:spec-spectrum} gives the prime
limit precisely when $dv+D\notin\mathbb Q+\mathbb Q\alpha$.
This proves the assertions, including failure for a mean rationally
independent of $1,\alpha$.

\subsection{Arbitrarily slow convergence on finite intervals}\label{sec:slow}
For $a>0$ let $\mathcal A_a$ be the real centred space with norm
$\sum_m|\widehat g(m)|\exp(a|m|)$. It admits a uniquely ergodic
example exactly when $\sup_j Q_j\exp(-a q_j)=\infty$.
Indeed a finite supremum gives
$|e(m\alpha)-1|^{-1}\ll Q_j\ll\exp(a|m|)$ on $q_j\le|m|<Q_j$,
so every such cocycle has a continuous transfer. For the converse
we use Iwanik's cosine construction \cite[Theorem 2, p.~76]{Iwa96}
with summable weights. His genericity theorem uses the larger space
defined by $\widehat g(m)=o(\exp(-a|m|))$ with a weighted supremum
norm. Choose increasing $j_i$ with $Q_{j_i}\exp(-a q_{j_i})\ge2^i$ and apply
Proposition~\ref{prop:end-test} to
$\sum_{i\ge1}2^{-i}\exp(-a q_{j_i})\cos(2\pi q_{j_i}x)$.

Among the retained frequencies only $q_j$ can occur in
each block, since the next denominator is $Q_j$.

The expectation expressed after Theorem~0.1 in \cite[p.~2]{KLR} motivates
the following simultaneous lower bounds. Equip $X_\gamma$ with the
Luxemburg norm of $g''$ in $L^{\Phi_\gamma}$.

\begin{proposition}\label{prop:slow-windows}
Choose one of the spaces $X_\gamma$, $\mathcal A_a$,
centred $C^2$ and centred $W^{2,p}$ with $1<p<\infty$,
and a rotation admitting a uniquely ergodic extension in this space.
Let $\rho\colon\mathbb N\to(0,\infty)$ tend to zero and let
$\Psi\colon\mathbb N\to\mathbb N$ satisfy $\Psi(M)\ge M$. Then there is a dense $G_\delta$ of
cocycles $g$ for which $T_g$ is uniquely ergodic and the following holds.
There are integers $N_j\uparrow\infty$ such that for every integer
$N_j\le M\le\Psi(N_j)$, at every starting point, the moduli of
the averages of $e(bx+cy)$, $b,c\in\Z$, $|b|\le j$, $1\le|c|\le j$, exceed
$j\rho(M)$. This holds simultaneously for both prime averages in
Corollary~\ref{cor:progressions} on every reduced class of modulus
at most $j$, and for \eqref{eq:sift} with $1\le l\le j$, all
permitted $d$ at length $M$ and every shift.
\end{proposition}
\begin{proof}
These are Banach spaces embedded continuously in $C(\T)$,
with dense centred trigonometric polynomials. For $X_\gamma$,
the second derivative identifies the space with the mean-zero
subspace of $L^{\Phi_\gamma}$, with inverse $F\mapsto-b*F/2$.
Truncations converge in norm since $\Phi_\gamma(2t)\ll\Phi_\gamma(t)$,
and bounded functions admit polynomial approximation in $L^2$,
hence in $L^{\Phi_\gamma}$. Unique ergodicity is a $G_\delta$
condition by upper semicontinuity of the diameter of the invariant
probabilities in a weak convergence metric. It is dense since
each centred polynomial is $\Delta H$ for some polynomial $H$,
and adding it to one example gives a conjugate system.

For fixed $j$ require one such interval beyond an arbitrary cutoff.
This is open by compactness of the starting torus and finiteness
of the tests on a fixed interval, since shifts matter only modulo $d$.
For density, start at $\Delta H$ and perturb $H$ slightly to make
all the finitely many integrals $\int_\T e(bx+cH(x))\dd x$ nonzero.
They are real analytic in a finite set of coefficients, including
the relevant cosine modes. At zero each has value one for $b=0$ or
derivative $\pi i c$ along $\cos(2\pi bx)$ otherwise. By telescoping,
the absolute averages at this coboundary converge uniformly to the
moduli of the integrals, divided by $\ph(\ell)$ for prime classes
modulo $\ell$. Indeed apply Corollary~\ref{cor:progressions} and
Lemma~\ref{lem:sift} to tests of the first coordinate of translation
by $(\alpha,\eta)$ with $1,\alpha,\eta$ rationally independent.
Thus every sufficiently late interval satisfies the inequalities
at this $j$. Apply the Baire theorem and choose the cutoffs recursively.
\end{proof}

\section{Fourier decay, unique ergodicity and mixed spectrum}\label{sec:envelope}
\subsection{Two conditions on the convergent denominators}

Let $w\colon\mathbb N\to(0,\infty)$ be nonincreasing and suppose
\begin{equation}\label{eq:envelope-weight}
 w(lm)\ll l^{-\nu}w(m)\qquad(l,m\ge1)
\end{equation}
for some $\nu>1$. Write $Y_w$ for the real continuous lifts with
$|a_m|\ll w(|m|)$ for $m\ne0$. The first test uses the values of $w$
at the denominators. The second uses its values at every fixed
multiple of the denominators.

\begin{theorem}\label{thm:envelope}\leavevmode
\begin{enumerate}
\item A centred $g\in Y_w$ with $T_g$ uniquely ergodic exists if and only if
\begin{equation}\label{eq:envelope-square}
                    \sum_j Q_j^2 w(q_j)^2=\infty .
\end{equation}
Under this condition put
\[
             g_w(x)=\sum_j w(q_j)\cos(2\pi q_jx).
\]
For each integer $r\ge1$, real $t\ne0$ and $h\in Y_w$ satisfying
\begin{equation}\label{eq:envelope-change}
       \limsup_j\frac{|\widehat h(q_j)|}{w(q_j)}<\frac{r|t|}{2},
\end{equation}
the lift $tS_rg_w+h$ over $R_{r\alpha}$ admits no solution of
\eqref{eq:spec-equation} for any real $\tau\ne0$ and any $\lambda$.
In particular this holds whenever $\widehat h(m)=o(w(|m|))$.

\item A lift in $Y_w$ with mixed spectrum off the base exists if and only if
\begin{equation}\label{eq:envelope-mixed}
       \sup_j Q_j w(Kq_j)=\infty\qquad\text{for every integer }K\ge1 .
\end{equation}
If this fails, every $g\in Y_w$ either has $g-\mu_g=\Delta V$
with $V\in L^2$, or admits no solution of \eqref{eq:spec-equation}
at any nonzero real frequency. In the first case every vertical
Fourier subspace has pure point spectrum. In the second, every
shift of the mean gives a uniquely ergodic extension with singular
continuous spectrum off the base.

Under \eqref{eq:envelope-mixed} one can choose a centred $g_0$ with
\begin{equation}\label{eq:envelope-witness}
 \sum_{m\ne0}\frac{|\widehat g_0(m)|}{w(|m|)}<\infty,\qquad
 D=D_1\notin\mathbb Q+\mathbb Q\alpha .
\end{equation}
Its nonzero real frequencies admitting a solution are exactly the
nonzero integers $k$, with constants $e(kD+m\alpha)$, $m\in\Z$.
Hence for every integer $d\ge1$ the centred lift $g_0/d$ gives a
uniquely ergodic extension with $\Gamma=d\Z$.
Part~\textup{(2)} remains valid for $\nu=1$ if $Y_w$ is restricted
to $C^1$ lifts.
\end{enumerate}
\end{theorem}

\begin{proof}
We have \eqref{eq:spec-hyp} since $w(m)\ll m^{-\nu}$, or by the
first derivative criterion of Section~\ref{sec:spectral} in the
$C^1$ case. By spacing,
\[
 \sum_{q_j\le m<Q_j}\frac{|a_m|^2}{\|m\alpha\|_\T^2}
         \ll Q_j^2 w(q_j)^2 .
\]
Thus convergence in \eqref{eq:envelope-square} gives an additive
$L^2$ transfer after centring, precluding unique ergodicity for
centred lifts.

Suppose \eqref{eq:envelope-square} holds. For any $f\in Y_w$
with $|\widehat f(q_j)|\gg w(q_j)$ eventually,
\[
 \sum_{l\ge1}|\widehat f(lq_j)|^2
      \ll w(q_j)^2\ll|\widehat f(q_j)|^2
\]
on every sufficiently late block. By \eqref{eq:envelope-square},
$\sum_j Q_j^2|\widehat f(q_j)|^2=\infty$. Proposition~\ref{prop:end-test}
therefore excludes \eqref{eq:spec-equation} for every real
$\tau\ne0$. This applies to $f=rtg_w+h$ by
\eqref{eq:envelope-change}. Now $S_rg_w-rg_w=\Delta\sum_{i=1}^{r-1}S_ig_w$.
Also $\xi(x+r\alpha)\overline{\xi(x)}$ is the translation quotient
over $R_\alpha$ of $\prod_{i=0}^{r-1}\xi(x+i\alpha)$.
Thus a solution over $R_{r\alpha}$ for $tS_rg_w+h$ would give one
over $R_\alpha$ for $f$. Taking $r=t=1$ and $h=0$ gives the required
example by Lemma~\ref{lem:rational}. The strict bound in
\eqref{eq:envelope-change} is sharp. Indeed $h=-tS_rg_w$ cancels
the lift and gives equality since
$\sum_{i=0}^{r-1} e(iq_j\alpha)\to r$.

For the second test suppose that $Q_jw(Kq_j)$ is bounded for some $K$.
By monotonicity and \eqref{eq:envelope-weight},
\[
 \sum_{l\ge K}l^2|\widehat P_j(l)|^2
 \ll Q_j^2\sum_{l\ge K}w(lq_j)^2
 \ll Q_j^2 w(Kq_j)^2\sum_{l\ge K}\lfloor l/K\rfloor^{-2\nu}
 \ll_K 1 .
\]
The remaining modes give $\|P_j'\|_2\ll_K1+\|P_j\|_2$.
If $\sum_j\|P_j\|_2^2<\infty$, orthogonality and
\eqref{eq:end-blocks} give an additive $L^2$ transfer. Otherwise
Proposition~\ref{prop:end-test} excludes every nonzero real frequency.
The spectral assertions follow from Corollary~\ref{cor:spec-spectrum}.

Conversely, in the construction of Section~\ref{sec:sawtooth}
choose the indices $j_i$ successively so that
\[
 Q_{j_i}w(N_iq_{j_i})\ge 2^iN_i^3,\qquad Q_{j_i}>2N_iq_{j_i}.
\]
This is possible by \eqref{eq:envelope-mixed} with $K=N_i$ and
$w(n)\ll1/n$. Each block has $O(N_i)$ coefficients of size
$O(1/Q_{j_i})$, so its contribution to the sum in
\eqref{eq:envelope-witness} is $O(2^{-i}N_i^{-2})$.
In particular $g_0\in C^1$ even at $\nu=1$. The retained polynomials
are again $\epsilon_i S_{N_i}$ at $j_i$ and zero elsewhere.
The calculation of the frequencies and $D$ is therefore unchanged.
For $g_0/d$ the subspaces of index divisible by $d$ have pure point
spectrum and the others have singular continuous spectrum.
Taking $d=2$ gives mixed spectrum.
\end{proof}

For $s\ge1$ take $w(m)=m^{-s}$. Mixed spectrum off the base occurs
among $C^s$ lifts exactly when $\sup_j Q_j/q_j^s=\infty$.
Indeed $C^s$ gives $|a_m|\ll |m|^{-s}$ by differentiation and, for
nonintegral $s$, translating the last H\"older derivative by $1/(2m)$.
Conversely the weighted summability in \eqref{eq:envelope-witness}
gives $C^s$ regularity by $|e(u)-1|\ll |u|^\theta$ for $0<\theta\le1$.
In particular, for every $X_\gamma$ the mixed spectrum criterion
is $\sup_j B_j=\infty$, since $C^2$ suffices for the construction
and all members have $|a_m|\ll |m|^{-2}$.

\subsection{Gevrey classes over a common rotation}\label{sec:gevrey}

For $0<\sigma\le1$ put
\[
 w_{\sigma,a}(m)=\exp(-a m^\sigma),\quad
 G_\sigma=\bigcup_{a>0}Y_{w_{\sigma,a}},\qquad
 L_\sigma=\limsup_j\frac{\log Q_j}{q_j^\sigma}.
\]
These weights satisfy \eqref{eq:envelope-weight} for every $\nu>1$.
The class $G_\sigma$ is the Gevrey class of order $1/\sigma$, with
$G_1$ the real analytic class. Indeed, maximizing
$u^n\exp(-au^\sigma/2)$ gives $\|g^{(n)}\|_\infty\ll A^n(n!)^{1/\sigma}$
for some $A$. Conversely, integrate by parts
$n=\lfloor c|m|^\sigma\rfloor$ times with $c>0$ sufficiently small.

\begin{corollary}\label{cor:gevrey}
Every $g\in G_\sigma$ has an additive transfer in $G_\sigma$ after
centring if and only if $L_\sigma=0$. A centred uniquely ergodic
example in $G_\sigma$ exists exactly when $L_\sigma>0$.
Mixed spectrum off the base occurs for some lift in $G_\sigma$
exactly when $L_\sigma=\infty$. In this last case the same $g_0$
in \eqref{eq:envelope-witness} can be used for every $a>0$ at
the given $\sigma$.
\end{corollary}
\begin{proof}
For the additive criterion see Bounemoura
\cite[\S1, (1.1) and Theorem~1]{Bou}.
If $L_\sigma=0$, best approximation gives
$\|m\alpha\|_\T^{-1}\ll_\ep\exp(\ep|m|^\sigma)$ for every $\ep>0$,
so Fourier division suffices. If $0<a<L_\sigma$,
\eqref{eq:envelope-square} holds for $w_{\sigma,a}$.
For fixed $a>0$, \eqref{eq:envelope-mixed} is equivalent to
$L_\sigma=\infty$, by comparison with $aK^\sigma$.
In that case use $w_{\sigma,i}$ at step $i$ of the construction.
For any fixed $a$ the resulting estimates apply to all $i\ge a$.
\end{proof}

At the boundary $a=L_\sigma\in(0,\infty)$ the series in
\eqref{eq:envelope-square} matters. For instance, rounding the
next partial quotient gives rotations with
$Q_j=j^{-1/2}\exp(aq_j^\sigma)+O(q_j)$ for $j\ge1$.
Then $Q_jw_{\sigma,a}(q_j)\sim j^{-1/2}$, and the series diverges.
Replacing $j^{-1/2}$ by $j^{-1}$ gives convergence at the same
$L_\sigma$. When $Q_jw_{\sigma,a}(q_j)$ is
unbounded, the obstruction for $g_{w_{\sigma,a}}$ also follows from
Katok's criterion as stated by Iwanik \cite[\S2, p.~76]{Iwa96}.
Indeed the lift is smooth, $\|q_j\alpha\|_\T=o(w_{\sigma,a}(q_j))$
along a subsequence,
and $\sum_{l\ge2}w_{\sigma,a}(lq_j)=o(w_{\sigma,a}(q_j))$ by
dominated convergence.

\paragraph{Simultaneous examples.}
A single rotation admits centred uniquely ergodic examples in every
$G_\sigma$, $0<\sigma<1$, and reduces every real analytic lift
analytically to its mean precisely when
\[
 \log Q_j=o(q_j),\qquad
 \limsup_j\frac{\log\log Q_j}{\log q_j}=1 .
\]
Indeed the second condition implies $L_\sigma=\infty$ for every
$\sigma<1$, while a smaller limit superior gives $L_\sigma=0$ for
some $\sigma<1$. The first condition precludes a larger limit superior.
One can take $q_1\ge3$ and
$Q_j=\exp(q_j/\log q_j)+O(q_j)$ by rounding as above.

More generally take any rotation and finitely many distinct pairs
$(\sigma_i,a_i)$ satisfying \eqref{eq:envelope-square}, with
$w_i=w_{\sigma_i,a_i}$. Fix an integer $r\ge1$ and take the lifts
\[
 f_i=t_i S_rg_{w_i}+h_i,\qquad t_i\in\R\setminus\{0\},\quad
 h_i\in C(\T,\R),\qquad \widehat h_i(m)=o(w_i(|m|)).
\]
Each $f_i$ belongs to $G_{\sigma_i}$. Since
$\widehat f_i(q_j)\sim (rt_i/2)w_i(q_j)$, its Gevrey order is
exactly $1/\sigma_i$.
Over $R_{r\alpha}$ no nonzero real linear combination of the $f_i$
admits \eqref{eq:spec-equation} at any nonzero real frequency.
Indeed the lexicographically first active pair gives the leading
weight, and the ratio of each later weight to it tends to zero.
Apply Theorem~\ref{thm:envelope}. This allows arbitrary shifts of
the means. By Lemma~\ref{lem:rational} the joint torus extension
is uniquely ergodic, so Corollary~\ref{cor:progressions} gives
equidistribution along primes in each reduced class, uniformly
in the starting point.

\paragraph{Separation from smoother extensions.}
For one such $f_i$ with $\sigma_i<1$, there is no Haar-preserving
measurable factor map onto a circle extension over any irrational
rotation with a real lift $u\in G_\rho$, $\sigma_i<\rho\le1$.
Indeed the first coordinate character of the target pulls back to
$e(nx+c)$ for some nonzero $n\in\Z$, since there are no eigenfunctions
off the base. Expand the second coordinate character pulled back to
the source as $\sum_k \xi_k(x)e(ky)$. Some $\xi_k$ with $k\ne0$
is nonzero, since otherwise the conditional image over $nx+c$
would be supported on at most $|n|$ points. For such $k$,
\[
 \xi_k(x+r\alpha)e(k f_i(x))=e(u(nx+c))\xi_k(x).
\]
Ergodicity makes $|\xi_k|$ a positive constant.
After normalization $\overline{\xi_k}$ solves
\eqref{eq:spec-equation} over $R_{r\alpha}$ for
$kf_i-u(n\,\cdot+c)$ with $\tau=\lambda=1$.
Since $u(n\,\cdot+c)\in G_\rho$, the perturbation satisfies
\eqref{eq:envelope-change}. This contradicts
Theorem~\ref{thm:envelope}(1).
This also excludes continuous surjective factors of this form,
since every continuous factor of a uniquely ergodic system is uniquely
ergodic and the target preserves Haar measure.

\subsection{Mixed spectrum for time changes of linear flows}\label{sec:flow}

Krygin \cite[pp.~235--236 of the Russian original]{Krygin}
constructed a continuous time change of a linear flow on the
two-torus with mixed spectrum. Fayad, Katok and Windsor
\cite[Theorems~1--2 and \S2.1]{FKW}
constructed smooth and analytic time changes with mixed spectrum
and asked how the possible regularity depends on the rotation number.
Guenais and Parreau \cite[Corollaire~3, p.~9]{GP} constructed
special flows with cyclic eigenvalue group, with analytic roofs
when $L_1=\infty$ and $C^k$ roofs when
$\sup_j Q_j/q_j^{k+1}=\infty$. These formulations follow by best
approximation. For positive $C^3$ roofs with additional conditions
on the Fourier coefficients along multiples, Fayad and Windsor
\cite[Theorem~1]{FW} proved a dichotomy between weak mixing and
measurable conjugacy to a constant suspension for every irrational base.

Consider the special flow over $R_\alpha$ with positive continuous
roof $r$, given by vertical translation on
$(\T\times\R)/((x,u+r(x))\sim(x+\alpha,u))$ with normalized
$\dd x\,\dd u$ on $0\le u<r(x)$. A time change of
$\mathcal L_t(x,y)=(x+\alpha t,y+t)$ with positive continuous
reciprocal speed $H$ is such a flow with return roof
\[
 r_H(x)=\int_0^1 H(\mathcal L_t(x,0))\dd t .
\]
Indeed the elapsed time along the linear orbit up to parameter $t$
is $\int_0^t H(\mathcal L_v(x,0))\dd v$, giving invariant probability
$H\,\dd x\,\dd y/\int_{\T^2}H$. We specify regularity for $r$ or
for $H$, respectively. On $\T^2$ use the maximum norm of the
frequency in the definitions of $Y_w$ and $G_\sigma$.
We use the convention $f\circ\Phi^t=e(\tau t)f$ for frequency
$\tau$ of a flow $\Phi^t$. Mixed spectrum means that both a
nonconstant eigenfunction and a nonzero continuous spectral
subspace occur.

\begin{corollary}\label{cor:flow}
In each of the following classes, a special flow with mixed
spectrum exists if and only if the indicated condition holds.
The same criteria hold for time changes of $\mathcal L_t$.
\[
 \begin{array}{c|l}
 Y_w\ \text{as in \eqref{eq:envelope-weight}, }\nu>1
    & \sup_j Q_j w(Kq_j)=\infty\ \text{for every integer }K\ge1\\
 G_\sigma,\quad 0<\sigma\le1 & L_\sigma=\infty\\
 C^s,\quad s\ge1 & \sup_j Q_j/q_j^s=\infty
 \end{array}
\]
Here $C^{k+\theta}=C^{k,\theta}$ for integers $k\ge1$ and
$0<\theta<1$. The first line extends to $\nu=1$ in $Y_w\cap C^1$.
When the condition holds, the eigenfrequency group
can be prescribed as $a\Z$ for any $a>0$. Otherwise every flow in
the class is weakly mixing or measurably conjugate to the suspension
over $R_\alpha$ with constant roof $\int_\T r$.
\end{corollary}

\begin{proof}
A nonzero frequency $\tau$ occurs precisely when \eqref{eq:spec-equation}
holds for $r$ with $\lambda=1$ \cite[Lemma~1]{FKW}. Indeed, lift an
eigenfunction to the cylinder and multiply by $e(-\tau u)$.
The result is locally square integrable and invariant almost
everywhere under rational vertical translations. By Fubini and
continuity of translations it is a function $\xi(x)$ alone.
The quotient relation gives the equation after normalizing
the constant modulus of $\xi$ by base ergodicity. Conversely
$e(\tau u)\xi(x)$ descends to an eigenfunction. At $\tau=0$ this
proves ergodicity, so absence of nonzero frequencies gives weak mixing.
If $r=c+\Delta V$ with $c=\int_\T r$ and $V\in L^2$, the map
$[x,u]\mapsto[x,u+V(x)]$ gives the claimed conjugacy. It preserves
cylinder measure and takes a fundamental domain to a fundamental
domain modulo null sets. The constant suspension has pure point
spectrum in the torus coordinates $(x+\alpha u/c,u/c)$.

Thus Theorem~\ref{thm:envelope}(2) gives necessity and the dichotomy
for roofs in $Y_w$. For $G_\sigma$ use Corollary~\ref{cor:gevrey}
and its proof. For $C^s$ use $w(m)=m^{-s}$, including the $C^1$
case of the theorem. Indeed, for $s=k+\theta$ as above take the
difference of the $k$th derivative at step $1/(2|m|)$ to get the
coefficient bound. At integer $s$ integrate by parts.

For a time change in $Y_w$, average $H$ along $\mathcal L_t$ against a
Schwartz probability density $\kappa$ with Fourier transform
supported in $(-1/2,1/2)$. One may normalize the squared modulus of
the inverse transform of a nonzero smooth function supported in
$(-1/4,1/4)$. For $\widetilde H=\int_\R\kappa(t)H\circ\mathcal L_t\dd t$,
\[
 r_{\widetilde H}-r_H=\Delta V,\qquad
 V(x)=\int_\R\kappa(t)\int_0^t H(\mathcal L_v(x,0))\dd v\dd t .
\]
This follows by translating the unit interval of integration.
The transfer is continuous. For each horizontal frequency $m$
only the vertical frequency $k_m$ nearest to $-m\alpha$ can survive,
since the multiplier at $(m,n)$ is $\widehat\kappa(-m\alpha-n)$.
Thus the $m$th Fourier coefficient of $r_{\widetilde H}$ has
modulus at most $|\widehat H(m,k_m)|\ll w(|m|)$ for $m\ne0$.
Since the two roofs differ by a coboundary, this proves necessity
and the dichotomy also for time changes in $Y_w$ and $G_\sigma$.
Both averaging and the return integral preserve $C^s$ regularity.

Conversely take $g_0,D$ from \eqref{eq:envelope-witness} and put
$r=b-D+g_0$ for a sufficiently large integer $b$. Its frequencies
are exactly $\Z$, since the constant $e(D)$ at frequency one
cancels and no nonintegral frequency admits any constant.
Pure point spectrum would make the time-one map the identity
almost everywhere, whereas no positive time fixes a point over
an irrational rotation.

To realize the example as a time change, choose an integer
$C>1+|\alpha|$ and take the witness for the weight $m\mapsto w(Cm)$,
which still satisfies \eqref{eq:envelope-mixed}. Following \cite[Lemma~3]{FKW},
put
\[
 c_m=\int_0^1 e((m\alpha+k_m)t)\dd t,\qquad
 H(x,y)=b-D+\sum_{m\ne0}\frac{\widehat g_0(m)}{c_m}e(mx+k_my).
\]
Since $|c_m|\ge2/\pi$ and $k_{-m}=-k_m$, this is real and
positive for large $b$, with $r_H=r$. It belongs to $Y_w$ since
$\max(|m|,|k_m|)\le C|m|$. The series has absolutely summable
first derivatives for $\nu\ge1$ by \eqref{eq:envelope-witness}.
For $G_\sigma$ take any $w_{\sigma,a'}$, $a'>0$.
For $w(m)=m^{-s}$ the witness has
$\sum_{m\ne0}|m|^s|\widehat g_0(m)|<\infty$, giving $C^s$
regularity of both functions by termwise differentiation and
$|e(t)-1|\ll_\theta |t|^\theta$ for $0<\theta<1$.
Dividing the roof or $H$ by $a$ gives eigenfrequency group $a\Z$.
\end{proof}

In all these classes the continuous part of the spectrum is singular.
Indeed the proof of Corollary~\ref{cor:spec-spectrum} gives
$S_{Q_j}r-Q_j\int_\T r\to0$ in $L^2$, also after adding a
continuous coboundary. At time $Q_j\int_\T r$ the image of $[x,u]$
is represented by
$(x+Q_j\alpha,u+Q_j\int_\T r-S_{Q_j}r(x))$.
These representatives converge in measure to $(x,u)$ on the
fundamental domain. By continuity on compact strips and density
in $L^2$, the time operators converge strongly to the identity.
The Riemann--Lebesgue lemma excludes any absolutely continuous part.

\section*{Disclosure of AI use}
This manuscript was generated primarily by artificial intelligence and has not undergone human review.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small\raggedright
\bibliographystyle{amsplain}
\bibliography{Prime_Equidistribution}
\endgroup
\end{document}